\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=238mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\sref}[1]{\S\ref{#1}}

\title[Three covers for signature $(2,3,n)$]{Three covers and a finite descent for the\\ generalized Fermat equation of signature $(2,3,n)$}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.generalized-fermat-three-covers-descent}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Three covers and a finite descent for the generalized Fermat equation of signature (2,3,n)},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, VI}}
\begin{document}
\begin{abstract}
We study primitive nonzero solutions of $x^2+y^3=z^n$.
Under two isolated-layer spectral comparisons we recover the
classification $(x,y)=(\pm3,-2)$, $z^n=1$ for $n\ge14$, also
a consequence of the classification stated by Hotta. Covers of
degrees six and twenty-four lead to a finite descent. At exponent
$31$ the finite sieve excludes $1<|z|\le10^9$ without a spectral
assumption. A separate comparison for three truncated radicals gives
a logarithmic height bound of $1350$ for primitive sums of types
$(2,3,11)$ under its stated hypotheses.

We also distinguish primitive values from their presentations.
Under a joint radical inequality, the number of representations of
$n$ as a sum or absolute difference of a $k$-full and an $l$-full
positive integer, for $1/k+1/l<1$, is
$O_\epsilon(\exp(\epsilon s_M(n)))$, where $M=\max(k,l)$ and
$s_M(n)$ counts the prime orders at least $M$ in $n$.
The bound allows arbitrary common factors and no height cutoff.
Unconditionally, at the $M$-th power of a primorial up to $Y$
both counts are at least $\exp(Y^{\delta_M})$ for some
$\delta_M>0$, even with all positive orders in the two entries
in $\{M,M+1\}$. At each Euclidean signature we construct
primitive full triples with prescribed local conditions and give
an asymptotic distribution law within explicit subfamilies.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, VI}{Three covers for signature $(2,3,n)$}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}
We call a nonzero triple primitive if the greatest common divisor
of its entries is one. In the equations below a prime dividing two
entries divides the third. We write $v_p$ for the additive valuation
normalized by $v_p(p)=1$, with $v_p(0)=+\infty$. All logarithms are
natural, and terminating decimals in bounds denote exact rationals.

For nonzero integers $x,y$ put $N=x^2+y^3$ and suppose
$\gcd(x,y)=1$ and $|N|>1$. Then $x,y,N$ are pairwise coprime.
Say that $N$ is $n$-full if every prime divisor of $|N|$ occurs
to order at least $n$, where $n$ is a positive integer. Set
\[
 M=\max\{x^2,|y|^3,|N|\},\qquad H=\log M,\qquad
 L=\log |N|,\qquad Y_3=\log|y|^3 .
\]
We seek a bound uniform in the prime
support of $N$. In the perfect-power case $N=z^n$ the condition
$|N|>1$ removes the two signs of the unit base, which we restore
at the end.

The generalized Fermat problem motivates this question. The
modular reduction of Freitas, Naskr\k{e}cki and Stoll~\cite{FNS}
leads to curves of large genus when the exponent is a large
prime. The distinction between exponents $31$ and $93$ illustrates
the role of the base in such a reduction. The substitution $z=w^3$
identifies $x^2+y^3=w^{93}$ with precisely the cube-base part of the
equation at $31$, studied in~\cite{PM93}. In particular a result at
$93$ leaves every noncube base at $31$ untreated. Here the bound on
$|z|$ is uniform in its prime support, and the finite argument tests
both kinds of base.

For equations with coefficients a fixed triple of values can admit
different choices of bases, exponents or coefficients. Appendix~\ref{app:values}
gives an unconditional construction already at signature $(2,3,7)$
and a simultaneous variant for any prescribed finite family of
hyperbolic signatures with fixed squarefree coefficients. These arguments are independent of the classification.

There are three further questions about multiplicities.
Theorem~\ref{d2:values} counts values simultaneously across all
hyperbolic signatures. Theorems~\ref{d2:mixed} and~\ref{d7:gaps}
count mixed representations, allowing cancellation and prescribed
local valuation sets. Theorem~\ref{d7:pure} treats unions of rational
power classes with twists. All use Hypothesis~\ref{d7:V}.
The unconditional Theorem~\ref{mix:primorial} shows that even
at the threshold itself no polynomial dependence on the number
of exceptional primes can suffice. Theorems~\ref{d7:seed}
and~\ref{d2:boundary} locate the reciprocal-sum boundary for
fullness without exceptional primes.

Jaswal~\cite{Jaswal} reports classifications at $11,17,19$,
a result at $25$ using the reduction of Freitas and Stoll, and
results at $13,23,26,29$ subject to class group computations under
GRH. The argument here uses none of these reported classifications.
In particular, the role of the prime $11$ in the proof is limited
to proper powers in a bounded interval. The argument at $25$ uses
the integer forms themselves and avoids a global determination of
rational points on the auxiliary curves.

\subsection*{Relation to earlier and concurrent work}
Zhou~\cite[Corollary~5.2]{ZhouII} gives $n\le87$ for $|z|\ge2$
in signature $(2,3,n)$ using inter-universal Teichm\"uller theory.
Hotta's preprint of 15 December 2026 states the strong
Fermat--Catalan classification~\cite[Theorem~1.4 and Table~1]{Hotta26}.
Its author also reports an earlier argument using inter-universal
Teichm\"uller theory~\cite{HottaNov}. We refer to the earlier
claim through the December paper. We use neither classification.

To see the precise overlap, move terms to obtain a sum of two
positive values equal to a third. The exponents still have reciprocal
sum $5/6+1/n<1$ and primitivity gives coprimality. No nonunit
value $M$ in that table has $\gcd_{p\mid M}v_p(M)\ge14$.
Thus the table would force $|z|=1$. Its unit row is $1+8=9$,
which in our equation requires $x=\pm3$, $y=-2$, $z^n=1$.
We therefore present an alternative conditional derivation,
without a priority claim for the resulting list.

The reduction in~\cite[Lemma~11.1]{Hotta26} uses results of
Jaswal for several small exponents. Here the two isolated spectral
comparisons lead to a separate reduction, including the treatment
of $25$ by all 27 forms. For the genus-four step in the earlier
approach to $25$ see also the proposed correction~\cite{CorrFS}
to the calculation in~\cite[\S7]{FS25}. At $31$ the direct
test below reaches $|z|=10^9$ without the spectral comparisons.
The finite scan in~\cite[\S14.2, Table~2]{Hotta26} reports
$2\le |z|\le10^8$. These endpoints compare particular computations,
not the ranges of the global theorems. The CM congruence analysis
in~\cite{PM31} concerns a separate branch of the modular approach.

Theorems~\ref{thm:trunc} and~\ref{thm:two-support} address a
different issue. We bound the height in terms of just those primes
in the sum whose orders are below $18$. We also rule out a sum
supported on two or more primes with every order at least $37$,
or $42$ using isolated tests. These arguments require the indicated
spectral comparisons but no enumeration. For example, a value
$2^{37}5^{38}$ has no common exponent and falls outside a
classification of perfect powers.

\subsection{Spectral inputs and the role of Beal's conjecture}
The assertion on Beal's conjecture in~\cite[Theorem~1.1]{Beal}
requires three exponents at least three. It would rule out a
perfect power $|x|=a^m$ with $m\ge2$ when $N=z^n$ and $n\ge3$,
by replacing $x^2$ with $a^{2m}$ and rearranging signs.
The stronger assertion in~\cite[Corollary~7.3]{Beal} requires
that at least two distinct terms of a primitive sum of three
$3$-full integers each contain a prime $p\ge5$ to order three. If every prime of $x$ occurred at least twice, all three
terms would be $3$-full for $n\ge4$. Only the cube could have a prime
of order three. This contradicts that corollary, so some prime
must divide $x$ exactly once. Both observations are conditional on the respective statements
of the preprint. The proofs below use neither of these statements.

\begin{hypothesis}[Two rational comparisons]\label{hyp:main}
Assume the following two instances of the absolute spectral height
inequality of OpenAI~\cite[Theorem~2.1]{Spectral} for stable data.
In each instance the mark is constant in frequency, the field $E$ is
finite Galois over $\Q$, and the flag bases belong to
$\mathrm{GL}_2(\Z)$. A mark is a point of $\PP^1(E)$, represented by a line in $E^2$.
The determinant-one metric and the normalization of the local
tests are specified in Section~\ref{sec:dcancel}. Write $\mathbf1_I$
for the indicator of an interval $I$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For the degree-six cover of $N/x^2$, take the order profile
$2\mathbf1_{[1,7/4)}$. We need the inequality~\eqref{eq:dspectral}
for a single point above the given rational number.
\item For the degree-$24$ rational cover of $x^2/N$ with poles of
orders six and eighteen, take $2\mathbf1_{[1,4)}$. We need the
inequality~\eqref{eq:xspec} for each stable mark separately, with
the joint local tests at two and three when specified.
\end{enumerate}
\end{hypothesis}

\begin{hypothesis}[Isolated rational comparisons]\label{hyp:weak}
Retain part \textup{(i)} of Hypothesis~\ref{hyp:main}. In
part \textup{(ii)}, require~\eqref{eq:xspec} on stable data
only with $g_v=g_v^{\rm iso}$ from~\eqref{iso} at every finite
place. In particular, at zero weight and derivative bound
$-\ell\le0$ this requests the contribution $-\ell/2$.
Keep the scalar overlap term in the global constant $\Phi_X$.
\end{hypothesis}

This second hypothesis discards the local improvements at overlapping
frequencies. It follows from the first because the isolated lower
bounds can be used in place of the stronger ones. Both are explicit
inequalities assumed for the indicated data. Neither is inferred
here from the Diophantine assertion of Beal.

The first comparison controls $\log|N|$ and the second controls
$3\log|y|$. Their combination gives the main height theorem and,
with the finite arguments, Theorem~\ref{all14}. We derive the local
bounds below and treat instability directly. The isolated hypothesis suffices for
the classification by Proposition~\ref{prop:isolatedall}. The proof
of the global inequality in~\cite{Spectral} uses a product formula
from the companion work~\cite{Windows}. We invoke no further
conclusion of that work. The scope note~\cite{Scope} distinguishes
the Lean development for Beal's conjecture from the written
spectral comparison. We make no formal verification claim for
the comparisons or their applications here.

Two additional estimates have separate assumptions. The restriction
on prime multiplicities in Section~\ref{multi} uses the original
covers and local estimates of~\cite{Beal}. The Gaussian cover in
Appendices~\ref{sec:octa} and~\ref{sec:wcube} needs a comparison
at a selected embedding, stated as Hypothesis~\ref{hyp:CM}.
Neither additional estimate enters Theorem~\ref{all14}.
Theorem~\ref{thm:trace}, Corollary~\ref{cor:trace11},
Proposition~\ref{prop:wide31} and Theorem~\ref{edcert} are finite
exclusions independent of every OpenAI hypothesis in this paper.

\subsection{The height bound}
A height bound for an $n$-full value controls every exponent at
least $n$, even when the prime multiplicities have no common
divisor. For a perfect power, division by $n$ also bounds the
logarithm of the base. We use the latter consequence only after
the two geometric estimates have been combined.

\begin{theorem}[Main height bound]\label{r6:height}
Assume Hypothesis~\ref{hyp:main}. For every primitive pair as
above with $N$ $n$-full, the following bounds hold.
\[
\begin{array}{c|rrrrrr}
 n&13&14&15&16&17&\ge18\\ \hline
 H\text{ is less than}&1980&509&311&232&190&143
\end{array}
\]
In particular an additional solution of $x^2+y^3=z^{31}$ would
have $2\le |z|\le100$.
\end{theorem}
Proposition~\ref{prop:isolated} gives a second proof for $31$ using
only isolated layers. The numerical specialization follows from $31\log101>143$.
The finite calculation later in this paper removes that entire
interval. The bound for $n$-full values also applies when their
prime orders have greatest common divisor one.

\subsection{Classification and the two degree-twenty-four maps}
A small upper bound on $|z|$ still permits extensive cancellation
between $x^2$ and $y^3$. The next result uses a modular test on $z$
and a separate parametrization for fifth powers to handle this
difficulty.

\begin{theorem}\label{all14}
Under Hypothesis~\ref{hyp:weak}, for any integer $n\ge14$ the primitive
nonzero integer solutions of $x^2+y^3=z^n$ are exactly
\[
             x=\pm3,\qquad y=-2,\qquad z^n=1 .
\]
Under the same hypothesis, if $N=x^2+y^3=w^5$ with
$\gcd(x,y)=1$, $xyw\ne0$, and $|w|$ fourth-full, then $w=1$.
\end{theorem}

The exponent $25$ is particularly relevant. Freitas and Stoll
\cite{FS25} isolated five difficult auxiliary equations over sextic
fields. We use their tabulation of the parametrization of Edwards~\cite{Edwards} but
need no assertion that these five equations have been solved.
Our finite argument deals with the rational parameter pairs that
can come from a solution of bounded height. It gives no
classification of the larger sets of auxiliary points.

The two degree-$24$ covers in this paper have the same base
coordinate $x^2/N$. The rational map has poles of indices $6$ and
$18$. The map with flags over $\Q(i)$ has two poles of index $12$.
This difference changes the contribution from primes at which
$v_p(N)$ lies between $13$ and $17$. The proof of
Theorem~\ref{all14} uses the rational map and the degree-six
comparison. Appendices~\ref{sec:octa} and~\ref{sec:wcube} give the
Gaussian construction under its own comparison hypothesis.
At exponent $31$ we give both routes. The rational bound leaves
$|z|\le100$, whereas the Gaussian argument uses the larger finite
range of Proposition~\ref{prop:wide31}.

A further application does not assume that any term is a
perfect power. For a nonzero integer $T$ write
$\Delta_k(T)=\sum_{p\mid T}\max\{1-v_p(T)/k,0\}\log p$.
Theorem~\ref{thm:three} gives, for primitive nonzero $U+V=N$,
\[
 \log\max\{|U|,|V|,|N|\}
     <2200+154\Delta_2(U)+203\Delta_3(V)+216\Delta_{11}(N)
\]
under the extended pair of comparisons specified there.
This statement controls mixed orders even when their greatest
common divisor is one in each term. Theorem~\ref{thm:critical}
treats the distinct question of how the prime mass must be
distributed when the reciprocal sum is one.

\subsection{Proof strategy and dependencies}
For the first estimate we take a dihedral cover with three short
targets. Section~\ref{sec:dcancel} constructs a coefficient
$e_n>1/3$ for $n\ge13$ and shows that comparison~\textup{(i)} forces
$H>3e_n L-3.32469$. A large solution would have to exhibit strong
cancellation. We then take the rational function
\[
             U\longmapsto\frac{(27U^{12}-18U^6-1)^2}{64U^6}
\]
above $x^2/N$. At each good prime of $y$, precisely six branches
give useful contacts. Averaging the second comparison yields an
upper bound for $.050045\,Y_3$ with coefficient $1/24$ on $H$.
When $Y_3$ is close to $H$, these coefficients give a strict
inequality in the required direction. The two wild places and the
shortfall in the order at the pole of index eighteen are accounted
for separately. Section~\ref{combine} joins the two estimates.
For the isolated version a small value of $|N|/M$ forces three of
the four roots in the $U^6$ coordinate outside a fixed circle.
This improves the mean height enough to cover the two local losses
without a joint test. At prime levels the finite step uses trace
congruences with a bounded base. The unbounded variables $x,y$ never
have to be enumerated.

The logical roles of the reductions can be read from the following
table. In the second row the bounds $180$ and $154$ refer to orders
at least $17$ and $18$, respectively.
\begin{center}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}X@{}}
\toprule
Conclusion & Inputs\\ \midrule
Main height table&
Both rational comparisons including the improved zero-weight
estimate at two and three.\\
Isolated bounds and classification&
Hypothesis~\ref{hyp:weak} for the bounds.
For the classification add the finite exclusions and the
small-signature results in Section~\ref{sec:ed}.\\
Prime-level finite exclusions&
The modular reduction of~\cite{FNS}, trace calculations,
the two-isogeny descent and elementary factorizations.\\
Bounded fifth-power exclusion&
Completeness of~\cite{Edwards} and integer computations for
the $27$ forms.\\
Multiplicity of primes in $x$&
The separate rate and local-loss inputs in
Section~\ref{multi}.\\
Gaussian alternative at $13,31$&
The degree-six comparison and Hypothesis~\ref{hyp:CM} together
with the respective finite intervals.\\
\bottomrule
\end{tabularx}
\end{center}

Section~\ref{sec:simtrunc} also uses the Gaussian map from the
appendices. Only primes where a local parameter has depth below
one can give a loss at a tame branch with zero weight. The two
maps separately control the cases of a small second term and
of a large one. The critical-signature result uses an independent
radical inequality and neither map.

\section{A lower bound for cancellation from a degree-six cover}
\label{sec:dcancel}

We use the dihedral cover of~\cite[Section~3]{Beal}, measuring
the sum $N$ and leaving the square and the cube unweighted.
Here the unmeasured terms have orders divisible by the ramification
indices of the cover at their respective fibres. This is why primes
outside $6N$ incur no loss. We retain the
archimedean correction and treat the primes two and three separately.
The global estimate uses the spectral comparison specified below.
The algebraic map and local calculations are independent of it.

Retain $N,M,L,H$ from \sref{intro}. Define
\[
 T=7/4,\qquad q=T^{-1}=4/7,\qquad l=1-q,\qquad
 S=\tfrac12\log(2/\sqrt3),\qquad K_0=\sqrt{q e^{-S}} .
\]
For $m>2h>0$ set
\[
 \mathcal G(m,h)=\frac{K_0\sqrt{m^2-4h^2}-qm}{l},\qquad
 e_n=\frac{\mathcal G(n,1)}{n}.
\]
In particular $e_n$ increases to $(K_0-q)/l<0.369$.

\begin{prop}\label{prop:dcancel}
Assume the single-interval comparison~\eqref{eq:dspectral} for
stable data. For a primitive pair as in \sref{intro} with $N$
$n$-full and $n\ge13$, we have
\begin{equation}\label{eq:dcancel}
       e_n L < H/3+1.10823 .
\end{equation}
More precisely, for $m_p=v_p(N)$,
\begin{equation}\label{eq:dweighted}
 \sum_{p\mid N}\mathcal G(m_p,1)\log p
 +0.075\,{\bf 1}_{2\mid N}\log2
 +0.314\,{\bf 1}_{3\mid N}\log3
       < H/3+1.10823 .
\end{equation}
\end{prop}

\subsection{The single-interval comparison}
We specify the normalization to keep the factors of $\log p$
and the total order of the profile explicit.
Here and below a flag is a target line with a chosen primitive row.
The mark is the point being tested against these targets.
For each prime $p$, $\C_p$ is the completion of an algebraic closure
of $\Q_p$ and $\OO_{\C_p}$ is its valuation ring.
Over a finite Galois extension $E/\Q$ write $v$ for a finite place
over $p$, using $v(p)=1$ and $n_v=[E_v:\Q_p]/[E:\Q]$.
In a sum over finite places, $p$ always denotes the prime below $v$.
We use the same letter $v$ for the extended valuation on $\C_p$
after choosing an embedding inducing the place.
A real positive definite Gram matrix of determinant one defines
a Hermitian norm at infinity. With the maximum norm at finite
places let $h(P)$ be the height of a line represented by a row $b$,
\[
 h(P)=\frac{1}{[E:\Q]}\sum_{\sigma:E\to\C}\log\|\sigma b\|
       -\sum_{v\ {\rm finite}} n_v\min_i v(b_i)\log p .
\]
For each selected place take a primitive integral row $\alpha_v$
as flag, completed by $\beta_v$ to a basis of $\Z^2$, and a weight
$w_v\log p$ with $w_v>0$. Elsewhere take $w_v=0$ and an integral
coordinate chart. Write $P=[\alpha_v+t_v\beta_v]$ with $v(t_v)\ge0$.
Write $\partial t_v$ for the first-order coefficient of the local
coordinate, defined in the next paragraph. We choose
\[
       0\le c_v\le v(t_v),\qquad
       d_v\le\min\{c_v,v(\partial t_v)\}
\]
with both bounds zero almost everywhere. Give each flag mass
$n_v w_v\log p$ and distribute mass $2l$ equally among the
conjugates of $P$. The data are stable if no line receives more
than half the total mass.

Here are details of the local input to both covers. We use the
normalization of~\cite[\S\S2.1--2.3]{Spectral} and
\cite[Lemma~4.1]{Beal}. For the local construction, a frequency
$z>0$ is written uniquely as $p^j u$ with $1\le u<p$, $j\in\Z$.
Those $j$ with positive order at $z$ are the slots at $u$. Each
slot of order two evaluates a row twice, first at its value and then
to first order on the kernel of the value. A pivot is the minimum
valuation of a nonzero output on the kernel of all previous readings.

At $p$ let $A_{\rm inf}$ be the Witt ring
of the tilt of $\OO_{\C_p}$, $\theta$ its evaluation onto
$\OO_{\C_p}$ and $\varphi$ its Frobenius. A bracket $\langle t\rangle$
is the Teichm\"uller representative of a compatible system of
$p$-power roots beginning at $t$. The kernel of $\theta$ is generated
by $\xi=p-\langle p\rangle$. In $A_{\rm inf}[1/p]/(\xi^2)$ an
algebraic element $t$ has a unique algebraic lift $\widetilde t$
with evaluation $t$, by separability. Put
\[
   \partial t=\theta((\widetilde t-\langle t\rangle)/\xi).
\]
For nonintegral arguments use quotients. Two brackets of the same
nonzero argument have ratio a unit with evaluation one. Thus the
ambiguity in $\partial t$ belongs to $t\OO_{\C_p}$. Multiplication
of the expansions modulo $\xi^2$ gives the product rule with
compatible choices. If integral arguments satisfy a polynomial
equation over $\Z_p$, it holds for their algebraic lifts, and
its evaluation on their brackets belongs to $\xi A_{\rm inf}$.
Taylor expansion modulo $\xi^2$ now shows that the ordinary chain
rule holds modulo an integral error. This includes division by
an integral unit, by first clearing the denominator.

\begin{lemma}[Tame coefficient bound]\label{lem:tame}
Let $t\ne0$ belong to a tame extension of $\Q_p$ of ramification
index $e$. With $\partial\log t=(\partial t)/t$ we have
\[
 v(\partial\log t)\ge-1,\qquad
 v(\partial t)\ge\max\{v(t)-1,-1+1/e\}\quad\text{if }v(t)\ge0.
\]
For an unramified unit $a$ and $j\in\Z$,
$\partial\log(p^j a)\equiv j/p\bmod\OO_{\C_p}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:tame}]
Over an unramified field the polynomial rule applied to a
generator with separable reduction gives integrality of
$\partial$ on integers. In the tame extension let $\pi$ be a
uniformizer and $f$ its Eisenstein polynomial over the maximal
unramified subfield. The leading term of $f'(\pi)$ has valuation
$1-1/e$ and all other terms have valuation at least one.
Thus $f'(\pi)\partial\pi$ integral implies
$v(\partial\pi)\ge-1+1/e$. Expanding integers in the integral
power basis gives this bound for every integer.
For $t=\pi^k u$ with $u$ a unit, the logarithmic product rule
gives $\partial\log t\equiv k\partial\pi/\pi+\partial u/u$
modulo $\OO_{\C_p}$, also for $k<0$. This gives the first bound
and the remaining inequality for integers. Taking the defining
bracket for $p$ gives $\partial p=1$, proving the congruence.
\end{proof}

\begin{lemma}[One isolated slot]\label{lem:slot}
For a single reading of order two at frequency $u$ and shift
$x_0=uw_v$, the sum of the two pivots in valuation units is
at least $\min(x_0,d_v,2c_v-x_0)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:slot}]
At slot zero and rational $x_0$ start with
two entries in $A_{\rm inf}$ and multiply them by brackets of
valuations $x_0/2$ and $-x_0/2$ in the flag basis. Evaluate the
lift of the row $(1,t_v)$ on this shifted column. In a unimodular chart the
two columns in the first reading have valuations $x_0/2$ and
$v(t_v)-x_0/2$. Let $r_0$ be the smaller one. Eliminate the other
constant entry using the quotient of their brackets. This quotient
is integral by division of the root systems. In the kernel the
column of value $r_0$ is multiplied by $\xi$. After dividing by
$\xi$ the second reading therefore has entries of valuations
$r_0$ and $v(\partial t_v)-r_0$. For the first choice of leading
column the latter is $v(\partial t_v)-x_0/2$, and for the second
choice it is $v(\partial t_v)+x_0/2-v(t_v)$. Thus the sum is
\[
 \min\{2r_0,v(\partial t_v)\}
 =\min\{x_0,2v(t_v)-x_0,v(\partial t_v)\}
 \ge\min\{x_0,2c_v-x_0,d_v\}.
\]
For real shifts use continuity, and for a frequency $p^j u$ apply $\varphi^j$ to the
calculation. This is the isolated-layer calculation of
\cite[Lemmas~2.2 and 2.4]{Spectral}. Adding constraints from
other frequencies restricts the kernels and so cannot decrease
these minima. The scalar contact in the global comparison must
still be counted.
\end{proof}

\begin{remark}[Global input]
For stable data the comparison in Hypothesis~\ref{hyp:main}\textup{(i)}
has the following normalization.
\begin{equation}\label{eq:dspectral}
\begin{split}
 \sum_{v\ {\rm finite}} n_v(\log p) J_v
 &\le 2h(P)+\Psi,\\
 J_v&=\frac1l\left(\int_1^T
       \min\{u w_v,d_v,2c_v-u w_v\}\frac{du}{u^2}
                  -w_v h([\alpha_v])\right).
\end{split}
\end{equation}
Here we take order two on $[1,T)$, zero elsewhere, with a single
constant mark in~\cite[Theorem~2.1 and Lemma~2.4]{Spectral}.
No two frequencies differ by a prime-power factor, so there
is no scalar contact. After dividing by $l$, taking the upper
reflection sign and putting $F(t)=t\log t$, the archimedean term is
\[
 \Psi=-\gamma-\log(2\pi)
      +\frac{-F(q)-F(l)+(F(2)-2F(1+q)+F(2q))/2}{l}
      <-0.6835339 ,
\]
where $\gamma$ denotes Euler's constant. Here
$\gamma+\log(2\pi)>2.41509272$ as in
\cite[Section~4]{Beal}. For an independent bound, the trapezoidal
inequality for $1/t$ on each $[j,j+1]$, summed from $j=m$ and
passed to the limit, gives
$\gamma\ge\sum_{j=1}^{m}1/j-\log m-1/(2m)$.
Take $m=4096$ and $\pi>3.1415926535$. The latter bound follows
from $16\arctan(1/5)-4\arctan(1/239)=\pi$ by retaining eight
terms in the first alternating series and three in the second. All logarithmic comparisons here may be
made by extracting powers of two to reduce to $1\le t\le2$ and
summing $2\sum_{j=0}^{11} r^{2j+1}/(2j+1)$ for $r=(t-1)/(t+1)$,
with remainder between zero and $2r^{25}/(25(1-r^2))$.
\end{remark}

\subsection{The mark, its height and its contacts}
We apply the comparison to the fibre above our given solution.
The variables of a cover, in particular the point parameter $U$,
are local to that construction.
The goal is to express its mean height in terms of the size of
the original triple, while retaining a positive local contribution
at each prime dividing $N$.

Write $A=y^3$, $B=N$, $C=-x^2$, so $A=B+C$. Choose a
primitive cube root of unity $\zeta$ and put
\[
 r^2=-B/C,\qquad U^3=\frac{1+r}{1-r},\qquad
 D(U)=(1-U,\zeta-\zeta^2 U),\qquad P=[D(U)].
\]
All the quantities are taken in a common Galois field. The hypotheses
exclude $r=0,\pm1$ and $U^3=1$. Eliminating $r$ gives
$-B/C=(U^3-1)^2/(U^3+1)^2$, a map of degree six.
The Gram matrix
\[
 \frac{2}{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}
\]
makes the two coefficient rows of $D$ orthogonal of length
$3^{1/4}$. At $\omega^3=1$ the three flags $[D(\omega)]$ have
primitive representatives $(0,1),(1,-1),(1,0)$ in some order,
all of height $S$.

For a place over two put
$\delta_v=(\min\{v(1+r),v(1-r)\}-\min\{0,v(r)\})/3$,
and at three put
$\delta_v=\min\{1/2,v(1-U)\}$ if $v(U)\ge0$, zero otherwise.
At other places put $\delta_v=0$. These corrections are
nonnegative.
\begin{lemma}[Height of the dihedral mark]\label{lem:dheight}
The point $P=[D(U)]$ satisfies
\begin{equation}\label{eq:dheight}
 h(P)+\sum_{v\ {\rm finite}}n_v\delta_v\log p
       \le H/6+\tfrac14\log3+\tfrac12\log2 .
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:dheight}]
If $u^3=1-r$ and $b=uU$, use the representative
$(u-b,\zeta u-\zeta^2 b)$. At finite places its minimum valuation
is $-v(C)/6+\delta_v$. In fact $2v(r)=v(B)-v(C)$, and the ideals
of $1-r,1+r$ have no simultaneous positive valuation away from
two. The matrix of $D$ has determinant $\zeta-\zeta^2$, a unit
away from three. At three the identity
$\zeta-\zeta^2U=\zeta^2(1-U)+\zeta-\zeta^2$
gives the additional minimum $\delta_v$.

At infinity the squared norm is
$\sqrt3(|1-r|^{2/3}+|1+r|^{2/3})$. With $M=\exp H$ set
$a=|A|/M$ and $s=(|B|+|C|)/M$. Then
\[
 Y=(|C|/M)^{1/3}(|1-r|^{2/3}+|1+r|^{2/3})
 \quad\text{satisfies}\quad Y^3=2s+3a^{2/3}Y .
\]
This follows by cubing, using $|1-r^2|=|A/C|$.
The positive root is at most two. Indeed $s\le2-a$ since the
largest magnitude is the sum of the other two, and
$8-2(2-a)-6a^{2/3}\ge0$ on $[0,1]$.
The cubic $Y^3-3a^{2/3}Y-2s$ is strictly increasing for $Y>1$,
so its nonnegative value at two suffices. Thus the logarithm
of the norm is at most
$\tfrac14\log3+\tfrac12\log2+(H-\log|C|)/6$ at each embedding.
The finite contribution is
$(\log|C|)/6-\sum_v n_v\delta_v\log p$, proving \eqref{eq:dheight}.
\end{proof}

\begin{lemma}[Local data for the dihedral mark]\label{lem:dtable}
When $p\mid N$, put $m=m_p$. Use the closest short flag, that is,
the one coming from a cube root of $1$. The following data are valid
at every place above $p$.
\begin{equation}\label{eq:dtable}
\begin{array}{c|ccc}
 &c_v&d_v&\delta_v\\ \hline
 p\ge5&m/2&m/2-1&0\\
 p=2&m/2+1&m/2-1&0\\
 p=3&m/2-3/2&m/2-5/2&1/2
\end{array}
\end{equation}
For $p\nmid N$ one may take $w_v=c_v=0$ with
$J_v+2\delta_v\ge0$ if $p\ne3$, and $J_v+2\delta_v\ge-1/2$
if $p=3$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:dtable}]
Indeed $v(r)=m/2$ and $U^3-1=2r/(1-r)$. Away from three
the three flags are distinct on reduction and the determinant
is a unit. Thus the contact is $m/2+v(2)$. For $p\ge5$ the roots
are obtained in a tame extension, giving the claimed $d_v$.
At three the three roots of unity have pairwise distance of
valuation $1/2$. More explicitly, for $\rho=\zeta-\zeta^2$,
the equation for $(U-1)/\rho$ is
\[
      X^3-\rho X^2-X=(U^3-1)/\rho^3 .
\]
Its reduction has derivative $-1$, so all roots lie in an
unramified extension of the tame field generated by $\rho,r$.
Two distances from the three cube roots of unity have valuation
$1/2$, and the closest distance has valuation $m/2-1$.
The determinant of $D$ adds $1/2$ and the two primitive
normalizations subtract $1/2$ each. This gives $c_v=m/2-3/2$
and tameness gives the asserted $d_v$.

At two, $r^2\in\Q_2^\times$ gives
$v(\partial\log r)\ge-2$. Since $1-r$ is a unit,
$v(\partial\log(U^3-1))\ge-2$. Hence $\partial U$ is integral
by the polynomial rule and the unit derivative $3U^2$.
In the factorization of $U^3-1$, the two unit factors have
integral logarithmic coefficients, since the roots of unity are
unramified. Thus $v(\partial\log(U-\omega))\ge-2$ for the
closest root. The chart coordinate $t_v$ is $U-\omega$ times a
unit with integral logarithmic coefficient, by the linear formula
for $D$ and the unimodular flag basis. This gives $d_v=c_v-2$.

When $p\nmid N$, use weight zero and $c_v=0$. For $p\ge5$
adjoining $r$ is unramified because $v(C)$ is even. If $v(r)<0$,
$U^3$ is a unit. Otherwise $r$ is a unit and at most one of $1\pm r$
has positive valuation, necessarily $3v(y)$. The valuation of
$U^3$ is divisible by three, so the cube root extraction is
unramified too. Thus $d_v=0$ is admissible.

When $2\nmid N$, if $y$ is even, $r^2=1-A/C$ is one modulo
eight, so $r\in\Q_2$. The valuations of $1\pm r$ are $1$ and
$3v(y)-1$. Hence $\delta_v=1/3$. The chart lies in a tame field
of ramification index at most three, so $d_v=-2/3$ suffices.
If $x$ is even, $s_0=1/r$ has valuation $v(x)\ge1$, and
$v(\partial\log s_0)\ge-2$ as above. The identity
$U^3+1=2s_0/(s_0-1)$ gives
$v(\partial\log(U^3+1))\ge-2$. Since $v(U^3+1)\ge2$, the
derivative $3U^2$ being a unit implies that $\partial U$ is
integral. Thus in a chart with unit denominator we can take
$d_v=0$. In both cases $J_v+2\delta_v\ge0$.

When $3\nmid N$, write $U_0=U$ or $1/U$, choosing the integral
one. It cannot reduce to $1$. If $3\mid x$ then $U^3$ reduces
to $-1$. If $3\mid y$ then $v(U_0^3)=3v(y)$. Otherwise $r$ is
a unit with $1\pm r$ units and $(1+r)/(1-r)$ cannot reduce to
$1$. In all cases $U_0^3$ lies in an unramified extension, since
$v(C)$ is even. If it is a unit, its logarithmic coefficient is
integral, and otherwise $v(\partial\log(U_0^3))\ge-1$.
Consequently $v(\partial U_0)\ge-1$, using $v(U_0)\ge1$ in
the nonunit case. In the chart with first entry a unit, the
coefficient of $\partial U_0$ in the quotient rule is
$\pm(\zeta-\zeta^2)/(1-U_0)^2$ of valuation $1/2$. The
coefficients $\partial\zeta$ and $\partial(\zeta^2)$ have
valuation at least $-1/2$. Hence $d_v=-1/2$ works and
$J_v+2\delta_v\ge-1/2$.
In these zero-weight cases $d_v\le0$ and the integral in
\eqref{eq:dspectral} equals $l d_v$, so $J_v=d_v$.
\end{proof}

\subsection{Integration and stability}
\begin{lemma}[Weight for the dihedral mark]\label{lem:dint}
For $p\mid N$ abbreviate $c=c_v$, $h=c_v-d_v$ and choose
\[
  w_v=c\lambda_v,\qquad
  \lambda_v=K_0\sqrt{1-(h/c)^2}.
\]
Then $0.70<\lambda_v<0.73$ and
\[
 J_v\ge\mathcal G(2c,h).
\]
Moreover
\[
 J_v+2\delta_v\ge\mathcal G(m_p,1)+
 \begin{cases}
 .075 & p=2,\\
 -.186 & p=3,\\
 0 & p\ge5.
 \end{cases}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:dint}]
By~\eqref{eq:dtable}, $h/c\le4/15$ and $n\ge13$,
so $K_0\sqrt{1-(4/15)^2}\le\lambda_v\le K_0$ gives the stated
interval. The three linear expressions in the minimum give the
successive pieces $u w_v,c-h,2c-u w_v$ with breakpoints
$u_\pm=(c\pm h)/w_v$. Integrating the first from $1$ to $u_-$,
the second from $u_-$ to $u_+$ and the last from $u_+$ to $T$
gives, after subtracting $S w_v$,
\[
 2w_v-2qc+w_v\log\!\left(\frac{q(c^2-h^2)}{w_v^2}\right)-S w_v
 = 2w_v-2qc .
\]
Here $u_+>1$ and $u_-<T$. If $u_-<1$ or $u_+>T$, this
formal expression is a lower bound, since integrating backwards
subtracts the larger of the two adjacent pieces on the excess
interval.

For $m\ge13$ the following two estimates include the corrections
$2\delta_v$ of~\eqref{eq:dheight}:
\[
 \mathcal G(m+2,2)-\mathcal G(m,1)>0.075,\qquad
 1+\mathcal G(m-3,1)-\mathcal G(m,1)>-0.186 .
\]
Both left sides increase with $m$. Indeed
$\partial_m\mathcal G(m,h)=(K_0/\sqrt{1-4h^2/m^2}-q)/l$
increases with $h/m$. At $m=13$ the respective values exceed
$0.0755$ and $-0.1851$, by squaring or by bounding $K_0$
between $0.72922849$ and $0.72922850$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dcancel}]
Since $\mathcal G(m,1)/m<0.369$, the left side of
\eqref{eq:dweighted} is less than $0.369L+0.4$. Thus we may
assume $H\le1.11L$. We check stability even for a rational mark.
With $\chi={\bf 1}_{3\mid N}$, the total flag mass $W$ satisfies
\[
 W=\sum_{v\ {\rm finite}} n_v w_v\log p
     \ge0.70(L/2-\chi(3/2)\log3).
\]
For any one flag $\alpha$ the sum of its contacts with $P$,
weighted by $n_v\log p$, is at most $h(P)+S$. Indeed the
determinant of representatives is nonzero, since equality with a
flag would imply $U^3=1$. Apply the product formula to this
determinant and use the norm bound at infinity, valid because
the metric has determinant one. At a finite place, subtracting
the two minimum valuations from the valuation of the determinant
gives exactly the contact. Hence the mass $W_\alpha$ is bounded by
\[
 W_\alpha\le0.73\big(H/6+\tfrac14\log3+\tfrac12\log2
                       +S-\tfrac{\chi}2\log3\big),
\]
using~\eqref{eq:dheight} and the correction at three. Subtracting
this from $(W+2l)/2$ gives a lower bound
$0.03995L-0.079$ for $\chi=0$ and $0.03995L-0.255$ for
$\chi=1$. These are positive since $L\ge13\log2$. Also $W>2l$,
and no conjugate of $P$ is a flag. This verifies stability.

Adding $2\delta_v$ to each local term in~\eqref{eq:dspectral}
and applying~\eqref{eq:dheight} now gives
\[
 \sum_{v\ {\rm finite}}n_v(J_v+2\delta_v)\log p
 \le H/3+\tfrac12\log3+\log2+\Psi .
\]
The local estimates above give a lower bound by the left side of
\eqref{eq:dweighted} minus $\tfrac12\log3$. Since
$\log6+\Psi<1.10823$, the weighted assertion follows.
Finally $\mathcal G(m_p,1)\ge e_n m_p$ by monotonicity,
proving~\eqref{eq:dcancel}.
\end{proof}

Specializing to $N=z^n$ with $Z=|z|$, \eqref{eq:dcancel} gives
$H>3\mathcal G(n,1)\log Z-3.32469$.
At $n=31$ the coefficient of $\log Z$ exceeds $33.9129$.
Thus $Z>10^9$ implies $H>33.752\log Z$, and $\log Z>35$ implies
$H>33.817\log Z$. Whenever the lower bound exceeds $L$, necessarily
$y<0$, since $y>0$ would force $H=L$. The two large magnitudes
then satisfy
$\min\{x^2,|y|^3\}=\exp H-Z^n$.

\section{A cover with six simple points over one}\label{sec:cover}
We now measure the cube. We seek a map of degree $24$ for which
the local losses at the two poles can be bounded in terms of
the prime orders of $N$. The degree-six and degree-twelve covers in~\cite[Section~3]{Beal}
use the same six targets. For the degree-$24$ map here a useful
starting identity is
\[
 Q(v)=\frac{v^4-6v^2-3}{8v},\qquad
 Q(v)^2-1=\frac{(v^2-1)^3(v^2-9)}{64v^2}.
\]
The two simple values $v=\pm3$ suggest the substitution $v=3U^3$.
It makes their inverse images the sixth roots of unity. These are
exactly the six points sent to rational lines by the row $D(U)$
of \sref{sec:dcancel}.

\subsection{The fibre and irrationality}
The factorization of the fibre above one determines how many
branches detect a prime dividing $y$. The spectral estimate also
requires a separate check that the marks obtained from a rational
base point are not rational.

Put $a=U^6$, $G(a)=27a^2-18a-1$ and
\[
     f(U)=Q(3U^3)^2=\frac{G(a)^2}{64a},\qquad
     1-f(U)=\frac{(9a-1)^3(1-a)}{64a}.
\]
For each $U$ with $f(U)=x^2/N$ use the mark $P_U=[D(U)]$.
All $24$ roots are finite and nonzero. To see they are distinct,
differentiate the expression in $a$. Its derivative is
$G(a)(9a-1)^2/(64a^2)$.
The ramification of the composite is given by the following table.
Each pair lists the number of points and the index at each of them.
\[
\begin{array}{c|c|l}
 \text{value}&(\text{number},\text{index})&\text{equation}\\\hline
 0&(12,2)&G(U^6)=0\\
 1&(6,3),\ (6,1)&U^6=1/9,\quad U^6=1\\
 \infty&(1,6),\ (1,18)&U=0,\quad U=\infty
\end{array}
\]
The total ramification is $12+12+5+17=46$. The same description
holds modulo every prime greater than three, since the discriminant
of $G$ is $432$, the displayed factors remain coprime and the
ramification indices are prime to the characteristic.

\begin{lem}\label{irr}
All $24$ marks are nonrational.
\end{lem}
\begin{proof}[Proof of Lemma~\ref{irr}]
The inverse linear substitution shows that a rational mark would
give $U\in K=\Q(\zeta)$. Complex conjugation of $D(U)$ gives
the same line as $D(1/\bar U)$, hence $U\bar U=1$.
Consequently $v=3U^3$ satisfies $\bar v=9/v$. Since $Q(v)^2$ is
rational, $Q(v)=\pm Q(9/v)$. Clearing the two expressions gives
\begin{align*}
 24v^3(Q(v)-Q(9/v))&=(v^2-9)(3v^4+10v^2+243),\\
 24v^3(Q(v)+Q(9/v))&=(v^2+9)(3v^4-46v^2+243).
\end{align*}
The discriminants of the two quadratics in $v^2$ are
$-256\cdot11$ and $-400\cdot2$. Neither has a square root in $K$.
Also $i\notin K$, and $v^2=9$ forces $y=0$.
\end{proof}

\subsection{Mean height}
A bound for each root separately would count the height of the
base too often. Averaging over the entire fibre lets us use the
leading coefficient and the local norms of a single polynomial.
The correction at three is retained for the subsequent local sum.

Let the bar denote an average over the fibre and let
$\langle\cdot\rangle_p=\sum_{v\mid p}n_v(\cdot)$ in a common
finite Galois field. Use $\epsilon_3(U)=\min(1/2,v(1-U))$ at integral
$U$ over three and zero otherwise. It is the additional minimum
valuation when making the row primitive, as in \sref{sec:dcancel}.

\begin{lem}\label{mean}
For the determinant-one metric in \sref{sec:dcancel},
\[
   \overline{h(P_U)}
   +\langle\overline{\epsilon_3(U)}\rangle_3\log3
     < H/24+\tfrac14\log3+.571 .
\]
\end{lem}
\begin{proof}[Proof of Lemma~\ref{mean}]
Set $b=N/M$, $c=x^2/M$, and let $t_1,\ldots,t_4$ be the complex
roots of $F(T)=bG(T)^2-64cT$. The squared norm of the row at
infinity is $\sqrt3(1+|U|^2)$. The sum of the finite contributions
of the untransformed rows $(1,U)$ is
$\log(729|N|)-\log d_0$, where $d_0$ is the positive content of
$MF(U^6)$. Indeed at $p$ the Gauss norm of the integral polynomial
is $p^{-v_p(d_0)}$. Factoring into linear terms, its logarithm is
the logarithm of the norm of the leading coefficient plus the
sum of $\log\max(1,|U|_v)$ over all roots. The change to $D(U)$
subtracts the stated $\epsilon_3$ correction. The Galois average at infinity
permutes the roots. Thus after discarding $-\log d_0/24$ we need
to bound only the term
\[
 R=\frac{\log(729|b|)+3\sum_{i=1}^4\log(1+|t_i|^{1/3})}{24}.
\]
Jensen's formula and the arithmetic-geometric mean inequality
bound $729|b|\prod_i\max(1,|t_i|)$ by the quadratic norm of
the coefficient vector of $F$. Since $|36b-64c|\le100$, we get
\[
 729|b|\prod_i\max(1,|t_i|)\le
 \sqrt{729^2+972^2+270^2+100^2+1}<1250.
\]
Set $s_i=\min(|t_i|^{1/3},|t_i|^{-1/3})$. Vieta gives
$\prod_i |t_i|=1/729$ and therefore $\prod_i s_i\le1/9$.
Repeatedly using $(1+u)(1+v)\le2(1+uv)$ for $u,v\in[0,1]$
gives $\prod(1+s_i)\le80/9$. Hence
$24R\le\log1250+3\log(80/9)<24(.571)$.
\end{proof}

\subsection{The spectral profile and the good places}
To prevent a normalization ambiguity, we record the second
comparison in full. Keep a single mark $P$ constant on $[1,4)$,
with order two there and zero elsewhere. The total mass is
$R_0=2\int_1^4 du/u^2=3/2$. We call a flag $[D(\omega)]$ short if $\omega^3=1$ and long if
$\omega^3=-1$. Write $S_0=S$ for the short height and
$S_1=S+\tfrac12\log3$ for the long height. For a flag of height $S_j$, contact
at least $c$ and first-order valuation at least $d\le c$, take
a weight $w\log p$ and use the isolated lower bound
\begin{equation}\label{iso}
  g_v^{\rm iso}=\frac{1}{R_0}
  \left(\int_1^4\min\{wu,d,2c-wu\}\frac{du}{u^2}-S_j w\right).
\end{equation}
Write $g_v$ for the local lower bound actually used. It equals
$g_v^{\rm iso}$ unless a stronger joint test is specified.
For weight zero one can take any integral coordinate chart.
The strengthened bounds for weight zero at two and three are
given in~\eqref{wild:off}. In the notation of
\cite[Section~4]{Beal}, these choices are lower bounds on the
integrated local gain after the flag charge. Under
Hypothesis~\ref{hyp:main} we use
\begin{equation}\label{eq:xspec}
        \sum_{v\ {\rm finite}}n_v g_v\log p
                  \le h(P)+\Phi_X,\qquad \Phi_X<-.31891.
\end{equation}
This is the profile called $X$ in that paper, applied here to a
different rational function. The comparison is pointwise. It
depends on the mark and flags and does not require the equation of
that paper's cover. For isolated tests, Lemma~\ref{irr} permits the use of
\cite[Theorem~3.3]{Spectral}, which is proved there from Theorem~2.1. The six flags are $[D(\omega)]$
for $\omega^6=1$. For $\omega^3=1$ their height is $S_0=S$.
For $\omega^3=-1$ the primitive rows are $(2,-1),(1,1),(1,-2)$
in some order and have height $S_1=S+\frac12\log3$. Both
heights are positive, so the maximum in the arbitrary-weight
version leaves them unchanged. Using the upper reflection sign,
the constant in~\cite[Section~4]{Beal} is
\[
 \Phi_X=\frac{69\log2-7\log3-15\log5-9(\gamma+\log(2\pi))}{18}.
\]
The scalar contacts at two and three are already included in this
expression. We apply~\eqref{eq:xspec} separately to each mark
before averaging.

\begin{lemma}[Removing the stability restriction]\label{lem:unstable}
For the marks above, assume \eqref{eq:xspec} for stable data
with the indicated choice of local tests. Then \eqref{eq:xspec}
holds with that choice for every assignment of weights. In the
unstable case the constant $\Phi_X$ may be replaced by $-\log4$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:unstable}]
For stable data the assertion is the assumed comparison, in the
normalization of~\cite[Theorem~2.1]{Spectral}. Equivalently, the isolated case is half the estimate of
\cite[Corollary~3.5]{Spectral} with $T=4$. In detail, for $q=1/4$,
$\lambda=1-q$, put $F_0(s)=s\log s$ and
$D_0=F_0(2)-2F_0(1+q)+F_0(2q)$. The right hand constant is
\[
 -\frac{\gamma+\log(2\pi)}{2}
 +\frac{-F_0(q)-F_0(\lambda)+D_0/2+
      2\sum_{p^j<4}(\log p)(p^{-j}-q)}{2\lambda},
\]
where $j\ge1$. The sum accounts for the
overlaps of the two slots at $2$ and $3$. Expanding the logarithms
yields exactly $\Phi_X$.

If stability fails, no conjugate of the mark can have excess mass
by Lemma~\ref{irr}. Indeed each gets mass at most $R_0/2$, and
the flags are rational. There must be a flag $\alpha$ of height
$S_\alpha>0$ and mass $W_1$ exceeding the combined mass
$W_2+R_0$ of the other flags and marks. On $\alpha$ bound the
integrand in~\eqref{iso} by $2c-wu$, and elsewhere by $wu$.
All zero-weight tests, including~\eqref{wild:off}, give at most
zero as selected lower bounds. The determinant inequality from
\sref{sec:dcancel} bounds the total contact on $\alpha$ by
$h(P)+S_\alpha$. Discarding the nonnegative charges on other flags,
we obtain
\[
 R_0\sum_v n_vg_v\log p
 \le R_0(h(P)+S_\alpha)-(\log4)(W_1-W_2)-S_\alpha W_1
 \le R_0(h(P)-\log4).
\]
Here $W_1-W_2>R_0$ and $W_1>R_0$, so the flag charge
absorbs $R_0 S_\alpha$. Division by $R_0$ proves the claim.
\end{proof}

\begin{lem}\label{good}
Suppose $N$ is $n$-full with $n\ge13$.
For a place over a prime $p>3$ the mean contribution can be
chosen to satisfy, with $m=v_p(N)$,
\[
 \overline{g_v}\ \ge\
 .050045\,v_p(y^3)
 -\frac38 {\bf1}_{m>0}\max(0,1-m/18).
\]
\end{lem}
\begin{proof}[Proof of Lemma~\ref{good}]
In a neighbourhood of a point in the table, take the parameter
$s$ given by distance in the $U$ coordinate, using $1/U$ at
infinity. The local parameter downstairs is $s^e$ times a unit
power series, where $e$ is the corresponding ramification index.
All centres lie in unramified extensions and all these indices are
units. The unit has an $e$th root after adjoining an unramified
constant, by Hensel lifting. The resulting change of parameter has
unit linear coefficient. Thus a value of positive order $m_0$
downstairs gives $e$ branches of depth $m_0/e$ in a tame field.
If $e\mid m_0$, they are unramified. Outside these three fibres
ordinary simple-root lifting suffices. The determinants of the
row changes at the flags are units at $p$.
When $p\mid x$ all branches therefore allow zero weight and zero
loss, since $2\mid v_p(x^2)$. The same applies to the branches of
index three at $p\mid y$.

At $p\mid y$, put $c=v_p(y^3)\ge3$. The remaining six branches
have contact $c$, three short and three long. The tame estimate
allows $d=c-1$. For $c=3$ the respective weights $1.36$ and
$1.04$ give lower bounds $.819006$ and $.382145$ in~\eqref{iso}.
Indeed the breakpoints are $2/w,4/w$, and the numerator of
\eqref{iso} equals
$w(\log(2/w^2)-S_j)+2w-3/2$.
For an increment in $(c,d)$ by $(s',s')$, increase the weights
by $.48s'$ and $.37s'$. The minimum of linear functions is
superadditive, so one adds at least $s'$ times the value for
$(c,d)=(1,1)$ at the indicated new unit weight.
The latter values exceed $.30977$ and $.15530$, respectively,
by direct integration at $1/w$. Dividing the sum of the two
bounds by eight gives at least $.050045c$.

If $p\mid N$, the six branches above zero in the $U$ coordinate
have depth $m/6\ge1$. The other eighteen have depth $m/18$ in
the inverse coordinate. The tame coefficient estimate and the
unit determinant of $D$ give first-order valuation at least
$\min(0,m/18-1)$ there. In~\eqref{iso} at zero weight the
loss is at most half the negative part in absolute value. The
factor $18/24$ proves the claimed coefficient.
\end{proof}

\subsection{The degree twenty-four cover at two and three}\label{wild:section}

We allow $x^2+y^3=N$ with $xyN\ne0$, $\gcd(x,y)=1$ and every
positive prime order of $N$ at least $n$, where $n\ge13$. The
case $N=z^n$ is included for either sign of $z$.
We keep $a=U^6$, $G=27a^2-18a-1$, and write
\begin{equation}\label{wild:basic}
       g=\frac{x^2}{N}=\frac{G^2}{64a},\qquad
       1-g=\frac{y^3}{N}=\frac{(9a-1)^3(1-a)}{64a}.
\end{equation}
At a fixed place above $p$ let $\nu$ denote its valuation normalized
by $\nu(p)=1$. All means below give each of the twenty-four marks
weight $1/24$. We normalize gains in units of $\log p$.
Denote the gain from the frequency profile $2\mathbf 1_{[1,4)}$
by $g_v$, and put
\[
 \epsilon_2(U)=0,\qquad
 \epsilon_3(U)=
 \begin{cases}
 \min\{1/2,\nu(1-U)\}&\nu(U)\ge0,\\
 0&\nu(U)<0.
 \end{cases}
\]
These numbers account for making the row
$(1-U,\zeta-\zeta^2U)$ primitive after scaling by $1/U$ when
$\nu(U)<0$. In particular they do not include a correction from
the leading coefficient of the equation for $U$.

\begin{lem}\label{wild:bounds}
For $p=2,3$ the local tests can be chosen to satisfy
\[
 \overline{g_v+\epsilon_p(U)}
    \ \ge\ .050045\,\nu(y^3)-b_p,\qquad
 \begin{array}{c|cc}
      &b_2& b_3\\ \hline
   n\ge13&3/8&71/144\\
   n\ge18&.30027&7/18 .
 \end{array}
\]
\end{lem}

\begin{proof}[Proof of Lemma~\ref{wild:bounds}]
We use the first-order coefficient $\partial$ of the chosen
brackets as in~\cite[Sections~4--6]{Beal}, and denote its logarithmic
version by $\mathcal D q=(\partial q)/q$ for $q\ne0$. All uses of this notation
respect the following distinction. On products and quotients we
can choose compatible brackets, or work modulo integral errors for
the logarithmic coefficients. If $b=c+d$ with all arguments integral,
$\partial b-\partial c-\partial d$ is integral. Thus passage to
$\mathcal D b$ in this identity can lose $\nu(b)$ units of valuation.
On a nonzero element of an unramified extension, $\mathcal D$ has valuation
at least $-1$, and on a unit of this extension it is integral.
The bound $-1$ for $\mathcal D$ also holds in a tame extension. These facts
follow from the first-order coefficient lemma in~\cite[\S4]{Beal}.

For reference, if the integral coordinate $s$ of the mark in a
unimodular chart satisfies $\nu(\partial s)\ge-\ell$ with $\ell\ge0$,
the zero-weight test of~\cite[Lemma~5.2]{Beal} gives
\begin{equation}\label{wild:off}
 g_v\ge
 \begin{cases}
 \min(0,1/3-\ell/2)&p=2,\\
 -5\ell/18+\min(0,(1-2\ell)/9)&p=3 .
 \end{cases}
\end{equation}
We recall a proof of exactly the zero-weight improvement used here,
specializing~\cite[Lemmas~4.2 and 5.2]{Beal}. This calculation may
be skipped for Proposition~\ref{prop:isolated}. Write
$A=A_{\rm inf}$, $D_s=\partial s$ and $b_*=\theta(b)$ for
$b\in A$. At the two
frequencies $u,pu$ the second pair of layers is counted with factor
$1/p$. With both columns integral, read the lower pair first. Its
sum of pivots is $\min(0,\delta)$ for $\delta=\nu(D_s)$. The common
kernel consists of columns
\[
   (-\langle s\rangle z_0+\xi y_0,z_0),\qquad y_0,z_0\in A,\qquad
   (y_0)_*=-D_s (z_0)_*.
\]
Write $Z=\varphi z_0$, $Y=\varphi y_0$, $\Delta=\langle s\rangle-\langle s\rangle^p$,
$B=\varphi\xi=\xi+B_0$ with $B_0=\langle p\rangle-\langle p\rangle^p$.
After transporting the upper slot by Frobenius its output modulo
$\xi^2$ is $BY+(\Delta+\xi D_s)Z$, with the coefficient of $\xi$
interpreted in the residue field of the first-order thickening.
One has $\nu(B_*)=1$ and $\nu(Z_*)\ge\min(1,p\nu((z_0)_*))$, by
subtracting a bracket of $(z_0)_*$ before applying Frobenius.

If $\delta\ge-1/p$, then $\nu(Z_*)\ge p\max(0,-\delta)$.
The first upper pivot cancels the possible negative lower contribution.
On its kernel $BY+\Delta Z$ belongs to $\xi A$, and $D_s Z_*$
is integral, so the second upper pivot is nonnegative.
Otherwise let $t=-\delta>1/p$. Write
$z_0=-\langle1/D_s\rangle y_0+\xi v_0$, whence $Z=-hY+BV$ with
$h=\langle1/D_s\rangle^p$, $V=\varphi v_0$. The first upper pivot
is at least one, and on its kernel
\[
       B_*(Y_*+\Delta_* V_*)=\Delta_*h_*Y_* .
\]
In particular $\nu(Y_*+\Delta_*V_*)\ge pt-1$. The term
$B_0(Y+\Delta V)-\Delta hY$ has zero evaluation and is divisible by
$\langle p\rangle$, since $\nu(h_*)=pt>1$ and $h$ is a bracket.
It is therefore divisible by $\xi\langle p\rangle$.
The remaining coefficient $Y_*+\Delta_*V_*+D_sZ_*$ has valuation at
least $\min(pt-1,1-t)$. Thus the total for the pair is at least
\[
 -t+\frac{1+\min(pt-1,1-t)}{p}=\min(0,(2-(p+1)t)/p).
\]
This bound is still valid with $t$ replaced by $\ell$ in both
cases. The lower members have $du/u^2$-measure $1/2$ at two and
$1/4$ at three. The unpaired part has measure zero and $5/12$,
respectively, and contributes at least $-\ell$ per unit measure.
Dividing by $3/2$ gives~\eqref{wild:off}.

Write $U_0=U$ or $1/U$, choosing an integral value. At two a
nonpositive bound on $\nu(\partial U_0)$ passes to the chart,
since the matrix of the row is invertible over the unramified
integers. At three, when $U_0$ does not reduce to $1$, we have
\begin{equation}\label{wild:chart}
 \nu(\partial s)\ge\min\{-1/2,\nu(\partial U_0)+1/2\}.
\end{equation}
Indeed the coefficient of $\partial U_0$ in the quotient of the
two coordinates is, up to sign, $(\zeta-\zeta^2)/(1-U_0)^2$.
The other coefficients involve derivatives of the cube roots
of unity in a tame quadratic extension.

We use the increment calculation from Lemma~\ref{good}, as in~\cite[\S5]{Beal}.
On a short or long flag the lower bound for the isolated gain
increases by at least $.30977\,s'$ or $.15530\,s'$, respectively,
when the contact and its derivative bound both increase by $s'\ge0$.
In particular a short and a long family of equal sizes give mean
gain at least $2(.10009)c$ on their union when $c\ge3$ and the
derivative bound is $c-1$. Indeed at $c=3$ the respective lower
bounds are $.819006$ and $.382145$, and their average increment
per unit exceeds $.20018$.

\paragraph{A prime divisor of $N$.}
This part treats both primes. Put $m=\nu(N)\ge13$ and
$k=\nu(a)$. Since $\nu(g)=-m$, one root $a$ of the quartic
in~\eqref{wild:basic} has positive valuation and the other three
have negative valuation. More precisely,
\[
\begin{array}{c|cc}
     & k>0 & h=-k>0\\ \hline
 p=2 &m-6&m/3-2\\
 p=3 &m& m/3+2 .
\end{array}
\]
For $p=2$ the constant or leading term of $G$ dominates according
as $k>0$ or $k<0$, and $k=0$ would give $\nu(g)\ge-6$.
For $p=3$ the constant dominates for $k>-3/2$ and the leading
term for $k<-3/2$. At equality $\nu(g)\ge3/2$.
In each case $a=G^2/(64g)$ gives a unique positive-valuation root
over $\mathbb Q_p$ by simple-root lifting from zero.
This proves the multiplicities as well.

For that root, $6\mathcal D U=\mathcal D a$ with compatible brackets and hence
$\nu(\partial U)\ge k/6-2$. On the other three put $b=1/a$,
$V=1/U$, so $b=V^6$. We have
\[
 b^3=\frac{27^2}{64g}\,J^2,\qquad J=1-2b/3-b^2/27 .
\]
The last two terms of $J$ have valuation greater than one at the
respective values of $h$. Consequently
\[
 \mathcal D J=\frac{-2b/3-2b^2/27}{J}\,\mathcal D b
                   \pmod{\mathcal O_{\mathbb C_p}}.
\]
To justify the congruence, apply the additive rule to the three
integral terms before division by $J$. Their rational multipliers
have logarithmic coefficients of valuation at least $-1$, so the
errors contributed by them are integral. The displayed coefficient
of $\mathcal D b$ has valuation greater than one. On taking logarithmic
coefficients of the equation for $b^3$, the multiplier of $\mathcal D b$
has valuation $\nu(3)$. The rational factor contributes valuation
at least $-1$. Hence $\nu(\mathcal D b)\ge -1-\nu(3)$ and
\[
                 \nu(\partial V)\ge h/6-2-\nu(3).
\]
At two these bounds allow $\ell=5/6,29/18$ respectively for the
positive and negative branches when $m\ge13$, and $\ell=0,4/3$
when $m\ge18$. At three, by~\eqref{wild:chart}, they allow
$\ell=1/2,13/9$ and $\ell=1/2,7/6$, respectively.
Using~\eqref{wild:off} with weights $1/4,3/4$ gives losses at most
$3/8,71/144$ at two and three for $m\ge13$, and at most
$1/4,7/18$ for $m\ge18$.

\paragraph{Two when $N$ is odd.}
The constant and leading terms of $G$ show that $\nu(g)<0$
if $\nu(a)\ne0$, so $a$ is a unit. Put $V_0=3U^3$, $d=V_0^2-1=9a-1$,
$r=\nu(y^3)$ and
\[
      Q=\frac{V_0^4-6V_0^2-3}{8V_0},\qquad Q^2=g.
\]
Since $d^3(8-d)=64(1+d)(1-g)$, the valuations of $d$ and $8-d$
are as follows.
\[
\begin{array}{c|cc}
 r&\nu(d)&\nu(8-d)\\ \hline
 0&3/2&3/2\\
 3&9/4&9/4\\
 6&3&3\\
 r\ge9& 3&r-3\\
 r\ge9& 1+r/3&3
\end{array}
\]
Indeed the two valuations agree if either is less than three,
and their minimum is three otherwise. Since $V_0$ reduces to one,
choose a sign $\epsilon$ making $w=\epsilon V_0-1$ have largest
valuation. Write $t=\nu(w)$ and $u=\nu(w+4)$. We have $\nu(w+2)=t$
if $t<1$ and $\nu(w+2)=1$ if $t>1$. The case $t=1$ would give
$\nu(d)=2$ and does not occur. Since $d=w(w+2)$, the successive
values of $t$ in the table are $3/4,5/4,2,2,r/3$.

The identity
\[
          w^3(w+4)=8(1+\epsilon Q)(1+w)
\]
is useful because $\mathcal D (1+\epsilon Q)$ has valuation at least $-1$.
For $r>0$ this follows from $Q\in\mathbb Q_2$, since
$g\equiv1\bmod8$. For $r=0$ we have $\nu(Q)\ge1$,
$\nu(\mathcal D Q)\ge-2$ by squaring, and $1+\epsilon Q$ is a unit.
Taking logarithmic coefficients, we obtain
\[
 \nu\left(\left(3+\frac{w}{w+4}-\frac w{1+w}\right)\mathcal D w\right)
                       \ge -\max(1,u).
\]
Here dividing the additive rule for $w+4$ by $w+4$ costs $u$,
and the rule for $1+w$ costs nothing. The multiplier equals
$3(w+2)^2/((w+4)(1+w))$. Hence
\[
       \nu(\partial w)\ge
           t-\max(1,u)-2\nu(w+2)+u.
\]
For $t<2$ we have $u=t$, so the bounds for the first two rows
are $-1,-3/4$. For $t\ge2$ we have $u\ge2$, and obtain $t-2$.
These nonpositive bounds, truncated at zero if necessary, pass
to $\partial U$ since $V_0=3U^3$ and $3U$ is a unit.
By~\eqref{wild:off} the losses before adding the target are at
most $1/6,1/24,0$ in the first three rows and zero in the last two.
For $r=0,3,6$ the resulting losses including the target are thus
at most $.30027$.

For $r\ge9$ the branch with $\nu(8-d)=r-3$ contains a quarter of
the fibre. Indeed, writing $a=1+8B$ gives
\[
             -B(1+9B)^3/(1+8B)=(1-g)/64,
\]
with a unique lift of $B=0\bmod2$ by Hensel's lemma. Here
$\nu(a-1)=r-3$, so $U^3=\pm\sqrt a$ lies in $\mathbb Q_2$ at
depth $r-4$ from the corresponding sign. Taking cube roots is
unramified and gives three short and three long flags with
contact $c=r-4$ and derivative bound $c-1$. The gain contributed
by this quarter to the whole mean is at least $.050045(r-4)$,
leaving loss at most $.20018$.

\paragraph{Three when $3\nmid N$ and $3\mid x$.}
Here $\nu(g)$ is a positive even integer. The constant and leading
term comparison for $G$ above shows that $\nu(a)=-3/2$.
Let $\pi^4=3$ and write $V=1/U$ and $V^3=\pi^3 E$, where
$E$ is a unit. Taking one of the two square roots of $g$ gives
\[
           1-2\pi^2 E^2-E^4=8\pi^{-3}\sqrt g\,E^3 .
\]
The square root belongs to an unramified extension of $\mathbb Q_3$
and has valuation at least one. After adjoining $\pi$ the equation
reduces to $1-E^4=0$ with simple roots. Thus $E$ lies in a tame
extension of ramification index four. We get
$\nu(\mathcal D E)\ge-3/4$ from the tame coefficient lemma.
Also $\mathcal D (\pi^3)$ is integral, since $\nu(\mathcal D \pi)\ge-1$ and
$\nu(3)=1$. Applying $3\mathcal D V=\mathcal D (\pi^3)+\mathcal D E$ gives $\nu(\mathcal D V)\ge-7/4$ and
$\nu(\partial V)\ge-3/2$. Equation~\eqref{wild:chart}
allows $\ell=1$, giving loss at most $7/18$.

\paragraph{Three when $3\nmid xN$.}
Put $r=\nu(y^3)\in\{0,3,6,\ldots\}$. Since $\nu(g)=0$,
the same comparison gives one root with $\nu(a)=0$ and three
with $\nu(a)=-2$. Indeed $G^2-64ag$ reduces to $1-ag$, giving
a simple root in $\mathbb Q_3$, and all other roots have negative
valuation, necessarily $-2$.

On the three negative branches put $B=9a$, $d=B-1$ and $V=1/U$.
Then $B$ and $9-B$ are units and
\[
       1-g=\frac{d^3(9-B)}{64B},\qquad \nu(d)=r/3.
\]
The congruence $\mathcal D (3^j u)\equiv j/3$ modulo integral elements
for $u\in\mathbb Z_3^\times$ shows that $\mathcal D (1-g)$ is integral. Indeed $1-g$
belongs to $\mathbb Q_3$ and $\nu(1-g)$ is divisible by three.
Since $B=1+d$ and $9-B=8-d$ are units, the additive and
multiplicative rules give
\[
        \left(3-\frac{9d}{B(9-B)}\right)\mathcal D d
                          \in\mathcal O_{\mathbb C_3}.
\]
The multiplier has valuation one. Thus $\nu(\mathcal D d)\ge-1$, giving
$\nu(\mathcal D B)\ge-1$ whether $r=0$ or $r>0$. Now $V^6=9/B$, so
$\nu(\mathcal D V)\ge-2$ and $\nu(\partial V)\ge-5/3$.
The value $\ell=7/6$ in~\eqref{wild:chart} gives loss $17/36$
on these branches before including the target.

For the unit root and $r=0$ reduction gives $a\equiv-1\bmod3$,
since $g$ is a unit different from one on reduction. Thus
$U^3$ is an unramified unit and $U$ does not reduce to one.
The bound $\nu(\partial U)\ge-1$ allows $\ell=1/2$ in
\eqref{wild:chart}. The total loss is at most
$(3\cdot17+5)/144=7/18$.

For the unit root and $r\ge3$ we have $\nu(a-1)=r$, and $U^3$
lies in $\mathbb Q_3$ at depth $r$ from its sign. Apply the
cube-root calculation of~\cite[Lemma~6.3]{Beal} over
$\mathbb Q_3(\zeta)$. For $j=0,1$ the two signs give short and
long flags with contact $c=r-3/2+j$, derivative bound $c-1$ and
height correction $(1-j)/2$. Indeed write $\sigma=(-1)^j$,
$\rho=\zeta-\zeta^2$ and $U=\sigma(1+\rho X)$. The equation
$X^3-\rho X^2-X=(\sigma U^3-1)/\rho^3$ has simple reduction.
Thus all roots lie in an unramified extension of $\Q_3(\zeta)$.
The nearest root of the sign is at depth $r-1$, since the other
distances have valuation $1/2$. The determinant adds $1/2$ and
the two row normalizations together subtract $1-j$. The tame
bound now applies to the chart. At $r=3$ the isolated tests with weights
$1/2,3/4$ give gains greater than $.226,.2855$, respectively,
by~\eqref{iso}. The numerators before division by $3/2$ are
$3/8-S_0/2$ and $(3/4)\log2+3/8-(3/4)S_1$ respectively.
Each sign represents one eighth of the fibre. Including the
correction, the contribution from these two sets is at least
\[
       \frac{.226+.2855+1/2}{8}
              +\frac{.30977+.15530}{8}(r-3).
\]
The slope exceeds $.050045$. After including the other three
quarters the loss is at most
\[
       3(.050045)+\frac34\frac{17}{36}
                        -\frac{.226+.2855+1/2}{8}<7/18 .
\]
This exhausts the local cases.
\end{proof}

\section{Combining the two height inequalities}\label{combine}
We retain the contribution of the individual orders before replacing
them by the least allowed order. This gives extra information at
thirteen when many orders are larger.

\begin{prop}\label{twentyfour}
Assume Hypothesis~\ref{hyp:main}\textup{(ii)}. Let $n\ge13$ and
suppose that $N$ is $n$-full. Put $\kappa=.050045$ and
\[
   P_N=\frac38\sum_{\substack{p>3\\p\mid N}}
                \max\{0,1-v_p(N)/18\}\log p,\qquad
   D_n=\frac38\max\{0,1/n-1/18\}.
\]
Let $b_2,b_3$ be the bounds from Lemma~\ref{wild:bounds},
using its second row when $n\ge18$.
Then $P_N\le D_nL$ and
\begin{equation}\label{top}
 \kappa Y_3 <
 H/24+P_N+\tfrac14\log 3+.571-.31891+
                         b_2\log2+b_3\log3.
\end{equation}
\end{prop}
\begin{proof}[Proof of Proposition~\ref{twentyfour}]
The first assertion follows prime by prime on multiplying
$D_n$ by $v_p(N)$. Average~\eqref{eq:xspec} over the complete
fibre. Only finitely many places contribute for each of the $24$ marks. Add
the mean primitive correction at three to both sides. The terms
on the left are bounded below by Lemmas~\ref{good} and
\ref{wild:bounds}, and $\sum_p v_p(y^3)\log p=Y_3$.
Apply Lemma~\ref{mean} on the right.
\end{proof}

The next step eliminates $L$ between the two comparisons. The
sign of the coefficient of $H$ after elimination is decisive.
At order thirteen we retain a small positive margin. At order
eighteen the pole contribution $P_N$ disappears altogether.

\begin{proof}[Proof of Theorem~\ref{r6:height}]
Keep $\kappa=.050045$ and $D_n,b_2,b_3$ from
Proposition~\ref{twentyfour}. Set $\alpha_n=3e_n$. In this argument and its immediate corollary put
$b=\kappa-1/24$ and
\[
 C_n=.571-.31891+\tfrac14\log3+b_2\log2+b_3\log3+\kappa\log2.
\]
We have $\alpha_n>1$ and
$\alpha_n L<H+3.32469$ by Proposition~\ref{prop:dcancel}.
Suppose first that $|y|^3<M/2$. If $M=|N|$ then $L=H$.
Otherwise $M=x^2$ and $|N|\ge M-|y|^3>M/2$.
In either case
\[
       H<\frac{3.32469+\alpha_n\log2}{\alpha_n-1}
            \le\frac{3.32469+\alpha_{13}\log2}{\alpha_{13}-1}<93.
\]
For $|y|^3\ge M/2$ we have $Y_3\ge H-\log2$ and obtain
\[
       bH<C_n+P_N\le C_n+D_n L.
\]
Since $L<(H+3.32469)/\alpha_n$, this gives
\[
 (b-D_n/\alpha_n)H<C_n+3.32469\,D_n/\alpha_n .
\]
Since $D_n$ is nonincreasing and $\alpha_n$ increases,
$b-D_n/\alpha_n\ge b-D_{13}/\alpha_{13}>.00070$.
Consequently
\begin{equation}\label{num}
 H<\frac{\alpha_n C_n+3.32469 D_n}{\alpha_n b-D_n}.
\end{equation}
Here $C_n<1.36304$ for $13\le n<18$ and $C_n<1.19681$
for $n\ge18$. The following lower bounds on $\alpha_n$ suffice
in~\eqref{num}, using monotonicity of the right side.
\[
\begin{array}{c|rrrrrr}
 n&13&14&15&16&17&18\\ \hline
 \alpha_n>&1.043828&1.052243&1.059021&1.064562&1.069150&1.072991\\
 H<&1980&509&311&232&190&143
\end{array}
\]
For $n\ge18$, $D_n=0$ and the bound is constant.
For the displayed bounds, use the logarithm estimate in
Section~\ref{sec:dcancel}, with its sum extended through $j=21$
and remainder at most $2r^{45}/(45(1-r^2))$.
\end{proof}

\begin{cor}\label{cor:full}
Subject to Hypothesis~\ref{hyp:main}, if $|N|>1$ then it has
a prime divisor of order at most $206$. For $13$-full $N$
with $H\ge93$ one has the more precise restriction
\[
 \sum_{\substack{p>3\\13\le v_p(N)\le17}}
   (18-v_p(N))\log p>48(bH-C_{13}).
\]
\end{cor}
\begin{proof}[Proof of Corollary~\ref{cor:full}]
If all orders were at least $207$, then $L\ge207\log2>143$,
contrary to the theorem. For the second assertion use the second
case of the proof with the exact value of $P_N$.
\end{proof}

\subsection{Exponent thirty-one using isolated layers}\label{sec:isolated}
We show that the same bound for $31$ survives the removal of
the two-frequency estimate~\eqref{wild:off}. This distinction matters
because the main comparison is a global input, whereas the extra
gain at zero weight is a separate local calculation.

\begin{prop}\label{prop:isolated}
Assume Hypothesis~\ref{hyp:weak}. If every prime of $N$ has order at least $31$, then $H<143$.
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:isolated}]
At zero weight and with derivative bound $-\ell$, use
$g_v=-\ell/2$ from~\eqref{iso}. At positive weight all the tests
in the proof of Lemma~\ref{wild:bounds} were already isolated.
Write $r=v_p(y^3)$ and $B_p=\kappa r-\overline{g_v+\epsilon_p(U)}$.
For $2\mid N$ the isolated cost is at most $(3/4)(4/3)/2=1/2$.
For $2\nmid N$ the same branch estimates give
\[
 \begin{array}{c|cccc}
 r&0&3&6&\ge9\\\hline
 B_2\text{ at most}&1/2&3\kappa+3/8&6\kappa&4\kappa
 \end{array}
\]
Thus $B_2\le b'_2=3\kappa+3/8=.525135$.

For $3\mid N$, or $3\nmid xN$ and $r=0$, the two branch types have
$\ell=1/2$ and $7/6$ with proportions $1/4$ and $3/4$. Their
average cost is $(1/4)(1/4)+(3/4)(7/12)=1/2$.
For $3\mid x$ the bound is also $1/2$. When $3\nmid xN$ and
$r\ge3$ the slope of the gain beyond $r=3$ exceeds $\kappa$.
Consequently
\[
 B_3\le3\kappa+\tfrac34\cdot\tfrac7{12}
             -\tfrac18(.226+.2855+1/2)<1/2 .
\]
We may therefore take $b'_3=1/2$. Finally $P_N=0$ since
every positive order in $N$ exceeds $17$.

We recover the extra cost by using the actual size of the sum in
the mean height. Suppose $H\ge143$. By the degree-six estimate
$\alpha_{31}>1.09396$ and
\[
 L-H<\frac{H+3.32469}{1.09396}-H
       \le \frac{143+3.32469}{1.09396}-143<-\log 10000 .
\]
Write $\eta=|N|/M<10^{-4}$. Since the other two terms differ in
magnitude by at most $|N|$, we have $c=x^2/M\ge1-\eta$ and
$Y_3\ge H-\log(10000/9999)$. Let $F$ and $R$ be as in the proof of
Lemma~\ref{mean}. On both circles $|T|=\rho$, with
$\rho=2\cdot10^{-6}$ and $\rho=9$, we have
\[
 |(N/M)G(T)^2|
 \le 10^{-4}(27\rho^2+18\rho+1)^2
 <64(1-10^{-4})\rho\le|64cT|.
\]
By Rouch\'e's theorem there is just one zero inside either circle.
One root has modulus below $2\cdot10^{-6}$ and the other three have
modulus above $9$. The coefficient norm of $F$ is now below $64.01$,
since its square is at most
\[
 10^{-8}(729^2+972^2+270^2+1)+(64+36\cdot10^{-4})^2 .
\]
The argument of Lemma~\ref{mean} gives
\[
  R<\frac{\log64.01+3\log(1.013)+9\log(1.481)}{24}<.323 ,
\]
using $.013^3>2\cdot10^{-6}$ and $.481^3>1/9$.
Substituting these bounds in the proof of~\eqref{top} gives
\begin{align*}
 (\kappa-1/24)H
 &<.323-.31891+\tfrac14\log3+.525135\log2
       +\tfrac12\log3+\kappa\log(10000/9999)\\
 &<1.19206<143(\kappa-1/24),
\end{align*}
a contradiction. This argument uses neither a small-base assumption
nor the stronger local estimate.
\end{proof}

For a primitive solution with $N=z^{31}$ and $|z|\ge2$, the bounds
$31\log |z|\le H<143<31\log101$ give $|z|\le100$.
\subsection{Isolated tests for the full classification}
The following refinement uses the same cancellation estimate at
orders starting at $17$. Its slightly weaker constant at $18$ is
sufficient for the bounded fifth-power argument.

\begin{prop}\label{prop:isolatedall}
Under Hypothesis~\ref{hyp:weak}, an $n$-full value $N$ with
$|N|>1$ satisfies
\[
 H<180\quad(n\ge17),\qquad H<154\quad(n\ge18).
\]
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:isolatedall}]
Use $\kappa=.050045$, $b=\kappa-1/24$ and $D_n$ as in the proof
of the main height theorem. The portion of Lemma~\ref{wild:bounds}
needed here consists only of the chart derivative estimates and
the positive-weight isolated tests. We first give losses valid at
both thresholds. At a prime of $N$ with $m\ge17$, the quantities
$\ell$ for the two kinds of branches admit the following bounds.
The last column gives the resulting loss with the isolated
test $-\ell/2$.
\[
\begin{array}{c|ccc}
 p &\nu(a)>0&\nu(a)<0&(\ell_++3\ell_-)/8\\ \hline
 2&1/6&25/18&13/24\\
 3&1/2&11/9&25/48
\end{array}
\]
Indeed the bounds at two are the nonnegative parts of
$2-(m-6)/6$ and $2-(m/3-2)/6$ at $m=17$. At three the
inverse-coordinate bound is
$3-(m/3+2)/6-1/2$ with a floor of $1/2$
by~\eqref{wild:chart}. The direct-coordinate bound there is $1/2$.
When $p\nmid N$, all rows of the preceding isolated calculation
are unchanged. Their losses are at most $.525135<13/24$ and
$1/2<25/48$, respectively. Thus one can use these new constants
in~\eqref{top} with $R$ from Lemma~\ref{mean} in place of $.571$.

Suppose first $n=17$ and $H\ge180$, or else $n\ge18$ and
$H\ge154$. Write $(A,T)=(1.069150,180)$ in the first case and
$(1.072991,154)$ in the second. The degree-six comparison implies
\[
 L-H<\frac{H+3.32469}{A}-H\le\frac{T+3.32469}{A}-T<-7.
\]
In particular $\eta=|N|/M<10^{-3}$, $x^2/M\ge1-\eta$ and
$Y_3\ge H-\log(1000/999)$. For the quartic of Lemma~\ref{mean},
both radii $\rho=2\cdot10^{-5}$ and $\rho=3$ satisfy
\[
 10^{-3}(27\rho^2+18\rho+1)^2
          <64(1-10^{-3})\rho .
\]
Rouch\'e's theorem therefore puts one root inside the smaller
circle and the remaining three outside the larger one. The square
of the coefficient norm is bounded by
\[
 10^{-6}(729^2+972^2+270^2+1)+(64+.036)^2<64.06^2.
\]
Since $.028^3>2\cdot10^{-5}$ and $.694^3>1/3$, Lemma~\ref{mean}
now gives
\[
 R<\frac{\log64.06+3\log(1.028)+9\log(1.694)}{24}<.375.
\]
Use this estimate in the averaged comparison and subtract $H/24$.
The exact prime-order penalty $P_N$ is bounded by $D_nL$, so
\begin{align*}
 bH-D_nL
 &<.375-.31891+\tfrac{13}{24}\log2
       +\tfrac{37}{48}\log3+\kappa\log(1000/999)\\
 &<1.279.
\end{align*}
On the other hand, $b-D_n/A>0$ and hence
\[
 bH-D_nL\ge bT-D_n(T+3.32469)/A>1.290 .
\]
For the last inequality the lower endpoints exceed $1.297$ when
$D_n=1/816$ and $1.2902$ when $D_n=0$. The decimal bounds above
follow from the logarithmic series of Section~\ref{sec:dcancel},
using $22$ terms. This is the desired contradiction.
\end{proof}

The following finite argument is independent of both covers.

\section{A finite range independent of the spectral comparison}
\label{sec:trace}

This section bounds the base alone. Thus arbitrarily large cancellation
between the square and the cube is allowed. It uses modularity in the
form proved by Freitas, Naskr\k{e}cki and Stoll and elementary descents
for the residual possibilities.

\begin{thm}\label{thm:trace}
Let $p\ge13$ be prime and let $x^2+y^3=z^p$ with $x,y,z$ nonzero
coprime integers. The only triples are $(\pm3,-2,1)$ in the following
ranges.
\begin{enumerate}
\item $|z|^p\le 10^{66}$.
\item $|z|^p\le 10^{87}$ and either $p\ge17$ or $|z|=a^k$ for
some integers $a\ge1$ and $k\ge2$.
\end{enumerate}
\end{thm}

In particular, for $x^2+y^3=w^n$ where $n$ has a prime divisor
$p\ge13$, write $z=w^{n/p}$. Except at $n=13$ itself, the second
bound applies whenever $|w|^n\le10^{87}$. The terminal condition
$z=1$ means $w=1$ or, when $n$ is even, $w=-1$.

\subsection{Removing signed sixth powers}
\begin{lemma}[Signed sixth powers]\label{lem:signed6}
For any integer $p\ge1$, a primitive nonzero solution of
$x^2+y^3=z^p$ with $|z|$ a sixth power satisfies
$(x,y)=(\pm3,-2)$ and $z^p=1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:signed6}]
Let $|z|=m^6$ with $m\ge1$, $e=\operatorname{sgn}(z^p)$. Then
$(X,Y)=(-y/m^{2p},x/m^{3p})$ lies on $Y^2=X^3+e$.
We recall the small descent to keep this reduction independent of
any general result on rational powers. Put $u=X+e$. The equation
becomes $Y^2=u(u^2-3eu+3)$, with two-isogenous model
$Y'^2=v(v^2+6ev-3)$. In the elementary two-isogeny descent
\cite[Chapter~III]{ST}, the map on $Y^2=u(u^2+Au+B)$ sends a point with
$u\ne0$ to $u$ modulo squares, infinity to $1$ and $(0,0)$ to $B$.
Its kernel is the image of the dual isogeny. Every class has a
squarefree representative $b\mid B$, since outside $B$ the valuation
of $u$ is even. For a point with $u\ne0$, substituting $u=bh^2/l^2$
in lowest square coordinates gives
\[
 c^2=bh^4+Ah^2l^2+(B/b)l^4,\qquad \gcd(h,l)=1 .
\]
On the original model the image is $\{1,3\}$ by positivity of the
quadratic factor. On its partner it contains $1,-3$ and cannot
contain $-1$. Indeed $c^2=-h^4+6eh^2l^2+3l^4$ first implies
$3\mid c,h$ and then $3\mid l$ modulo nine. This excludes $3$
as well by multiplication by $-3$. The product of the two image
orders equals $4\cdot2^{\operatorname{rank}}$ by the isogeny index
formula, since the two quadratic factors have nonsquare discriminants
$-3,48$. Thus both ranks vanish.

The group orders at $5,7$ are $6,12$ for $e=1$ and $6,4$ for
$e=-1$. At either good odd prime the kernel of reduction has no
rational torsion by the formal logarithm~\cite[Chapters~IV and VII]{Sil}. Hence the lists consisting
of infinity and respectively
\[
 (-1,0),\ (0,\pm1),\ (2,\pm3)
 \qquad\text{or}\qquad (1,0)
\]
are complete. Nonzero entries force $(X,Y)=(2,\pm3)$, and
primitivity gives $m=1$.
\end{proof}

\subsection{The seven comparison curves}
\begin{lemma}[A common curve and twist]\label{lem:tracepair}
Let $p\ge11$ be prime and $|z|>1$ in a primitive nonzero solution
of $x^2+y^3=z^p$. After a possible change of sign of $x$, one
of the seven curves below and a single $d\in\{1,2,3,6\}$
satisfy all the stated congruences at $2$ and $3$, together with
\eqref{trace:good} or \eqref{trace:bad} as appropriate at every
prime $q\ge5$, $q\ne p$. For $p=13$, $13\nmid z$ and
$13\nmid a_{13}(E)$, \eqref{trace:good} also holds at $q=13$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:tracepair}]
Irreducibility follows from~\cite[Proposition~2.4]{FNS}.
It is the hypothesis needed for the prime-level comparison.
Let $F$ be the Frey curve $V^2=U^3+3yU-2x$. By
\cite[Lemma~2.3 and Proposition~2.4]{FNS} a quadratic twist
$F^{(d)}$ has $p$-torsion isomorphic as a Galois module to that of
one of the following curves $E$. We may take $d=1,2,3,6$ by
replacing $x$ by $-x$ if necessary. We give the coefficients in
the equation $V^2+a_1UV+a_3V=U^3+a_2U^2+a_4U+a_6$.
\[
\begin{array}{c|rrrrr}
 E&a_1&a_2&a_3&a_4&a_6\\ \hline
27\mathrm a1&0&0&1&0&-7\\
54\mathrm a1&1&-1&0&12&8\\
96\mathrm a1&0&1&0&-2&0\\
288\mathrm a1&0&0&0&3&0\\
864\mathrm a1&0&0&0&-3&6\\
864\mathrm b1&0&0&0&-24&48\\
864\mathrm c1&0&0&0&24&-16
\end{array}
\]
The sign convention for $d$ is compatible with the Frey curve
because replacing $x$ by $-x$ gives its twist by $-1$. Throughout
the sieve, $E$ denotes a reference curve, independent of the
Galois fields in the height argument.

We use the following necessary conditions from
\cite[Tables~1--3]{FNS}. The even bases occur precisely in the
row $54\mathrm a1$ and $3\mid z$ precisely in the row $96\mathrm a1$.
Indeed these are the multiplicative cases at the respective primes
in those tables. The twists in the rows of conductors $27,54,96$
are respectively even, odd, and divisible by three. At conductor
$27$ we have $z\equiv1\bmod8$. At conductors $96,864$ the residues
of $z$ modulo eight are in $\{1,5\}$ for $d$ odd and $\{1,3,7\}$
for $d$ even. To see this, rows two and three at two give
$x^2\equiv0,4\bmod8$ respectively, with $y\equiv1,5$ for the odd
twists and $y\equiv3,7$ for the even ones. Rows five and six add
only $z\equiv1$ for even twists. At three we use
\[
\begin{array}{c|c}
 E& z^p\bmod9\\ \hline
27\mathrm a1,\ 864\mathrm b1,\ 864\mathrm c1 & 1,4\\
54\mathrm a1,\ 864\mathrm a1 & 2,8
\end{array}
\]
by squaring and cubing the entries of rows three and five, respectively
four and seven, at three. No symplectic refinements are needed.

For each auxiliary prime $q\ge5$ other than $p$ put
$A_q=a_q(E)$, computed from the displayed long Weierstrass model. Explicitly,
\[
 A_q=-\sum_{u\in\F_q}\chi_q\bigl((a_1u+a_3)^2+
              4(u^3+a_2u^2+a_4u+a_6)\bigr),
\]
where $\chi_q$ is the quadratic character extended by zero.
For each $u$, completing the square in $V$ gives one plus the
corresponding character as the number of affine points. Adding
the point at infinity proves the trace formula. If $q\nmid z$, retain
the row precisely when some $a,b\in\F_q$ give
\begin{equation}\label{trace:good}
 a^2+b^3=z^p,\qquad
 -\sum_{u\in\F_q}\chi_q(u^3+3bu-2a)
 \equiv \chi_q(d) A_q\pmod p,
\end{equation}
as required by the trace comparison at good reduction. Indeed the trace of $F^{(d)}$ is
$\chi_q(d)a_q(F)$, as follows from the character sum by the
substitution $u\mapsto du$. The variable
$b$ here is the residue of $y$, and $a$ is that of $x$. Testing all
such pairs may retain residues that do not lift globally. It cannot
discard the reduction of a solution.
If $q\mid z$ require instead
\begin{equation}\label{trace:bad}
                      A_q^2\equiv(q+1)^2\pmod p.
\end{equation}
In fact the twisted discriminant is $-1728 d^6 z^p$ and
$c_4=-144d^2y$ is a unit there, giving multiplicative reduction.
The Tate uniformization~\cite[Chapter V]{Tate} gives semisimplified characters $1$ and the cyclotomic
character up to simultaneous unramified quadratic twist. The
unramified comparison module therefore has trace $\pm(q+1)$.

For the four rows below with $p=13$ and $13\nmid z$ we also use
\eqref{trace:good} at $q=13$. Here both curves have good reduction
and $A_{13}\ne0\bmod13$. We recall the reason that this test
survives at the level prime. The ordinary connected--\'etale sequence
gives one unramified constituent with arithmetic Frobenius eigenvalue
$A_{13}\bmod13$, from the \'etale part on the special fibre, and a
ramified constituent by the determinant. Supersingular reduction
cannot give this module. Indeed, every nonzero point of order $13$
then lies in the formal group and has parameter of valuation
$1/(13^2-1)$ by the Newton polygon of the height-two multiplication
series~\cite[Chapters~IV and V]{Sil}. A stable line would give such a point defined over an
extension of degree at most $12$. Thus the other curve is ordinary
and matching its unramified constituent gives precisely the required
congruence. At $p\mid z$ we never impose a trace test at $p$ itself.
\end{proof}

\subsection{The surviving residue classes}
\begin{lemma}[Finite trace calculation]\label{lem:tracesurvive}
In the ranges of Theorem~\ref{thm:trace}, assume $|z|$ is not
a sixth power. A solution must satisfy
\[
 z^p=2^{2j+1}\quad(9\le j\le155)
 \qquad\text{or}\qquad z^p=-3^m\quad(m\ge16).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:tracesurvive}]
Use Lemma~\ref{lem:tracepair} with $(p,z,E,d)$ fixed throughout
the intersection of residue conditions.
After removing the signed sixth powers, $|z|\ge2$ gives
$2^p\le10^{87}<2^{290}$. For each prime in this range generate both
signs up to the appropriate integer root. At $13$ the two upper
limits for $|z|$ are $119377$ and $4923882$. Between these limits
generate both signs of $a^k$ with $2\le k\le22$, $a\ge2$, discarding
duplicates. The bound on $k$ follows from $2^{23}>4923882$.
Test every prime $5\le q\le241$ except $p$, and finally
\eqref{trace:bad} for all remaining prime divisors of $z$ outside
$2,3,p$. For efficiency a trace table for a nonzero right side $w$
also serves for $s^{12}w$ for $s\in\F_q^\times$, since scaling
$(a,b)$ by $(s^6,s^4)$ induces an isomorphism of the two Frey curves
via $(U,V)\mapsto(s^2U,s^3V)$. The counts are
\[
\begin{array}{r|r|r|r|r}
 p&\text{signed bases}&\text{rows after }2,3&
 \text{rows after }q\le241&\text{after divisors}\\ \hline
13&242736&645818&18&11\\
17&262212&695575&5&4\\
19\le p\le283&92770&245661&45&45
\end{array}
\]
A row here specifies $p,z,E,d$. Four of the sixty rows fail the
additional test at $13$. The last two columns give the required and
available traces before reduction modulo $13$.
\[
\begin{array}{r|c|r|r|r|l}
z&E&d&z\bmod13&\chi_{13}(d)A_{13}&\text{available}\\ \hline
3,\ 1594323&96\mathrm a1&6&3&2&-2,-1\\
-52379&864\mathrm c1&1&11&1&-4,-2,2\\
657721&864\mathrm c1&6&12&-1&-3,5,6
\end{array}
\]
Of the remaining rows, $37$ have $z^p=2^{2j+1}$ with
$9\le j\le155$, and $18$ have $z^p=-3^m$ with $m\ge16$.
The final row has $p=13$, $E=864\mathrm c1$, $d=3$ and
$z=3853369=1963^2$.

For this last row the odd twist in row three at two of
\cite[Tables~1 and~3]{FNS} gives even $x$ and odd $y$.
Put $D=1963^{13}$. Then $D+x,D-x$ are odd coprime integers
with product $y^3$, hence cubes $u^3,v^3$. Thus $u^3+v^3=2D$.
The integer $a=u+v$ is a positive divisor of $2D$ since
$u^2-uv+v^2>0$. Necessarily
\[
 8D/a-a^2=3(u-v)^2 .
\]
For $a=2^i13^j151^k$, $0\le i\le1$, $0\le j,k\le13$, none
of the $392$ choices gives three times an integer square.
Explicitly, for $b=8D/a-a^2$ discard $b<0$ or $3\nmid b$.
For every surviving $a$ the integer
$t=\lfloor\sqrt{b/3}\rfloor$ satisfies $3t^2<b$. This rules
out the final row.
\end{proof}

\subsection{Negative powers of three}
\begin{lemma}[Negative powers of three]\label{lem:negthree}
There are no coprime nonzero integers $x,y$ with
$x^2+y^3=-3^m$ and $m\ge16$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:negthree}]
Write $m=2h$ or $2h+1$, $h\ge8$, and put $D=1$ or $3$ respectively.
Then $x^2+D3^{2h}=(-y)^3$ with $3\nmid x$. Odd $x$ would give a cube
congruent to $2$ or $4$ modulo eight. Thus $x$ is even and $y$ is
odd. The factors $x\pm3^h\sqrt{-D}$ are coprime in the maximal order,
since any common prime lies above two or three and neither divides
the norm. The Gaussian and Eisenstein rings are norm-Euclidean, so
$x+3^h\sqrt{-D}$ is a cube times a unit. For $D=1$ all units are
cubes. For $D=3$ reduction modulo two gives $\F_4$, where the left
side and every nonzero cube are one. The only units reducing to
one are $\pm1$, again cubes.

For $D=1$ write the cube root as $a+bi$. Then
$b(3a^2-b^2)=3^h$, so $3\mid b$, $3\nmid a$ and
$v_3(3a^2-b^2)=1$. Thus $|b|=3^{h-1}$ and
$a^2=3^{2h-3}\pm1$. The minus sign fails modulo three.
With the plus sign, $|a|-1,|a|+1$ are coprime odd factors
of $3^{2h-3}$, forcing them to be $1,3$, impossible.
For $D=3$ the cube root is $(a+b\sqrt{-3})/2$ and
\[
 8x=a^3-9ab^2,\qquad b(a-b)(a+b)=8\cdot 3^{h-1}.
\]
In particular $3\nmid a$. If $3\mid b$, then $|b|\ge3^{h-1}$
and $0<|a^2-b^2|\le8$, contradicting the gap $2|b|-1$
to the nearest other square. Otherwise $|b|\le8$ and exactly one
of $a\pm b$ is divisible by three. Its absolute value is at least
$3^{h-1}$, the other's at most eight, and their difference at
most sixteen in absolute value. This too is impossible.
\end{proof}

\subsection{Odd powers of two and a cubic unit}
\begin{lemma}[Odd powers of two]\label{lem:oddtwo}
There are no coprime nonzero integers $x,y$ with
$x^2+y^3=2^{2j+1}$ and $9\le j\le155$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:oddtwo}]
Primitivity gives odd $x,y$. In $\Z[\sqrt2]$ the two factors
$x\pm2^j\sqrt2$ are coprime since the norm is odd and all possible
common primes lie above two. This ring is norm-Euclidean by rounding
the two coordinates, and its units are generated by $-1,1+\sqrt2$.
Indeed a real unit strictly between $1$ and $1+\sqrt2$ would have
coefficient of $\sqrt2$ of absolute value less than one, by
subtracting its conjugate and using that the norm is $\pm1$.
Absorbing a sign into a cube gives
\[
 x+2^j\sqrt2=(1+\sqrt2)^e(a+b\sqrt2)^3,\quad
 e\in\{-1,0,1\},\quad a,b\in\Z,\quad a\text{ odd}.
\]
For $e=0$ one has $2^j=b(3a^2+2b^2)$ with an odd factor greater
than one. Negative conjugation interchanges the two remaining
possibilities and preserves the coefficient $2^j$. Thus take
$e=-1$. Comparing coefficients shows $b$ odd and gives
\[
 2^j=a^3+6ab^2-3a^2b-2b^3=t^3+3tb^2+2b^3,\qquad t=a-b .
\]

Let $\theta$ be the real root of $f(X)=X^3+3X+2$, irreducible
by the rational root test. In the order $\Z[\theta]$, the element
$t-b\theta$ has norm $2^j$ and evaluates to one at $\theta=1$
modulo two. Since $f\bmod2=X(X+1)^2$, the norm of a polynomial in
$\theta$ modulo two is its value at zero times the square of its
value at one. Thus each time the norm is even the constant
coefficient is even. The element can then be divided by $-\theta$
in this order since $2/(-\theta)=\theta^2+3$. This division preserves
the value one at one modulo two and divides the norm by two.
Repeating shows that $t-b\theta=(-\theta)^j$ times a unit of norm one.

We verify that $\epsilon=17-3\theta+5\theta^2$ generates those units.
Its norm is one and $1<\epsilon<25$ since $-3/5<\theta<-1/2$.
If it fails to generate, discreteness of the logarithms of the
positive units gives a norm-one unit $1<\alpha\le\sqrt{\epsilon}<5$.
Indeed the other embeddings are complex conjugates of modulus
$\alpha^{-1/2}$, so bounded positive logarithms bound all three
embeddings and give only finitely many elements of the order.
Write $\alpha=a+b\theta+c\theta^2$. Both other roots have modulus
$\sqrt{2/|\theta|}<2$. Taking the traces of $\alpha,\theta\alpha,
\theta^2\alpha$ gives
\[
 |3a-6c|<7,\qquad |-6b-6c|<9,\qquad |-6a-6b+18c|<13.
\]
The three bounds imply $|c|\le2$, $|b|\le3$, $|a|\le6$ by adding
$a-2c$, $b+c$ and $-a-b+3c$. In this box the only norm-one triples
are $(1,0,0)$ and $(1,1,-1)$, by taking determinants of the
multiplication matrices. In the basis $1,\theta,\theta^2$ the
matrix of multiplication by $a+b\theta+c\theta^2$ is
\[
 \begin{pmatrix}
 a&-2c&-2b\\
 b&a-3c&-3b-2c\\
 c&b&a-3c
 \end{pmatrix}.
\]
The columns follow from $\theta^3=-3\theta-2$. The two triples
above give real values $1$ and $1+\theta-\theta^2\le1$,
respectively.

Consequently the $\theta^2$ coefficient of
$(-\theta)^j\epsilon^k$ must vanish for some integer $k$.
For each modulus $m$ below compute $h_m$, the order of $\epsilon$
modulo $m$, by multiplication until one reappears. Retain precisely
the classes of $k$ modulo $h_m$ for which that coefficient is zero
modulo $m$. When two moduli give orders $h,h'$, delete each class
having no counterpart modulo $\gcd(h,h')$ in the other set.
Repeat until no further change or an empty set. The latter excludes
$j$, since an actual $k$ would survive each deletion. The last row
counts exponents $9\le j\le155$ after the successive moduli.
\[
\begin{array}{c|rrrrrrr}
 m&3&5&7&9&11&13&17\\
 h_m&3&31&19&9&133&168&96\\
 \text{left}&98&98&98&98&87&73&27\\ \hline
 m&19&23&25&27&29&31&37\\
 h_m&360&176&155&27&28&331&1368\\
 \text{left}&9&6&4&4&1&1&0
\end{array}
\]
These calculations use $\theta^3=-3\theta-2$ at every multiplication.
Negative as well as positive unit exponents are covered since
$\epsilon$ is invertible in each finite quotient. Pairwise pruning
only supplies a necessary condition, which suffices because the
sets become empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
If $|z|$ is a sixth power, Lemma~\ref{lem:signed6} gives
$z^p=1$, hence $z=1$ as $p$ is odd. Otherwise
Lemma~\ref{lem:tracesurvive} leaves two families.
Lemmas~\ref{lem:negthree} and~\ref{lem:oddtwo} exclude both.
Finally $(\pm3)^2+(-2)^3=1$.
\end{proof}

\subsection{Proper powers at level eleven}
If eleven divides a larger exponent, the new base at level eleven
is itself a proper power. This restriction reduces the input to
the same trace sieve to a finite list. Square bases among the
survivors allow an additional factorization before reduction
modulo an auxiliary prime.

\begin{cor}\label{cor:trace11}
If $n$ is a multiple of $11$ greater than $11$, a primitive nonzero
solution of $x^2+y^3=w^n$ with $|w|^n\le10^{87}$ has
$(x,y)=(\pm3,-2)$ and $w^n=1$.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{cor:trace11}]
Write $z=w^{n/11}$. Take $p=11$ and allow either sign of $z$ with $|z|=a^k$,
$a\ge1$, $k\ge2$. The signed sixth powers are already settled.
The same comparison of~\cite[Lemma~2.3 and Proposition~2.4]{FNS}
applies. The sieve of Section~\ref{sec:trace} at this prime
starts with $18\,890$ signed bases and gives $59\,227$ rows after the small-prime restrictions, $36$
after the tests through $241$, and eleven after testing the prime
divisors outside $2,3,11$. Six are covered by the preceding arguments
for odd powers of two and negative powers of three. The others
have $z=s^2$ with $s=121,2903$ on $27\mathrm a1$ (two twists each)
or $s=5581$ on $864\mathrm c1$.

Put $D=s^{11}$. The two factors $D\pm x$ of $y^3$ have no common
odd prime. When $x$ is even each is an odd cube. Otherwise one has
order one at two and the other has order $3v_2(y)-1$. Hence,
up to interchanging the signs, these factors are $2u^3,4v^3$.
Indeed the smaller order is one since $D$ is odd and the sum
of the factors is $2D$. Their odd parts are signed cubes and the
other order is two modulo three.
We may therefore restrict the possible $x$ up to sign modulo any
good prime $q\ne11$ to
\[
 \begin{array}{c|cc}
 &x&\text{constraint}\\ \hline
 x\text{ even}&u^3-D&2D-u^3\in\F_q^3\\
 x\text{ odd}&2u^3-D&(D-u^3)/2\in\F_q^3 ,
 \end{array}
\]
where $\F_q^3$ denotes the set of cubes including zero. For each
$u\in\F_q$ passing this test take all $y$ with $y^3=D^2-x^2$ and
compute the trace $T$ in~\eqref{trace:good}. Changing the sign of
$x$ or twisting does not change $T^2$. The following table lists
the trace sets up to sign, together with the corresponding reference
trace up to sign.
\[
\begin{array}{r|c|r|r|l}
 s&x&q&|A_q|&|T|\\ \hline
121,2903,5581&\text{even}&7&1&4\\
121&\text{odd}&31&4&8\\
2903&\text{odd}&97&19&1,5,7,11,13,17\\
5581&\text{odd}&31&8&0,4
\end{array}
\]
In every row $T^2\not\equiv A_q^2\pmod{11}$. This completes
the proof, without a trace comparison at eleven or a hypothesis on
class groups.
\end{proof}

\section{Consequences for perfect powers}\label{sec:result}
The preceding exclusions use only bounds on the powered base.
We first apply the stronger height estimate for the rational
cover. We then enlarge the finite range at $31$ so that the
Gaussian comparison can be used independently.

\begin{cor}\label{cor:result}
Assume Hypothesis~\ref{hyp:weak}. Let $n\ge17$ have a prime factor
at least $11$. The primitive nonzero integer solutions of
$x^2+y^3=z^n$ are exactly
\[
    (x,y)=(\pm3,-2),\qquad z^n=1 .
\]
For $n=31$ the conclusion uses only the isolated estimates.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{cor:result}]
If $|z|>1$, the sum is $n$-full. Proposition~\ref{prop:isolatedall}
gives $n\log|z|\le H<180<87\log10$.
For a prime factor $p\ge13$ apply Theorem~\ref{thm:trace} to the
base $z^{n/p}$. When $p=13$ this base is a proper power in absolute
value. For a factor $11$ use Corollary~\ref{cor:trace11}.
These arguments apply also to $|z|=1$, or one may use the signed
sixth-power calculation directly. Conversely $3^2+(-2)^3=1$.

For $31$ one can take Proposition~\ref{prop:isolated} in place of the
main theorem. The exact finite cutoff satisfies
$640^{31}\le10^{87}<641^{31}$. At this exponent there are $1276$
signed bases other than signed sixth powers, and $3368$ rows
after the tests at two and three. The three remaining rows are
\[
 (E,d,z)=(54\mathrm a1,1,2),\quad(54\mathrm a1,3,8),
                   \quad(96\mathrm a1,6,-81).
\]
The first two give $j=15,46$ in the descent for powers of two.
The last gives $m=124$ in the descent for powers of three. This
uses no information on Selmer dimensions for the reference curves.
\end{proof}

\subsection{A larger finite interval at exponent thirty-one}
The following calculation uses the seven curves and the two
elementary descents in Section~\ref{sec:trace}. It does not use
a height inequality. The larger interval is useful when the
upper bound on $H$ is weaker than the one available for the
rational cover.

\begin{prop}\label{prop:wide31}
For nonzero coprime integers $x,y,z$ with $|z|\le10^9$ the equation
$x^2+y^3=z^{31}$ has only $(x,y,z)=(\pm3,-2,1)$.
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:wide31}]
For the initial count allow both signs of $z$ and keep signed
sixth powers until the end. A row means a choice of $E,d,z$.
Use all seven models and $d\in\{1,2,3,6\}$. First impose exactly
the stated conditions at two and three. These are periodic in $z$
modulo $72$, and exclude zero. At every prime $5\le q\le409$,
$q\ne31$, apply~\eqref{trace:good} if $q\nmid z$ and
\eqref{trace:bad} otherwise. No test at the level prime is used.

Here are details of the integer enumeration. For each $E,d$ start
with the permitted residues modulo $72$. Given residues modulo $M_0$,
replace each $r$ by the $q$ residues $r+iM_0$, $0\le i<q$, and
keep precisely those passing the test at $q$. The moduli are
coprime, so the new list gives every admissible residue modulo
$qM_0$ once. For $B=10^9$ the contribution of $r$ modulo $M_0$
to the count is
\[
 \left\lfloor\frac{B-r}{M_0}\right\rfloor-
 \left\lfloor\frac{-B-1-r}{M_0}\right\rfloor .
\]
After $q=13$ one may equivalently enumerate the actual signed
integers in these classes and test their reductions. For a
nonzero residue of $z$ the trace table can be obtained by listing
all $b\in\F_q$ and the at most two roots of $a^2=z^{31}-b^3$.
For clarity, the modulus at the last lifting stage is
$72\cdot5\cdot7\cdot11\cdot13=360360$. It suffices to store one
$28$-bit mask per residue. Intersecting with the mask at $q$ is
just the intersection of the permitted sets of curve and twist
pairs, so an empty mask permits discarding a whole progression.
The signed interval has at most $28(2B+1)$ rows before filtering,
which fits in a signed $64$-bit integer. The following checkpoints
count the rows after all primes through the indicated endpoint,
always omitting $31$.
\[
\begin{array}{r|r@{\qquad}r|r}
\text{through}&\text{rows}&\text{through}&\text{rows}\\\hline
3 &5\,305\,555\,550&37 &3\,029\,076\\
5 &1\,388\,888\,884&97 &19\,949\\
7 &349\,206\,341&151&1\,751\\
11&255\,411\,251&241&59\\
13&45\,732\,047&409&14
\end{array}
\]
Deleting the signed sixth powers, treated at the beginning of
Section~\ref{sec:trace}, leaves the following nine rows.
\[
\begin{array}{c|r|l}
 E&d&z\\\hline
 54\mathrm a1&1&2,\ 2^{13},\ 2^{25}\\
 54\mathrm a1&3&2^3,\ 2^{15},\ 2^{27}\\
 96\mathrm a1&3&-3^{11}\\
 96\mathrm a1&6&-3^4,\ -3^{16}
\end{array}
\]
In the last two rows of this table the exponents of three in
$|z|^{31}$ are $341,124,496$, so the negative-power descent
applies directly. For $z=2^a$ the exponent $j=(31a-1)/2$ belongs
to $\{15,46,201,232,387,418\}$. Some of these exceed the earlier
range $j\le155$. Apply the cubic-unit calculation afresh to just
these six values. At each modulus retain the exponents $k$ for
which the last coordinate of $(-\theta)^j\epsilon^k$ is zero,
and impose the pairwise compatibility conditions of
Section~\ref{sec:trace} until the sets stabilize.
\[
\begin{array}{r|rrrrrrrr}
 m&3&5&7&9&11&13&17&19\\ \hline
 h_m&3&31&19&9&133&168&96&360\\
 \text{remaining }j&6&6&6&6&6&6&4&0
\end{array}
\]
After $17$ the surviving indices are $46,201,387,418$.
At $19$ none survives. A genuine integer $k$ would induce
compatible classes at every stage, so this proves the exclusion.
\end{proof}

\section{A bounded descent for fifth powers}\label{sec:ed}
For $N=w^5$ a bound on $|w|$ alone is awkward near a real zero of
a binary form. A simultaneous bound for the cube solves this problem.
\begin{theorem}\label{edcert}
Let $x^2+y^3=w^5$ with $xyw\ne0$ and $\gcd(x,y)=1$.
If $\max\{x^2,|y|^3,|w|^5\}<2^{240}$ and $|w|$ is fourth-full,
a square or a cube, then $(|x|,y,w)=(3,-2,1)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{edcert}]
Use the parametrization of Edwards~\cite[pp.~235--236]{Edwards} as in
\cite[Theorem~2.1 and Table~3]{FS25}. Take any of its twenty-seven
degree-twelve forms $h=h_i$. Write it as
$\sum_{j=0}^{12} a_j u^jv^{12-j}$, so $a_j$ includes the binomial
factor $\binom{12}{j}$ of the convention in~\cite{FS25}.
Appendix~\ref{app:ed} gives the complete coefficient data in an
integer normalization and the counts for the two charts of each
form. Here subscripts $u,v$ on a binary form mean partial derivatives.
The integral covariants of degrees $20,30$ are
\[
 g=\frac{h_{uu}h_{vv}-h_{uv}^2}{132^2},\qquad
 f=\frac{h_u g_v-h_v g_u}{240}.
\]
For example the first form is
$12uv^{11}-19008u^6v^6-248832u^{11}v$.
We check exact divisions coefficient by coefficient and verify
$f^2+g^3+h^5=0$ by convolution. The external assertion we need is
completeness. For some $i$ and coprime integers $u,v$, we have
$x=\pm f_i(u,v)$, $y=g_i(u,v)$ and $-w=h_i(u,v)$.

For $R=\max(|u|,|v|)>0$ we claim
\begin{equation}\label{ed:bound}
          \max(|h|^5,|g|^3)\ \ge\ (R/2)^{60}.
\end{equation}
By homogeneity divide by $R$ in both coordinates and, if necessary,
change both signs. In the charts $(t,1)$ and $(1,t)$ it suffices
to show that for $-1\le t\le1$ either $|h|\ge2^{-12}$ or
$|g|\ge2^{-20}$. On an interval $t=(c+s)/d$, $|s|\le1$, $d>0$,
for a polynomial $P(t)=\sum_{j=0}^m a_j t^j$ use
\[
 b_k=\sum_{j=k}^m a_j\binom jk c^{j-k}d^{m-j},\qquad
 B=|b_0|-\sum_{k=1}^m|b_k|.
\]
Then $d^m |P(t)|\ge B$. Accept the interval if $2^m B\ge d^m$
for either form. Otherwise replace $(c,d)$ by $(2c-1,2d)$ and
$(2c+1,2d)$. These cover the entire parent including endpoints.
Starting from $(0,1)$, the $54$ charts terminate in a total of $675$
accepted intervals. The largest denominator is $64$.
Reversing the coefficient list exchanges charts.
This proves~\eqref{ed:bound} by integer operations.

Consequently $R<32$. For each of the $2\,464$ coprime pairs in the
closed square of radius $31$ we evaluate every form. We retain only
$0<|h|<2^{48}$, $0<|g|<2^{80}$, $0<|f|<2^{120}$ and
$\gcd(f,g)=1$. For fourth-fullness remove entire prime powers, in
increasing order, and reject a positive multiplicity below four.
A residual value strictly between one and the next fourth power fails.
No required prime reaches $4096$, as $4096^4=2^{48}$. Test squares by
integer square root and cubes by bisection on $[0,2^{16}]$.
\[
\begin{array}{lr}
 \text{form and parameter pairs}&66\,528\\
 \text{after size and primitivity tests}&2\,100\\
 \text{of these, with }|h|>1&2\,098\\
 \text{distinct surviving }(|f|,g,-h)&(3,-2,1).
\end{array}
\]
The signed value $-h$ is restored after the absolute-value tests.
The coefficient lists can also be read with the opposite convention
for the roles of $u,v$. Swapping the two parameters reverses $h$ and
its Hessian and changes the sign of their Jacobian. The search domain
is symmetric in the parameters and both signs of $x$ occur, so this
choice has no effect on the resulting list.
This proves the assertion, with both signs of $x$.
\end{proof}

\begin{cor}\label{ed:power}
Under Hypothesis~\ref{hyp:weak}, if $N=w^5$, $xyw\ne0$,
$\gcd(x,y)=1$ and $|w|$ is fourth-full, then $w=1$.
In particular $x^2+y^3=z^{25}$ has only the two indicated solutions.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{ed:power}]
If $|w|>1$, then $N$ is $20$-full. Proposition~\ref{prop:isolatedall} gives
$H<154<240\log2$, since $\log2>2/3$.
Theorem~\ref{edcert} gives a contradiction. For $|w|=1$ use the
signed sixth-power descent in Section~\ref{sec:trace}.
For the last assertion take $w=z^5$.
\end{proof}

\subsection{Finishing the classification}
It remains to pass from prime and prime-power exponents to
arbitrary $n$. Replacing $n$ by a proper divisor $m$ forces the
base at exponent $m$ to be a proper power. This simple restriction
is enough for all the small signatures listed below.

\begin{proof}[Proof of Theorem~\ref{all14}]
The second claim is Corollary~\ref{ed:power}. Suppose $n\ge14$.
A prime divisor at least $11$ forces $n\ge17$, and
Corollary~\ref{cor:result} applies. If $25\mid n$, take the
base $z^{n/25}$ at exponent $25$.
In the remaining cases some $m\in\{6,7,8,9,10,15\}$ divides $n$.
Indeed, in the absence of $7$ the only primes are $2,3,5$.
A mixture of two of them gives $6$, $10$ or $15$, and a single
prime gives a multiple of $8$, $9$ or $25$.

We record the precise small-signature inputs, also summarized
in~\cite[Introduction]{FNS}. At $m=6$ the signed sixth-power
argument of Section~\ref{sec:trace} applies. At $m=7$ the work of
Poonen, Schaefer and Stoll~\cite{PSS} gives absolute nonunit bases
$2,17,65,113$. For $m=8$, Bruin~\cite{Bru99,Bru03} gives $43$ for
a positive right side. The base $33$ in the signed classification
has negative right side and cannot occur here. For $m=9$, Bruin
\cite{Bru05} gives only $2$. At $m=10$ the results of Brown and
Siksek~\cite{Brown,Sik13}, and at $m=15$ those of Siksek and Stoll
\cite{SS14}, exclude nonunit bases.

None of these positive candidates is a proper power. Indeed $2,17,43$
and $113$ are prime, and $65=5\cdot13$ is squarefree.
When there is a nonunit possibility $n/m\ge2$, whereas the required
absolute base is $|z|^{n/m}$. This is impossible. The signed
sixth-power calculation leaves only $z^n=1$ and the two choices of
sign for $x$. The identity $9-8=1$ verifies existence.
\end{proof}

\section{Multiplicity information for the square}\label{multi}
The classification renders a restriction on further solutions vacuous
at large exponents under its full set of inputs. It is useful to have
a different test valid already for $n=10$, independent of the new
degree-$24$ maps. For a primitive sum $A=B+C$ put
$M=\max(|A|,|B|,|C|)$ and $H=\log M$, consistently with the
introduction when $(A,B,C)=(y^3,z^n,-x^2)$.

\paragraph{Separate hypothesis for the multiplicity test.}
Assume the following specialization of~\cite[eq.~(4.6),
Lemmas~4.1, 5.1--5.3, 6.1--6.5 and 7.2]{Beal}. Use the metric
and row $D(U)$ of Section~\ref{sec:dcancel} on both original covers.
To avoid confusion with that row, denote the covers by
$\mathcal D_6$
and $\mathcal X_{12}$. Their equations and profiles are
\[
\begin{array}{c|ll|l}
 & & &\text{profile}\\ \hline
 \mathcal D_6 &r^2=-B/C& U^3=(1+r)/(1-r)&
  2\mathbf1_{[1,2)}+\mathbf1_{[2,5)}\\
 \mathcal X_{12} &t^4=-B/C& U^3=i(1+t)/(1-t)&
  2\mathbf1_{[1,4)}
\end{array}
\]
On $\mathcal D_6$ require $|A|\le\min(|B|,|C|)$.
There is no ordering restriction on $\mathcal X_{12}$.
Here $b=.1368$, $c=.05112$ and $G_{\rm sq}=.10009$ are local rates.
We require the inequalities
\[
\begin{aligned}
 b\log|B|+c\log|C|
 &<H/6+.313+\tfrac14\log3-.256040+\sum_p\lambda_p\log p,\\
 G_{\rm sq}\log|A|
 &<H/12+.368+\tfrac14\log3-.31891+\sum_p\lambda_p\log p,
\end{aligned}
\]
respectively. In either line $\lambda_p$ is the mean target
shortfall at $p$, measured before multiplication by $\log p$.
The target is $b v_p(B)+c v_p(C)$ or $G_{\rm sq}v_p(A)$, respectively.
Subtract the mean normalized local gain and the mean finite height
correction of the corresponding cover, averaging over the full
fibre and the places above $p$ with weights $n_v$. We assume the
local bounds at the orders specified in the proof, except for
the low-order extensions proved there. These assumptions are used
only for Proposition~\ref{multi:prop}. The short profile in
Hypothesis~\ref{hyp:main}\textup{(i)} is different from the first
profile in this display.

\begin{proposition}\label{multi:prop}
For $x^2+y^3=z^n$, $xyz\ne0$, $\gcd(x,y)=1$, $n\ge10$, put
$\Pi_j(x)=\prod_{p\ge j,\ v_p(x)=1}p$ for $j\in\{3,5\}$,
the product being over primes. We abbreviate it to $\Pi_j$.
Under the separate hypothesis of this section,
\[
 \log \Pi_3(x)>.067H-2.65,\qquad
 \log \Pi_5(x)>.067H-3.75 .
\]
If $\Pi_5(x)=1$ the only possibilities are $x=\pm3,y=-2,z^n=1$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{multi:prop}]
Set $A=y^3$, $B=z^n$, $C=-x^2$, so $A=B+C$. If $|A|\ge M/2$,
measure $A$ on $\mathcal X_{12}$ at rate $G_{\rm sq}=.10009$. Lemma~5.3 of~\cite{Beal}
allows zero loss at $p>3$ except for $v_p(x)=1$. Here $v_p(C)=2$.
In the notation of that paper choose $T=t$ or $1/t$ of valuation
$1/2$ with $T^4$ rational. The field is tame and
$v(\partial T)\ge-1/2$. The fractional linear transformation
$r=\pm i(1+T)/(1-T)$ has unit denominator, and $U^3=r$ extracts a
cube root of a unit. The integral chart of the mark inherits this
bound, giving loss at most $1/4$ by the zero-weight case of Lemma~5.2.
At three use Lemma~6.5 of~\cite{Beal}, with loss $5/36$ except when $v_3(x)=1$.
In that case use its Eisenstein bound, since the coprime rational
entries remain coprime and the order at the ramified prime doubles.
The loss $7/18=5/36+1/4$ accounts for the prime $3$ in $\Pi_3$.

At two, Lemma~6.2 allows loss $1/6$ when $B$ is even of order at
least ten, or $A$ is even, using the smaller rate ($3G_4-1/6<1/6$
for $G_4=.10729$). For $C$ of even order at least four the same
bound holds. In the remaining case $T^4=4u$ with $u$ a rational
unit at two. Then $\partial\log(T^4)\equiv2/2$ modulo integral
elements. Since $v(T)=1/2$, the product rule gives
$v(\partial T)\ge-3/2$. The coefficient of $\partial T$ in
$\partial r$ contains $2$ and $v(\partial i)\ge-1$, so
$v(\partial r)\ge-1$. The same holds in the chart of the mark.
The zero-weight test with $\ell=1$ costs $1/6$.
By (4.6) and Lemma~7.2 of~\cite{Beal},
\begin{align*}
 (G_{\rm sq}-1/12)H &<\tfrac14\log \Pi_3(x)+C_0,\\
 C_0&=.368+G_{\rm sq}\log2+(1/4+5/36)\log3-.31891+\tfrac16\log2.
\end{align*}
Now $4C_0<2.645$, $4(G_{\rm sq}-1/12)>.067$ and $\Pi_3\le3\Pi_5$.

Otherwise $|A|<M/2$. Since $\bigl||B|-|C|\bigr|\le |A|$ and
$\max(|B|,|C|)=M$, this gives $|B|,|C|>M/2$ and verifies the
ordering condition for $\mathcal D_6$. On $\mathcal D_6$ take rates
$b=.1368$, $c=.05112$ on $B,C$ respectively. For $m\ge10$ the short
increment gives $4(.12199)+(m-4).146745\ge bm$, since it suffices
to check $m=10$ and $.146745>b$. On the other measured term
$4c+(m-4)(.107545/2)\ge mc$ for $m\ge4$, by the long increment
of~\cite[Lemma~5.1]{Beal}. At $p>3$ the only positive loss
is at most $2c$ when $v_p(x)=1$, by the zero-weight proof of
Lemma~5.3 for order two. Lemma~6.1 gives no positive loss at
two, using $2c<5/26$. Lemma~6.4 gives at most
$7/78+.235+2(.05112-.04202)$ at three. Consequently
\begin{align*}
 (b+c-1/6)H
 &<.10224\log \Pi_5(x)+.313-.256040+(b+c)\log2\\
 &\qquad +(1/4+7/78+.235+.0182)\log3 .
\end{align*}
This gives $\log \Pi_5(x)>.2078H-8.21$, sufficient for both assertions
if $H\ge2.65/.067$. For $H<2.65/.067$ use $\Pi_j\ge1$.

If $\Pi_5=1$ then $H<3.75/.067<81\log2$. Generate all
$X=j u^2v^3$ with $j=1,2,3,6$, $u,v>0$, $X^2<2^{81}$,
discarding duplicates. Every integer exponent at least two is
a sum of twos and threes, so $|x|$ is included. There are
$4\,494\,895$ values. Enumerate $P=z^n$ with $10\le n\le80$,
$1<|P|<2^{81}$ and each unit once. For the $1\,399$ targets counted
with multiplicities use the Chinese remainder theorem for
$P-X^2$ to be a cube, including zero, at $7,13,19,31,37$.
The $62\,698\,402$ survivors are tested for the size of $P-X^2$,
coprimality and cubic residues at $43,61,67,73$. Of $445\,364$
exact cube tests by bisection the sole hit is $X=3$, $P=1$,
$P-X^2=-8$. In particular when $n$ is even both unit bases occur.
\end{proof}

For $n=31,93$ the corresponding lower bounds are $\Pi_5(x)>
e^{-3.75}|z|^{2.077}$ and $\Pi_5(x)>e^{-3.75}|z|^{6.231}$.
These bounds by themselves do not eliminate the noncube branch at $31$.

\section{Truncated radicals and support without a curve catalogue}\label{sec:trunc}
We return to arbitrary $N=x^2+y^3$, with $xy\ne0$, $\gcd(x,y)=1$
and $|N|>1$. The first result imposes no lower bound on any order
$m_p=v_p(N)$. The second separates the case of at least two prime
divisors from the perfect-power problem. Both use only the covers
and hand-checkable inequalities, independently of the sieves and
of any enumeration of elliptic curves.

\subsection{An explicit bound with arbitrary exceptional primes}
Define
\[
 D=\prod_{\substack{p\ge5\\1\le m_p<18}}p,
 \qquad E=\prod_{\substack{p=2,3\\1\le m_p<18}}p.
\]
An empty product is one. Thus all orders at least $18$ are
discarded, even when they have no common divisor.

\begin{theorem}\label{thm:trunc}
Under Hypothesis~\ref{hyp:main} one has
\[
 H<143+54.71\log D+425\log E .
\]
In particular for a finite set of primes $S$ the primitive pairs
for which every order outside $S$ is zero or at least $18$ form
an effectively bounded set. The same bound applies to
$N=A z^k$, $k\ge18$, using just the products of the corresponding
prime divisors of $A$ in place of $D,E$.
\end{theorem}

For comparison, the rational $abc$ conjecture in the form
of~\cite[eq.~(2)]{StewartT} would give
$H\le (9+\delta)\log(DE)+O_\delta(1)$ for every $\delta>0$.
Indeed $\rad(|xyN|)\le DE M^{1/2+1/3+1/18}$, and
$(1+\epsilon)/(1-(8/9)(1+\epsilon))$ tends to nine.
Here we seek explicit constants directly from the two comparisons.

\begin{proof}[Proof of Theorem~\ref{thm:trunc}]
We first record a coarse low-order bound. In a local field of
ramification index $e$, an integral chart coordinate $t$ satisfies
\[
 v(\partial t)\ge-1-v_p(e).
\]
To see this, use an integral power basis in a uniformizer over
the maximal unramified subfield. In the derivative of its
Eisenstein polynomial the nonzero terms have distinct fractional
parts of their valuations. Its valuation is at most that of the
leading term, namely $v_p(e)+(e-1)/e$. Apply the first-order rule
to the polynomial and then to the power basis. This argument
uses the field of the coordinate, regardless of the size of the
Galois closure used in averaging. For the first cover the field
generated by $U,\zeta$ has degree at most $12$, so $-4$ suffices
at either wild prime. For the second its degree is at most $48$,
so $-6$ suffices. A ratio of row entries or its reciprocal gives
an integral chart in either case.

Put $\alpha=1.07299$ and let $L_*$ sum $m_p\log p$ over
$p\ge5$ with $m_p\ge4$ and $p=2,3$ with $m_p\ge18$.
We claim
\begin{equation}\label{eq:dtrunc}
 \alpha L < H+3.32469+3.22\log D+31\log E.
\end{equation}
On the retained primes use the degree-six choices of
\eqref{eq:dtable}. The integration there works for $m_p\ge4$
at $p\ge5$, since the two breakpoints still straddle the peak
and the backwards integrals only decrease the formula. The ratios
$w_v/c_v$ now lie between $.63$ and $.73$.
At a discarded good prime dividing $N$ the chart at the nearest
short flag belongs to a tame extension. Contact $m_p/2$ allows
weight zero and $d_v=\min(0,m_p/2-1)$, by the logarithmic derivative
bound. At a discarded wild divisor take weight zero and $d_v=-4$.
At primes not dividing $N$ keep the original choices.

Here is the stability check for this extension. If $H>1.11L_*$
then~\eqref{eq:dtrunc} follows directly by adding the omitted terms,
of orders at most three or seventeen respectively. Otherwise
$L_*>0$ and $L_*\ge4\log5$. With $\chi$ the indicator of a
retained three, the total flag mass is at least
$.63(L_*/2-3\chi\log3/2)>2l$. The determinant argument of
Proposition~\ref{prop:dcancel} bounds each individual flag mass by
$.73(H/6+\tfrac14\log3+\tfrac12\log2+S-\chi\log3/2)$,
where $S$ here denotes the short flag height. Its distance below
half the total mass including the mark is greater than
$.0224 L_*-.078-.119\chi$. This is positive since
$L_*\ge18\log3$ when $\chi=1$. No conjugate of the mark is a flag.

After multiplication by three the reference contribution at a prime
is $\alpha m_p$. For a retained good prime with $4\le m_p<18$,
the deficit $\alpha m_p-3\mathcal G(m_p,1)$ is decreasing,
since $3(K_0-q)/l>\alpha$. At four it is less than $2.61$.
For $m_p=1,2,3$ the deficits are at most
$\alpha+1.5,2\alpha,3\alpha$, each below $3.22$.
At a discarded wild prime use $17\alpha+12<31$.
For orders at least $18$ use $3e_{18}>\alpha$ and the original
wild corrections. Keeping the original constant for the possible
loss at three proves~\eqref{eq:dtrunc}.

For the other cover put $\kappa=.050045$, $b=\kappa-1/24$.
At $p\ge5$ with $m=m_p>0$ the same tame calculation as in
Lemma~\ref{good} now gives the loss
\[
 \tfrac18(1-m/6)_++\tfrac38(1-m/18)_+,
 \qquad u_+=\max(0,u).
\]
Indeed the six direct and eighteen inverse branches have depths
$m/6$ and $m/18$ respectively. This is zero for $m\ge18$ and
at most $11/24$ otherwise. At a discarded wild divisor $y$ is a
unit. The integral chart bound gives loss at most three at zero
weight. The other wild places have the original bounds for
$n\ge18$, as their proofs are local. All primitive corrections
discarded here are nonnegative. Thus, if $|y|^3\ge M/2$, the
argument of~\eqref{top} yields
\[
 bH<1.19681+\tfrac{11}{24}\log D+3\log E.
\]
Otherwise $L>H-\log2$, giving
\[
 (\alpha-1)H<3.32469+\alpha\log2+3.22\log D+31\log E.
\]
Division proves the asserted bound in either case. Finally $D E$
divides the product of primes in the exceptional set, or the radical
of $|A|$ in the stated application. Since $x^2,|y|^3\le e^H$,
both variables are effectively bounded.
\end{proof}

\subsection{The effect of two distinct prime factors}
The companion paper~\cite{PX} obtains a minimum order at most $17$
under height estimates and an enumeration of curves of conductor
below $500\,000$. Here we trade the sharper cutoff for a proof
that avoids this enumeration. The finite classifications of perfect
powers are used only in the corollary.

\begin{theorem}\label{thm:two-support}
Suppose $|N|$ has at least two distinct prime factors. Under
Hypothesis~\ref{hyp:main} some prime has order in $[1,36]$.
Under Hypothesis~\ref{hyp:weak} some prime has order in $[1,41]$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:two-support}]
Suppose all positive orders are at least $k$, with $k=37$ for the
full comparison and $k=42$ for the isolated one. Let $i,j$ indicate
divisibility by two and three, respectively. Use the following lower
bounds for $3e_k$, $\mathcal G(k+2,2)-\mathcal G(k,1)$ and
$3/2+\mathcal G(k-3,1)-\mathcal G(k,1)$ in that order:
\[
\begin{array}{c|ccc}
 k&A&u&v\\\hline
 37&1.09713&.478&.387\\
 42&1.0988&.50&.387
\end{array}
\]
These follow by squaring with the bounds on $K_0$ given above.
The corrections increase with the order by the derivative
calculation before Proposition~\ref{prop:dcancel}. The same proof
therefore yields
\[
 H> A L-3.32469+3ui\log2+3vj\log3 .
\]
In its automatic case $H>1.11L$ the formula also holds, since
$A<1.11$ and $3u\log2+3v\log3<3.32469$.

The least radical $P$ is $6,10,15,35$
for $(i,j)=(1,1),(1,0),(0,1),(0,0)$ respectively. Hence
$L\ge k\log P$. Put
\[
 J=A k\log P-3.32469+3ui\log2+3vj\log3,
 \qquad \eta=|N|/M .
\]
We have $H>J$ and $\eta<\exp(k\log P-J)$ since $A>1$.
For the upper estimate there is no good-prime penalty. At two
dividing $N$ the direct and inverse derivative losses $\ell$
are at most $0$ and $(42-k)/18$. Thus the effective loss is zero
by~\eqref{wild:off} at $37$ and by the isolated test at $42$.
At three dividing $N$ both $\ell$ are at most $1/2$ by
\eqref{wild:chart}, giving $5/36$ or $1/4$. At wild primes away
from $N$ use the previous estimates. In summary the allowed losses are
\[
\begin{array}{c|cc}
 k&b_2&b_3\\\hline
 37&.30027(1-i)&(7/18)(1-j)+(5/36)j\\
 42&.525135(1-i)&(1-j)/2+j/4
\end{array}
\]

For transparency the following small tables supply all radii and
roundings. A row with $\eta<d$ has $c=x^2/M\ge1-d$ and
$Y_3\ge H+\log(1-d)$. On both circles of radii $r,s$ in its row,
\[
 d(27\rho^2+18\rho+1)^2<64(1-d)\rho,\qquad \rho=r,s.
\]
Thus one quartic root is inside the smaller circle and the others
are outside the larger. The coefficient norm is bounded by $Q$,
using $d^2(729^2+972^2+270^2+1)+(64+36d)^2<Q^2$.
With $t^3>r$, $w^3>1/s$ the term $R$ of Lemma~\ref{mean}
satisfies $24R<\log Q+3\log(1+t)+9\log(1+w)$.
\[
\begin{array}{c|rrrrrrr}
 &d&r&s&Q&t&w&R<\\\hline
 a&.005&.0001&2&65&.050&.800&.410\\
 b&.00263&.000042&2.75&64.2&.035&.714&.380\\
 c&.001&.00002&3&65&.028&.694&.376\\
 d&.0008&.000014&4&64.1&.025&.630&.362
\end{array}
\]
Substitution in the averaged estimate gives the upper bound
\[
 H<\frac{R-.31891+b_2\log2+(1/4+b_3)\log3
                  -\kappa\log(1-d)}{\kappa-1/24}.
\]
Applying the indicated row to each support type now gives
\[
\begin{array}{cc|rrcr}
 k&P&J>&\exp(k\log P-J)<&\text{row}& H<\\\hline
 37&6 &71.67&.005&a&62\\
   &10&91.13&.00263&b&91.09\\
   &15&107.8&.001&c&83\\
   &35&140.9&.001&c&116\\\hline
 42&6 &81.6&.005&a&77\\
   &10&103.9&.0008&d&103.50\\
   &15&122.9&.001&c&116\\
   &35&160.7&.001&c&149
\end{array}
\]
All logarithms may be enclosed by the $22$-term series used in
\eqref{num}. For the exponential column compare
$k\log P-J$ directly with $\log d$. Each line contradicts $H>J$.
\end{proof}

\begin{corollary}\label{cor:all-support}
For arbitrary $|N|>1$ the bounds $36$ and $41$ respectively
continue to hold if the single-prime case is included using the
finite results of this paper and the signed exponent-eight classification.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:all-support}]
It remains to consider $N=\pm p^m$ with $p$ prime and $m\ge37$.
Write $m=2^a h$ with $h$ odd. If $h\ge15$ then $N$ itself is
a signed $h$th power, impossible by Theorem~\ref{all14}.
If $h=11$ or $13$ the signed base $\pm p^{2^a}$ is a proper power
in absolute value. By Proposition~\ref{prop:isolated} we have
$|N|<e^{143}<10^{87}$, so use the signed-base sieve in the proof of
Corollary~\ref{cor:trace11} or Theorem~\ref{thm:trace}, respectively.
For eleven the corollary alone would not suffice for negative $N$
with even $m$. Its proof tests both signs of every proper-power
base and only positive squares survive to the last step. If $h\le9$ then $8\mid m$,
since $4h\le36$. In the signed equation $x^2+y^3=\pm Z^8$,
the only nonunit absolute bases are $43,33$ respectively
by~\cite{Bru99,Bru03}, as summarized in~\cite[Introduction]{FNS}.
Neither is a proper power, whereas $p^{m/8}$ is.
\end{proof}

\subsection{Three simultaneous truncations}\label{sec:simtrunc}

A distinction between the multiplicity at a prime and its
divisibility by a given index is particularly useful for mixed
orders. A local parameter of depth at least one above an unramified
point already gives an integral first coefficient in a tame field.
Consequently one can replace the square and cube by terms that
are merely $2$-full and $3$-full, and even allow arbitrary
exceptions on all three terms.

For any nonzero integer $T$ put
\[
 \Delta_k(T)=\sum_{p\mid T}\left(1-\frac{v_p(T)}k\right)_+\log p,
 \qquad u_+=\max(0,u).
\]
For the rest of this section let $U+V=N$ be an arbitrary primitive
triple of nonzero signed integers. Here $U$ denotes a term of the
sum, distinct from the earlier local coordinates on the covers.
Put
\[
\begin{gathered}
 H=\log\max\{|U|,|V|,|N|\},\quad L=\log|N|,\quad Y=\log|V|,\\
 A_2=\Delta_2(U),\quad A_3=\Delta_3(V),\quad B_k=\Delta_k(N).
\end{gathered}
\]
We specify the scope of the two inputs. Assume the rational
comparison~\eqref{eq:dspectral} on stable data of the degree-six
map with $r^2=N/U$, and the Gaussian comparison~\eqref{eq:cmcut}
on stable data of the map~\eqref{eq:wcubemarks} with $X=U/N$.
Both are required for the indicated rational fibres and the choices
in the proof below, including fibres beyond the original square
and cube setting. In particular the Gaussian input is additional
to the two rational comparisons of Hypothesis~\ref{hyp:main}.

\begin{theorem}[Three truncated radicals]\label{thm:three}
Under the two inputs just specified,
\[
                 H<2200+154A_2+203A_3+216B_{11}.
\]
If $|V|\ge e^H/2$, the sharper estimate
$H<1350+152A_2+203A_3+152B_{11}$ holds using only the Gaussian
comparison. In particular, for $2$-full $U$, $3$-full $V$ and
$11$-full $N$ one has $H<1350$ without any restriction on signs
or prime support. In this last assertion the bound improves to
$H<750$ if $N$ is $12$-full.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
\emph{The degree-six estimate.}
Set $\alpha=1.0195$. We prove
\begin{equation}\label{eq:threeD}
           \alpha L<H+42+3A_2+3A_3+4.21 B_{11}.
\end{equation}
In the proof of~\eqref{eq:dheight} take $(A,B,C)=(V,N,-U)$.
Only the identity $A=B+C$ and primitivity were used for that
height estimate. Retain all primes of $N$ with $m=v_p(N)\ge4$
at $p\ge5$, and $m\ge11$ at $2,3$. Let $L_*$ denote their total
$m\log p$. Use the same contacts and weights as
in~\eqref{eq:dtable} on these primes. The local proofs apply
since $v(r)=m/2$ and at three the right side of the equation
for the rescaled cubic still has positive valuation. At two the
factor $U$ is a unit, so $r^2$ being rational still gives the
logarithmic derivative bound there.

At $p\ge5$ dividing $U$, the quantity $1/r$ has valuation
$v_p(U)/2$. The cube of the cover coordinate is
$(1/r+1)/(1/r-1)$, differing from $-1$ by a quantity of that
valuation. Extraction of a cube root near the corresponding
unramified root of $-1$ preserves this depth. At $p\ge5$
dividing $V$, $r$ reduces to a sign and one of $1\pm r$ has
valuation $v_p(V)$. The coordinate or its inverse then has depth
$v_p(V)/3$ at zero. Both extensions are tame and the final
projective change is unimodular. In an integral chart the
mark differs from an unramified integral coordinate by at least
the stated depth. The derivative bound of Section~\ref{sec:dcancel}
and the integral error in the addition rule therefore give
a zero-weight loss at most $(1-v_p(U)/2)_+$ or
$(1-v_p(V)/3)_+$, respectively. Away from these three supports
the cover is unramified. At omitted good primes of $N$ retain
the zero-weight losses $(1-m/2)_+$ of Theorem~\ref{thm:trunc}.
At any wild prime without positive weight, use the loss at most
four from the same proof.

If $H>1.11L_*$, then~\eqref{eq:threeD} follows by bounding omitted
orders directly. Indeed $\alpha m\le4.21(1-m/11)$ for
$m=1,2,3$ and the two omitted wild orders together cost at
most $10\alpha\log6$. Otherwise $L_*>0$ and the stability proof
for~\eqref{eq:dtrunc} applies with $\chi$ indicating a retained
three. More explicitly, the weight ratios are in $(.63,.73)$,
so the same determinant estimate leaves margin greater than
$.0224L_*-.078-.119\chi$. When $\chi=1$ we have $L_*\ge11\log3$,
and otherwise $L_*\ge4\log5$. Both margins are positive and
$.63(L_*/2-3\chi\log3/2)>2l$.

After multiplication by three, $3\mathcal G(11,1)/11>1.01951$.
For $4\le m\le11$ the convex function
$\alpha m-3\mathcal G(m,1)$ is nonpositive at eleven and
less than $2.40$ at four. Its chord is bounded by
$4.21(1-m/11)$. For $m=1,2,3$ the deficits
$\alpha m+3(1-m/2)_+$ also satisfy this bound.
All higher good orders have no deficit. At retained wild primes
the corrections after multiplication by three are greater than
$-6$, by substituting $m=11$ in the two increasing differences
from Section~\ref{sec:dcancel}, even if the primitive correction
at three is omitted. The uniform cost per wild prime is thus
bounded by $12+10\alpha$ in units of $\log p$, including primes
not dividing $N$. The total constant is at most
\[
     3(\tfrac12\log3+\log2+\Psi)+(12+10\alpha)\log6<42 .
\]
This proves~\eqref{eq:threeD}.

\emph{The Gaussian estimate.}
Use the proof in Appendix~\ref{sec:wcube}, making precise the
changes for arbitrary $U,V$. The polynomial in the mean-height
argument has $V$ in place of $y^3$, so its degree and coefficient
bounds are unchanged. At a good prime $p\ge5$ the three branch
values $0,1,\infty$ now correspond to $U,V,N$. As shown after
\eqref{eq:wcubeI}, near a point with branch index $j$ the depth
above a value of order $m$ is $m/j$, even if $j\nmid m$.
The marks are in tame fields and differ by at least that depth
from unramified branch points in integral charts. By
\eqref{eq:wcubeder} a zero-weight test therefore costs at most
$(1-m/j)_+/2$ per mark after normalization. Indeed the isolated
two-pivot sum is bounded below by $-(1-m/j)_+$ and integration
divides its coefficient by two. The resulting mean costs summed
over the good primes are at most
\[
                 \tfrac12 A_2+\tfrac38 A_3+\tfrac12 B_{12}.
\]
For the middle term only the $18$ marks with branch index three
can incur this cost. The other six marks are simple and have
integral first coefficient at zero weight.

Use the positive weights of Appendix~\ref{sec:wcube} for the six
simple marks at primes of $V$ with $m=v_p(V)\ge3$, except that
at two require $m\ge16$. The two Hensel calculations there use
only the depth $m$ of $1-X$ and work for all such $m$, without
any congruence modulo three. At two the loss of seven in contact
when $m\ge16$ and omission when $m\le15$ together cost at most
$15\log2$ in the sum for $Y$. At three the corresponding cost
is at most $2\log3$. At omitted good primes with $m=1,2$,
use $m\le6(1-m/3)$. Thus the average in~\eqref{eq:wcubeaverage}
is now at least
\[
           \big(Y-15\log2-2\log3-6A_3\big)/4 .
\]
The uniform wild derivative costs, the frequency contacts and the
argument handling unstable data in Appendix~\ref{sec:wcube} are
unchanged, since they use the degrees of the same maps, the same
flags and the actual total contact on each mark. For an unstable
mark adding the nonnegative zero-weight costs to its upper bound
is harmless. Averaging and multiplying by $24$ gives
\begin{equation}\label{eq:threeG}
 1.17Y\le H+91.20+1.17(15\log2+2\log3)
             +12A_2+16.02A_3+12 B_{12}.
\end{equation}

\emph{Combining the branches.}
For every positive order $m$,
$(1-m/12)_+\le(1-m/11)_++m/132$, whence
$12 B_{12}\le12 B_{11}+L/11$. If $Y\ge H-\log2$, use $L\le H$
in~\eqref{eq:threeG}. This gives
\[
 (.17-1/11)H\le91.20+1.17(16\log2+2\log3)
             +12A_2+16.02A_3+12B_{11},
\]
which yields the second bound. Otherwise $L>H-\log2$ by the
triangle inequality. Now~\eqref{eq:threeD} gives
\[
 .0195H<42+\alpha\log2+3A_2+3A_3+4.21 B_{11}.
\]
Dividing proves the first bound in both cases.

\emph{The three full terms.}
Suppose $A_2=A_3=B_{11}=0$. In~\eqref{eq:threeD} each wild prime
is absent from $N$ or retained, so the uniform cost per wild
prime is at most $12$ in units of $\log p$. This reduces the
constant $42$ to $23.18$. Thus for $Y<H-\log 2$ one gets
$H<(23.18+1.0195\log 2)/.0195<1226$.
For $12$-full $N$ the same proof uses
$3\mathcal G(12,1)/12>1.0332$ and gives
$H<(23.18+1.0332\log2)/.0332<721$ in this branch.
For $Y\ge H-\log2$ use the second bound in the statement,
or if $B_{12}=0$ use~\eqref{eq:threeG} directly to get
$.17H\le91.20+1.17(16\log2+2\log3)<107$.
The numerical roundings follow, for instance, from $\log2<.693148$ and
$\log3<1.098613$ and the bounds on $K_0$ in Section~\ref{sec:dcancel}.
\end{proof}

In particular, under these comparisons
$x^2+y^3=z^{11}$ forces $|z|<10^{54}$ since $11\cdot54\log10>1350$.
This is an effective upper bound and leaves the classification
at eleven open in this argument.

\begin{cor}\label{cor:moving}
Suppose the comparisons of Theorem~\ref{thm:three} hold. If outside
a finite set $S$ all positive orders in $U,V,N$ are at least
$2,3,11$ respectively, then
\[
                 H<2200+216\sum_{p\in S}\log p.
\]
In particular this applies to primitive triples
$a x^2+b y^3=c z^m$ for $m\ge11$ with $S$ the support of $abc$.
More generally even if $S$ depends on the triple, a bound
$\sum_{p\in S}\log p\le\theta H+K$ with $\theta<1/216$
gives $H<(2200+216K)/(1-216\theta)$.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{cor:moving}]
The three supports are disjoint, so each exceptional prime carries
at most one charge of at most $216\log p$. Rearrange the resulting
linear inequality. In the equation the required primitivity is
that of the three terms, including their coefficients.
\end{proof}

\subsection{An independent comparison at the critical signature}

A different input reaches smaller multiplicities at the cost
of much larger constants. We give its exact quantitative role to
separate it from the spectral hypotheses. For $j\ge0$ set
\[
 K_j=2^{\,2^{\,2^{12j+90}}}.
\]
Assume for coprime positive $a+b=c$ that
\begin{equation}\label{eq:AAC}
              c\le K_j\rad(abc)^{1+1/(j+1)} .
\end{equation}
This is the numerical statement
\texttt{AbcInequalityRationals} of Alp\"oge, Anonymous and
Claude~\cite{AAC}. We use the statement as an explicit hypothesis.
The linked statement file records the target of the external
verification, and by itself supplies no proof. The qualitative
conclusions as $H\to\infty$ require only ordinary rational $abc$,
with constants depending on the chosen error.

\begin{theorem}\label{thm:critical}
Let $(T_1,T_2,T_3)=(U,V,N)$ and fix integers $k_i\ge2$.
Set
\[
 \sigma=\sum_i1/k_i,\quad D=\sum_i\Delta_{k_i}(T_i),\quad
 R=\sum_i\frac{H-\log|T_i|}{k_i}
   +\sum_i\sum_{p\mid T_i}\left(\frac{v_p(T_i)}{k_i}-1\right)_+\log p .
\]
Assumption~\eqref{eq:AAC} implies
\begin{equation}\label{eq:critical}
      (1-\sigma)H+R
           \le D+\frac{H}{j+2}+\frac{j+1}{j+2}\log K_j .
\end{equation}
In particular for $(2,3,7)$,
\[
                     H\le84D+83\log K_{82}.
\]
For any critical triple $\sigma=1$, as $H\to\infty$,
$D=o(H)$ implies simultaneously for $i=1,2,3$ that
\[
       \sum_{v_p(T_i)=k_i}\log p
                         = H/k_i+o(H).
\]
For $(2,3,6)$ this includes every sequence of $2$-full,
$3$-full and $6$-full terms with arbitrary exceptions supported
on a moving set of logarithmic prime sum $o(H)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:critical}]
The largest absolute term is the sum of the two smaller ones.
Since the supports are disjoint, summing the prime-by-prime
identity $1=t+(1-t)_+-(t-1)_+$ at $t=v_p(T_i)/k_i$ gives
\[
             \log\rad(UVN)=\sigma H+D-R.
\]
Insert this expression into~\eqref{eq:AAC} and divide by
$1+1/(j+1)$ to obtain~\eqref{eq:critical}. For $(2,3,7)$
take $j=82$ and use $1-\sigma=1/42$ and $R\ge0$.
For $\sigma=1$, divide by $H$, first take the limit superior
for fixed $j$ and then let $j$ increase. Thus $R=o(H)$ and
$\log|T_i|=H-o(H)$. The contribution to $\log|T_i|$ from
orders strictly below $k_i$ is at most $k_i(k_i-1)D$, by
$m\le k_i(k_i-1)(1-m/k_i)$ there. The contribution from
larger orders is at most $k_i(k_i+1)R$ by the corresponding
inequality for $m\ge k_i+1$. Only order exactly $k_i$ can
supply the main term. The bound on the moving exceptional set
implies the required condition on $D$ by disjointness.
\end{proof}

For clarity, the critical statement has an explicit error form.
For $H$ so large that $w=\log_2\log_2 H\ge180$,
choose $j=\lfloor (w/2-90)/12\rfloor$. Then
$\log K_j\le(\log2)\,2^{\sqrt{\log_2 H}}$, so the error in
\eqref{eq:critical} is $O(H/\log\log H)$ with an explicit choice
of parameter. For $k=(2,3,6)$ and $D=0$ this controls even the
combined logarithmic mass of orders strictly exceeding the
thresholds. The conclusion allows arbitrarily large critical
triples and asserts no classification of them.

\section{Conclusions}
The height comparisons and the finite arguments perform different
tasks. Under Hypothesis~\ref{hyp:weak}, the two rational covers put
every nonunit base needed for Theorem~\ref{all14} within reach of a
trace sieve, a bounded descent, or a known small-signature theorem.
The exclusions in the stated finite intervals do not depend on the
spectral comparisons. In particular Proposition~\ref{prop:wide31}
applies without any assumption about the height of the square or
the cube. The exponents $11$ and $13$ themselves remain outside this
classification. The usual bounded trace arguments leave a
distinction between ordinary and proper-power bases at $13$.
In particular, an additional solution with $|z|^{13}\le10^{87}$
would have to satisfy $|z|^{13}>10^{66}$ with $|z|$ not a proper
power. The Gaussian construction below supplies an upper bound on
the full range under a different comparison hypothesis.

To distinguish the scope of the conditional implication from the
finite work, suppose one adds the two classifications at $11,13$
as further inputs, for instance in the form reported in~\cite{Jaswal}
with its class group hypotheses. Then all exponents $n\ge11$ are
covered. Indeed $12$ is divisible by six and the result for
$n\ge14$ needs no part of those extra inputs. There is no appeal
to the class group hypotheses in the proofs of the finite sieves.

The counting arguments in Appendix~\ref{app:values} have separate
inputs. Rank selection followed by interpolation gives the
upper bounds. The prime orders that can disappear after reduction
determine the exceptional set. Smooth exponential sums supply the
primorial lower bounds. Elliptic curves at the Euclidean signatures
supply families with controlled real and finite-place behavior.
None of these last two constructions uses the spectral comparisons
or the joint radical hypothesis.

\section{Code and reproducibility}\label{sec:code}
Theorems~\ref{thm:trunc}, \ref{thm:two-support}, \ref{thm:three}
and~\ref{thm:critical} and Corollary~\ref{cor:moving} require no
code or external catalogue. Corollary~\ref{cor:all-support} adds
the single-prime case using the finite inputs cited in its proof.
The common supplement~\cite{data} has reserved Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{\mbox{10.5281/zenodo.25250981}}.
All paths below are relative to the root of the archive. Run
\texttt{bash VI/run.sh} from that directory. The driver compiles
both C++ programs in a temporary directory, runs the calculations
with assertions enabled and compares the output against
\texttt{VI/expected/}. It requires Bash, GNU diffutils, Python
3.10 or later, SymPy and a C++17 compiler with 128-bit integers.
The histogram check uses NumPy, as does the extended run
\texttt{FULL=1 bash VI/run.sh}.
Neither run requires a network connection.

\paragraph{Heights and elimination.}
\path{VI/constants.py} encloses logarithms and roots by rationals,
checks the two spectral constants, the gains and wild-place losses,
the six entries of the main height table, and the isolated estimate
at $31$. The two thresholds in
Proposition~\ref{prop:isolatedall} follow from the rational bounds
displayed in its proof and require no further code. The constants check does not establish the spectral input.

\paragraph{Prime levels and residual equations.}
\path{VI/classify.py} builds the seven reference trace tables and
the allowed Frey traces, tests both signs of the base, checks the
four ordinary cases at $13$, tests the $392$ divisors, and performs
the norm-one and congruence computations in the cubic order.
The $60$ rows before the level test split into $4+37+18+1$
cases. \path{VI/lift11.py} changes the input generator and tests
the two parity branches of the remaining square bases at $11$.

\paragraph{The two ranges at $31$.}
\path{VI/check31.py} gives a separate enumeration through $640$.
\path{VI/wide31.cpp} uses one bit for each of the $28$ curve and
twist choices and recomputes the counts through $10^9$.
\path{VI/unit31.py} reads its fresh output and verifies the residual
descent parameters. The extended run repeats the signed sieve with
\path{VI/wide31.py}, which lifts one class at a time and shares
trace tables with \path{VI/classify.py}.

\paragraph{Fifth powers.}
\path{VI/edwards.py} converts \path{VI/edwards_table.csv}
to the ordinary coefficients in \path{VI/forms.json}, checks
all $27$ identities, certifies $675$ intervals and tests the
$66\,528$ evaluations. The completeness input is the
parametrization~\cite{Edwards}, independent of these identities.

\paragraph{Multiplicity and the Gaussian comparison.}
\path{VI/multiplicity.py} checks the two inequalities for
Proposition~\ref{multi:prop} and enumerates the target powers.
\path{VI/fermat.cpp} performs the residue and exact cube tests.
\path{VI/check_cube.py} checks the Gaussian map, the six flags
and an auxiliary height estimate. It is imported by
\path{VI/check_main.py}, which verifies the sharper mean height,
the constant $620$ and the two endpoints used at $13$.

\paragraph{Optional cross-check of traces.}
\path{VI/trace1009.py} evaluates character sums for $50\,363\,447$
pairs over $167$ prime fields. The default run compares the five
recorded CPU and CUDA digests. The extended run recomputes the CPU
digests. With suitable NVIDIA hardware, CUDA and CuPy,
\texttt{GPU=1 bash VI/run.sh} regenerates the GPU digests.
The comparison checks arithmetic on all fibres, including singular
ones. The proof uses~\eqref{trace:bad} on the singular fibres.

\paragraph{Mixed representations and rank certificates.}
The optional experiment in Appendix~\ref{app:values} uses
\path{VI/mixed/check.py}. Run it with Python and NumPy for the
CPU counts and add \texttt{--gpu} for the CUDA implementation
with a compatible CuPy installation. Compare standard output with
\path{VI/mixed/expected.txt}. Device information and the CUDA
transcript are in \path{VI/mixed/gpu.txt}. The two modes compute
four integer histograms. The driver compares their joint digest
with the same reference. The program \path{VI/rank_witnesses.py} reproduces the
rational square tests, local characters and pivots of
Lemma~\ref{d7:witness} with the Python standard library. Its output
is in \path{VI/expected/ranks.txt}. The finite certificate is
also printed in the proof. Neither program is needed for the
analytic bounds.

\appendix
\section{The selected Gaussian embedding}\label{sec:octa}
The next two appendices give a second way to measure the cube.
Its six flags are defined over $\Q(i)$ and the order profile is
supported at just one embedding. We state the comparison for this
choice explicitly to separate it from Hypothesis~\ref{hyp:main}.

Set $F=\mathbb Q(i)$ and use a finite Galois extension $E/\mathbb Q$
containing $F$ and the points in question. In these appendices $\mathcal P$ denotes a projective mark and $M=e^H$ denotes
the size of the original triple. We write $h_0$ for
the logarithmic maximum height, obtained by using
$\log\max(1,|\sigma W|)$ at each embedding and
$-\min(0,v(W))\log p$ at each finite place for a finite $W$. For $h$, use the height defined in Section~\ref{sec:dcancel} with the Euclidean norm at embedding $\sigma$
taken after right multiplication by
\[
 L_\sigma=2^{-1/4}
 \begin{pmatrix}1&1\\0&1+\sigma(i)\end{pmatrix}.
\]
The determinant has absolute value one. The resulting Hermitian
forms are compatible with conjugation. They depend only on
$\sigma|_F$, so $h(g^{-1}\mathcal P)=h(\mathcal P)$ for $g\in\Gal(E/F)$.

For $W\in\PP^1(E)$ put $\mathcal P(W)=[1+i:W-1]$, using $[0:1]$ at infinity.
Use the six flags $\mathcal P(A)$ for $A=0,\infty,\pm1,\pm i$.
The four units give primitive Gaussian rows $(1,(A-1)/(1+i))$.
The other two rows are $(1+i,-1)$ and $(0,1)$. In both embeddings
the six squared norms are $\sqrt2$. Thus all flags have height
$S_{\mathrm G}=\tfrac14\log 2$ in this section and the next.
For any finite $W$ one has
\begin{equation}\label{eq:octah}
 h(\mathcal P(W))\le h_0(W)+\tfrac34\log2 .
\end{equation}
In fact the row has archimedean norm $2^{1/4}\sqrt{1+|W|^2}$,
and its finite maximum norm is at most $\max(1,|W|_v)$.

\subsection{The second spectral input}
The comparison used here is the following specialization of
the theorem \emph{Independent orders} and the lemma
\emph{Relative change of coefficients} of~\cite[Theorem~10.2 and Lemma~10.3]{Spectral}.
It uses the Hermitian metric version. Write $l=3/4$,
$dR(r)=dr/r^2$ and
$\mathcal H(4)=(4\log4-3\log3)/3$.
At each finite place $v$ use one of the flags $\alpha_v$
with weight $w_v\ge0$, of finite support. Zero weight also permits
any convenient integral chart. For a fixed mark $\mathcal P$ distinct
from the flags, give the flags masses $n_vw_v$ and distribute
mass $l$ uniformly over the conjugates of $\mathcal P$ over $F$.
Stability requires every line to carry at most half the total mass.

At $v$ put $A=A_{\rm inf}=W(\mathcal O_{\mathbb C_p}^{\flat})$
with its usual evaluation $\theta$ and Frobenius $\varphi$.
Use the relative ring $A\otimes_\mathbb Z\mathbb Z[i]$
and the chosen image of $i$ in $\mathbb C_p$.
Let $V_v$ denote the integrated two-layer pivot sum for order two
on $[1,4)$ at this embedding and zero at the other embedding,
as defined in~\cite[Section 10.2]{Spectral}.
More explicitly, at base frequency $u\in[1,p)$ a slot is present
when $r=p^s u$ belongs to $[1,4)$. The evaluation on the first
factor is $\theta\varphi^s$ and on the second it uses the chosen
embedding. In a basis with the flag first, evaluate the algebraic
lift of the primitive row of $\mathcal P$ on a shared two-entry column
with integral entries shifted by brackets of opposite valuations
$\pm u w_v/(2\log p)$ with the positive sign first.
The inputs are shared by all slots. Read the value, then on
its kernel divide by the evaluation kernel generator and read
the value again. The two pivots are minima of the nonzero output
valuations in units of $\log p$ (that is, using $v(p)=1$).
Keep the earlier kernel conditions from any other slots.
Multiply by $p^{-s}\log p$, sum over the slots, and integrate
against $dR(u)$. As usual the definition extends by continuity.
Ignoring the other slots gives lower bounds for the successive
pivots. Applying $\varphi^s\otimes1$ brings an isolated slot
to shift zero with physical frequency $r$.

At shift zero the selected component for an odd prime is $A$
since $F$ is unramified there. At two the ring is local with
kernel generated by $\eta=(1+i)-[1+i]$, where the first term
uses the coefficient factor and the bracket denotes compatible
roots in the Witt factor. These are the relative evaluation
kernels of~\cite[Sections 6 and 10]{Spectral}. In particular within
a bracket multiple of the component, a zero evaluation permits
division by the generator within that same multiple.

\begin{hypothesis}[Gaussian comparison]\label{hyp:CM}
For the stable data just described, let $\delta_v=\log2$ at two
and zero elsewhere. Write $e_0$ and $f_0$ for the ramification index and residue
degree of $\Q_p(i)/\Q_p$. At a base frequency $u\in[1,p)$ let
$J(u)=\{s\in\Z:1\le p^s u<4\}$. Use the relative pair contact
\[
 C_v=4\frac{\log p}{e_0}\int_1^p
       \sum_{\substack{s,t\in J(u),\ s<t\\s\equiv t\bmod f_0}}
                       p^{-t}\frac{du}{u^2}.
\]
The residue congruence selects slots in the same component.
Their orders have product four.
Then
\begin{equation}\label{eq:cmcut}
 \sum_v n_v
 \left(\frac{V_v-C_v/2-2w_v S_{\mathrm G}}{2l}-\frac{\delta_v}{2}\right)
 \le h(\mathcal P)+\tfrac12(\mathcal H(4)-\gamma-\log(2\pi)).
\end{equation}
\end{hypothesis}

Here is the normalization. Select all $g$ fixing $F$, with mark
$g^{-1}\mathcal P$ before evaluation and order two on $[1,4)$. Use zero
order otherwise. The envelopes equal the orders and there is one
class per selected automorphism. Products of two conjugations fix
$i$. Each conjugate edge has an endpoint of order zero. Each
selected diagonal contributes $2l(\mathcal H(4)-\gamma-\log(2\pi))$.
Exactly half the automorphisms are selected. The relative gain
before charging the flag is $(V_v-C_v/2-l\delta_v)/2$
because the integral of the squared order is $4l$ and the
different of $\Q(i)$ has valuation one at two.
Divide the resulting comparison by $l$ to obtain~\eqref{eq:cmcut}.
The rational version with positive reflection follows from the
same Section 10 by selecting every embedding and using $F=\Q$,
as explained after its theorem on common orders.

\section{A cover measuring the cube}\label{sec:wcube}

The six Gaussian flags can also measure the cube, provided the
cover has simple points over the cube term and suitable ramification
elsewhere. This yields an upper bound in the cancellation range.
We use the independent-orders hypothesis of Section~\ref{sec:octa}
at order two.

\begin{theorem}\label{th:wcube}
Assume the independent-orders hypothesis of Section~\ref{sec:octa}.
For $N=x^2+y^3$ as in the introduction, with $|N|>1$ and all positive prime orders of $N$ at least $13$,
\begin{equation}\label{eq:wcube}
                1.17\big(3\log|y|-15\log2\big)\le H+91.20.
\end{equation}
In particular $3\log|y|\ge H-1$ implies $H<620$.
No additional restriction at $2$ or $3$ is imposed.
\end{theorem}

\subsection{The map}
Put $X=x^2/N$, and define
\[
 f(s)=4s^4-16s^3-8s-1,\quad
 g(s)=2s^2-10s-1,\quad k(s)=2s^2-2s-1 .
\]
Direct multiplication gives
\begin{equation}\label{eq:wcubemap}
 f(s)^2-432s^4=g(s)k(s)^3,\qquad
 s f'(s)-2f(s)=2k(s)^2 .
\end{equation}
With $b=(5-3\sqrt3)/2$, $b'=(5+3\sqrt3)/2$ and
$\alpha=(1+i)(1+\sqrt3)/2$, $\beta=(1+i)(1-\sqrt3)/2$, take
\begin{equation}\label{eq:wcubemarks}
 X=\frac{f(s)^2}{432s^4},\qquad
 s=b\,t^3,\qquad t=\frac{W-\alpha}{W-\beta},\qquad
 \mathcal P=\mathcal P(W)=[1+i:W-1].
\end{equation}
\begin{lemma}[Branch data]\label{lem:gaussmap}
The degree-$24$ map in \eqref{eq:wcubemarks} has fibres of types
$2^{12},1^6 3^6,12^2$ over $0,1,\infty$, respectively.
It has no other branch values, also after reduction at $p\ge5$.
The six simple points over $1$ give the Gaussian flags.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:gaussmap}]
The roots of $g$ are $b,b'$. At
$W=\infty,1,i$ one has $t^3=1$. At $W=0,-1,-i$ one has
$t^3=b'/b=-26-15\sqrt3$. Thus the six flags of
Section~\ref{sec:octa} are exactly the six simple points above
$X=1$. The other six points above $1$ have multiplicity three.
Over $0$ the index is two at each point, and the two poles have
index twelve. These statements follow from~\eqref{eq:wcubemap}
and the cube map. There is no other branch value.
The same description holds in characteristic $p\ge5$. Indeed
the discriminants of $g,k$ are $108,12$, their resultant is
$-128$, and $f$ is separable by~\eqref{eq:wcubemap} since
$f(0)=-1$ and $f,k$ are coprime there. Also $bb'=-1/2$ and
$\alpha-\beta=(1+i)\sqrt3$. As $X\ne0,1,\infty$, we have
$24$ distinct marks, all distinct from the flags.
\end{proof}

\subsection{Mean height over the Gaussian integers}
Use a common finite Galois field containing the marks, $i$
and $\sqrt3$. Denote the mean over the $24$ marks by a bar.
\begin{lemma}[Mean Gaussian height]\label{lem:gaussmean}
For $X=x^2/N$ the mean satisfies
\begin{equation}\label{eq:wcubeh}
                \overline{h(\mathcal P)}\le H/24+1.17 .
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:gaussmean}]
Put $D=W^2-(1+i)W-i$ and $R=W^5-W$. Define
\[
 Q=4W^6+15(1+i)W^5+12iW^4-16(1-i)W^3
                  +12W^2-15(1+i)W+4i .
\]
The two substitutions in~\eqref{eq:wcubemarks} give
\[
        X-1=(1+i)RQ^3/D^{12}.
\]
For verification put $A=b(W-\alpha)^3$, $B=(W-\beta)^3$.
Then $AB=bD^3$, $2A^2-2AB-B^2=2bQ$ and
$2A^2-10AB-B^2=54b(1+i)R$. Multiplication gives the identity.
All the marks therefore come from the roots of the polynomial
\[
            (1+i)N RQ^3 + y^3D^{12}.
\]
It has degree $24$ since $y\ne0$. At every finite place its
coefficient maximum norm is at most one. At infinity the sum of
the coefficient moduli is bounded by
$e^H(2\sqrt2\cdot100^3+3.42^{12})$, since the coefficient
sums for $Q,D$ are less than $100,3.42$.
The sum of the $24$ heights $h_0(W)$ is the sum of the normalized
finite logarithmic Gauss norms and the archimedean logarithmic
Mahler measures. Indeed each term factors into the leading
coefficient and the linear root factors, and the leading
coefficient drops out by the product formula. The unit-circle
mean bounds the Mahler measure by the coefficient sum. Apply
\eqref{eq:octah} and
$\tfrac1{24}\log(2\sqrt2\cdot100^3+3.42^{12})+
\tfrac34\log2<1.17$ to prove~\eqref{eq:wcubeh}.
\end{proof}

\subsection{Local coordinates and the order-two test}
Use the relative coefficient calculation of Section~\ref{sec:octa}.
All valuations here have $v(p)=1$.
In the selected component write $\eta$ for the kernel generator
of the evaluation $\theta$ at slot zero. For an integral chart
coordinate $u$, write
\[
 \widetilde u=[u]+\eta D\bmod\eta^2,\qquad
 \partial u=\theta(D).
\]
A different bracket changes $\partial u$ by an element of
$u\mathcal O_{\mathbb C_p}$. We record two local bounds.
\begin{lemma}[Relative coefficient bound]\label{lem:relcoeff}
If $u$ lies in a finite extension of $F_v=\mathbb Q_p(i)$
of ramification index $e$ over $F_v$, put $e_0=e(F_v/\mathbb Q_p)$.
Then
\begin{equation}\label{eq:wcubeder}
 v(\partial u)\ge -\frac{e-1}{ee_0}-v_p(e),
 \qquad
 v(\partial u)\ge v(u)-\frac1{e_0}-v_p(e)
 \quad(u\ne0).
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:relcoeff}]
For the first inequality, a uniformizer has Eisenstein polynomial
over the maximal unramified subfield relative to $F_v$.
The polynomial coefficients have integral lifts, and the derivative
valuation is at most $(e-1)/(ee_0)+v_p(e)$ by the distinct
valuations modulo $(1/e_0)\mathbb Z$ since the distinct monomial degrees are between $0$ and $e-1$.
Expanding the polynomial modulo $\eta^2$ gives the bound for the
uniformizer. Indeed the value on its bracket is divisible by
$\eta$ integrally, and the linear term is the derivative times
the first coefficient. Every integer is a polynomial in the
uniformizer with unramified integral coefficients. Replacing that
polynomial on the lifted coefficients and bracket by the bracket
of its value changes the first coefficient by an integral element.
This proves the first estimate. Factor $u$ into a unit and a power
of the uniformizer and take compatible brackets. The product rule
then gives the second estimate, since a uniformizer has valuation
$1/(ee_0)$.
\end{proof}

\begin{lemma}[Relative pivots]\label{lem:relpivots}
At a positive-weight flag, choose a primitive basis with the flag
first, so that the second chart coordinate $u$ measures contact.
If $v(u)\ge c$ and $v(\partial u)\ge c-1$, a weight $w c\log p$
at frequency $r$ gives an isolated sum of two pivots at least
\begin{equation}\label{eq:wcubeI}
                 \min\{wcr,c-1,2c-wcr\}
\end{equation}
in valuation units. At zero weight a bound $v(\partial u)\ge-d$,
$d\ge0$, gives a sum at least $-d$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:relpivots}]
Use the elimination of Lemma~\ref{lem:slot} with $\eta$ in
place of $\xi$.
Indeed with $a=wcr$ the first pivot is
$\min(a/2,v(u)-a/2)$. Eliminate the other entry at layer zero
by the integral bracket quotient. After division by $\eta$ the
repeated column has the first valuation again, and the changed
column has valuation $v(\partial u)$ minus the first pivot.
This applies also over the ramified component at two, since the
flag basis has entries in the relative coefficient integers and
their algebraic lifts are integral. Continuity treats real shifts.
\end{proof}

\subsection{Choice of contacts}
At each finite place set $m=3v_p(y)$. For nonnegative contact
bounds $c_v(\mathcal P)$ put
$C(\mathcal P)=\sum_p\sum_{v\mid p}n_v c_v(\mathcal P)\log p$.
\begin{lemma}[Average contact]\label{lem:gausscontact}
One can choose flags and contact bounds at the $24$ marks with
\begin{equation}\label{eq:wcubeaverage}
                  \overline{C(\mathcal P)}\ge\frac{3\log|y|-15\log2}{4}.
\end{equation}
Each positive contact bound is at least three and admissible
in \eqref{eq:wcubeI}. At zero weight the two-pivot sum in
valuation units is at least $0$ for $p\ge5$, $-7/2$ for $p=2$
and $-3$ for $p=3$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:gausscontact}]
We take zero contact at all marks except the lifts specified below.

\paragraph{Primes $p\ge5$.}
At a place with $m>0$, choose the six simple branches of
\eqref{eq:wcubemarks} over $1$, one per flag.
Each has contact precisely $m$, since $v(1-X)=m$ and the branch
is simple on reduction. These give $c_v(\mathcal P)=m$ and are unramified.
The other branches over $1$ have multiplicity three, and $3\mid m$.
Above $0$ the multiplicity is two, and $v(X)$ is even when positive.
Thus the unweighted points away from poles are also unramified.
In detail, at a reduced point with multiplicity $j$ one can take
a parameter $u$ vanishing at the lifted branch point, in which
the map relative to the branch value equals $u^j$ times a unit.
The branch points are defined over an unramified extension by the
separability checks following~\eqref{eq:wcubemarks}.
After an unramified enlargement the unit has a power series
$j$th root by simple lifting since $p\nmid j$. The resulting
parameter change has a unit linear coefficient. This description
also applies at the poles with $j=12$, using $1/X$.
Consequently if $p\mid N$ the parameter at a pole has valuation
$v_p(N)/12>1$ over a tame extension. In a chart integral at that
pole the coordinate of the mark differs from an unramified
integral element by a quantity of valuation greater than one.
Equation~\eqref{eq:wcubeder} and the integral error in addition
show that its first coefficient is integral.
Away from branch values simple lifting applies directly.
This gives nonnegative zero-weight contributions throughout
at $p\ge5$.

\paragraph{Zero weights at $2,3$.}
For every mark the field needed for its coordinates is obtained
over $\mathbb Q_p(i)$ by adjoining $\sqrt3$, $\sqrt X$, a root of
$f(s)-12\sqrt3\sqrt X\,s^2$ (with a choice of sign for $\sqrt X$),
and a cube root of $s/b$. At two $\sqrt3$ is unramified over
$\mathbb Q_2(i)$, since $\sqrt{-3}$ is unramified. Moreover the
cube roots of unity are already present after adjoining $\sqrt3$.
The ramification index over $\mathbb Q_2(i)$ thus satisfies
$v_2(e)\le3$ by the degrees of the steps, and at three $v_3(e)\le2$.
Taking an integral chart, \eqref{eq:wcubeder} gives a lower bound
for the two-pivot sum of $-7/2$ at two and $-3$ at three.

\paragraph{Positive weights at $2,3$.}
We use none at $2$ when $m\le15$, or at $3$ when $m=0$.
Otherwise $p\mid y$, $N$ is a unit and $v(1-X)=m$.
Work over $K_p=\mathbb Q_p(i,\sqrt3)$.
For either $a=b,b'$ solve
\[
              g(s)k(s)^3+432(1-X)s^4=0
\]
near $a$. On putting $s=a+h$ this is an integral polynomial in
$h$. Indeed $k(a)=8a$, $g'(a)=\pm6\sqrt3$, $v_2(a)=-1/2$,
$v_3(a)=0$, and $k'(a)=4a-2$. At two the constant and linear
coefficients have valuations $m+2$ and $17/2$ respectively.
At three these valuations are $m+3$ and $3/2$.
The constant valuation strictly exceeds twice the linear valuation
in both cases, so Hensel's lemma gives
\[
 v(s-a)=
 \begin{cases}
 m-13/2 & p=2,\\
 m+3/2 & p=3.
 \end{cases}
\]
Again by Hensel's lemma choose $u^3=s/a$ near $1$. Then
$v(u-1)=m-6$ at two and $m+1/2$ at three.
For each of the three flags corresponding to $a$, take the value
$t_0$ of $t$ at the flag and use $t=t_0u$.
These $t_0$ are units at both primes, and all these lifts
are defined over $K_p$.

The projective transformation from $t$ to $\mathcal P$ is given by an
integral matrix whose determinant has valuation $1$ at two and
$1/2$ at three, since its absolute factors up to units are
$1+i$ and $\alpha-\beta$. A transformation of determinant
valuation $d$ loses at most $d$ in contact. In fact each primitive
row acquires common valuation at most $d$ by the adjugate formula,
while the determinant of two rows gains $d$.
Thus take $c_v(\mathcal P)=m-7$ at two and $c_v(\mathcal P)=m$ at three.
The six marks are distinct. The primitive Gaussian flag rows
have mutual determinant valuations at most $1$ at two and zero at
three, less than these contacts. Since $K_p/\mathbb Q_p(i)$
is unramified at two and tame at three,
\eqref{eq:wcubeder} gives the required first-coefficient bound.

At any place with positive weights, exactly six marks among $24$
contribute. At $p=2$ their common bound, including omitted
places, is at least $m-15$. At every odd prime it is $m$.
Averaging and using $\sum_{v\mid p}n_v=1$ gives
\eqref{eq:wcubeaverage}.
\end{proof}

\subsection{The order-two comparison and stability}
\begin{lemma}[Estimate at a single mark]\label{lem:gaussindividual}
Assume Hypothesis~\ref{hyp:CM}. For each mark with the choices
of Lemma~\ref{lem:gausscontact},
$.195\,C(\mathcal P)<h(\mathcal P)+2.63$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:gaussindividual}]
In this comparison take $T=4$, $q=1/4$, $l=3/4$, $w=39/100$ and put
$w_v=w c_v(\mathcal P)\log p$. Take the order profile $2\mathbf{1}_{[1,4)}$
on the selected embedding of $\mathbb Q(i)$ and zero on the other,
with the flags just specified. As in~\eqref{eq:cmcut}, for stable
data the comparison gives
\begin{equation}\label{eq:wcubecut}
 \sum_v n_v
 \left(\frac{V_v-C_v/2-2w_v S_{\mathrm G}}{2l}-\frac{\delta_v}{2}\right)
 \le h(\mathcal P)+\tfrac12\big(\mathcal H(4)-\gamma-\log(2\pi)\big)
 < h(\mathcal P)-.83.
\end{equation}
Here $C_v$ still denotes the pair contact, distinct from $C(\mathcal P)$.
For the last inequality use
$\mathcal H(4)=(8\log2-3\log3)/3$. The bounds
$\log2<.693148$ and $\log3>1.098612$ give
$\mathcal H(4)<.74979$. Combining this with
$\gamma+\log(2\pi)>2.41509272$ proved in Section~\ref{sec:dcancel} gives
$(.74979-2.41509272)/2<-.83$.
At two the slots with frequencies $u,2u$ give
$C_v=4(\log2)\int_1^2 dR(u)/4=(\log2)/2$.
At three $f_0=2$ since $T^2+1$ is irreducible modulo $3$, so in fact the two consecutive slots are
in distinct components and $C_v=0$. Even ignoring this splitting,
the upper bound is
$4(\log3)\int_1^{4/3}dR(u)/3=(\log3)/3$.
There are no other contacts. As before, isolated slots give
lower bounds for the pivot sums, including at each of these
two primes.

At positive weights divide~\eqref{eq:wcubeI} by $c$ and use
$1-1/c\ge2/3$. The breakpoints $(1\pm1/3)/w$ lie inside
$[1,4]$. Integration and subtraction of the charge give a
coefficient at least
\[
 B_*=\frac{2(w-q)+w\log\big(8q/(9w^2)\big)-2wS_{\mathrm G}}{2l}>.195
\]
per unit of $c\log p$ before place weighting. Using the worst
zero-weight costs at two and three in addition, we get
\[
 .195\, C(\mathcal P)
 \le h(\mathcal P)-.83+\left(\frac74+\frac12+\frac16\right)\log2
              +\left(\frac32+\frac19\right)\log3
 < h(\mathcal P)+2.63 .
\]

The last bound holds even for unstable data. Indeed the total
flag mass is $w C(\mathcal P)$ and the total marked mass is $l$.
By the determinant product formula each single flag has mass
at most $w(h(\mathcal P)+S_{\mathrm G})$, and $h(\mathcal P)\ge-S_{\mathrm G}$.
No conjugate of the mark over $F$ is a flag.
If $C(\mathcal P)\ge2(h(\mathcal P)+S_{\mathrm G})$ and $w C(\mathcal P)\ge l$, the data are stable.
If the first fails then $.195\,C(\mathcal P)<.39(h(\mathcal P)+S_{\mathrm G})\le h(\mathcal P)+S_{\mathrm G}$.
If the second fails then $.195\,C(\mathcal P)<l/2$.
Both alternatives imply $.195\,C(\mathcal P)<h(\mathcal P)+2.63$ without
using the comparison at this mark.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:wcube}]
Average Lemma~\ref{lem:gaussindividual} over the $24$ marks.
With~\eqref{eq:wcubeaverage}
and~\eqref{eq:wcubeh} the result is
\[
 .195\,\frac{3\log|y|-15\log2}{4}
        \le H/24+1.17+2.63 .
\]
Multiplication by $24$ gives~\eqref{eq:wcube}. If
$3\log|y|\ge H-1$, this implies
$.17H\le91.20+1.17(1+15\log2)<.17\cdot620$.
The last strict inequality follows already from $\log 2<0.694$.
\end{proof}

\begin{cor}\label{gauss13}
Assume the degree-six comparison~\eqref{eq:dspectral} and the Gaussian
comparison of Hypothesis~\ref{hyp:CM}. For $N$ as in
Theorem~\ref{th:wcube}, $H<620$. In particular at $N=z^{13}$ a
nonunit primitive solution would satisfy
\[
             119\,377< |z| < 10^{20}
             \quad\text{and}\quad |z|^{13}>10^{66}.
\]
\end{cor}
\begin{proof}[Proof of Corollary~\ref{gauss13}]
If $|y|^3<M/2$ as in the introduction,
then $L>H-\log 2$. By~\eqref{eq:dcancel} and $\alpha_{13}>1.043828$,
$H<(3.32469+\alpha_{13}\log2)/(\alpha_{13}-1)<93$.
In the other case $Y_3\ge H-\log2$ and the Gaussian estimate gives
$H<620$. Thus $L<(620+3.32469)/1.043828<598<260\log10$.
Apply Theorem~\ref{thm:trace} for the lower bound.
\end{proof}
At the two poles of index twelve the depth $v_p(N)/12$ at good
primes already exceeds one at order thirteen. This accounts for
the improvement over the rational cover in this range.

\begin{cor}\label{stmt:r6:2}
Assume the comparison~\eqref{eq:dspectral} and
Hypothesis~\ref{hyp:CM}. Then the only primitive nonzero solutions
at exponent $31$ are $(x,y,z)=(\pm3,-2,1)$.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:2}]
If $|z|>1$, Corollary~\ref{gauss13} gives
$31\log|z|\le H<620<31\log(10^9)$. The last bound follows from
$\log10>2.30$. Proposition~\ref{prop:wide31} excludes this range
and treats the unit bases as well.
\end{proof}

\section{Integer data for the bounded descent}\label{app:ed}
The table specifies the twenty-seven forms used in
Theorem~\ref{edcert}. The parametrization is due to Edwards
\cite{Edwards}. We have converted the coefficients from the convention
of Freitas and Stoll~\cite[Table~3]{FS25} so that every entry is an
integer. For a row $(b_{i0},\ldots,b_{i,12})$ define
\[
 h_i(u,v)=\sum_{j=0}^{12}c_j b_{ij}u^jv^{12-j},\qquad
 (c_j)_{j=0}^{12}=(1,12,66,220,495,792,132,792,495,220,66,12,1).
\]
Thus $c_j=\binom{12}j$ except at the central index, where
$c_6=\binom{12}6/7$. In particular the central coefficient of
$h_1$ is $-144\cdot132=-19008$. This convention absorbs the
denominator seven in the original table. The last column $l_i$
is the total number of accepted intervals in the two real charts
of $h_i$ and its Hessian, using the bisection in the proof of
Theorem~\ref{edcert}.
\begin{center}
\scriptsize\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}r|rrrrrrrrrrrrr|r@{}}
\toprule
 $i$&0&1&2&3&4&5&6&7&8&9&10&11&12&$l_i$\\\midrule
1&0&1&0&0&0&0&-144&0&0&0&0&-20736&0&35\\
2&-1&0&0&-2&0&0&80&0&0&640&0&0&-102400&31\\
3&-1&0&-1&0&3&0&45&0&135&0&-2025&0&-91125&30\\
4&1&0&-1&0&-3&0&45&0&-135&0&-2025&0&91125&32\\
5&-1&1&1&1&-1&5&-25&-35&-65&-215&1025&-7975&-57025&32\\
6&3&1&-2&0&-4&-4&24&16&-80&-48&-928&-2176&27072&29\\
7&-10&1&4&7&2&5&80&-5&-50&-215&-100&-625&-10150&24\\
8&-19&-5&-8&-2&8&8&80&16&64&64&-256&-640&-5632&25\\
9&-7&-22&-13&-6&-3&-6&-207&-54&-63&-54&27&1242&4293&23\\
10&-25&0&0&-10&0&0&80&0&0&128&0&0&-4096&25\\
11&6&-31&-32&-24&-16&-8&-144&-64&-128&-192&-256&256&3072&24\\
12&-64&-32&-32&-32&-16&8&248&64&124&262&374&122&-2353&25\\
13&-64&-64&-32&-16&-16&-32&-424&-76&-68&-28&134&859&2207&23\\
14&-25&-50&-25&-10&-5&-10&-235&-50&-49&-34&31&614&1763&25\\
15&55&29&-7&-3&-9&-15&-81&9&-9&-27&-135&-459&567&21\\
16&-81&-27&-27&-27&-9&9&171&33&63&141&149&-67&-1657&23\\
17&-125&0&-25&0&15&0&45&0&27&0&-81&0&-729&24\\
18&125&0&-25&0&-15&0&45&0&-27&0&-81&0&729&24\\
19&-162&-27&0&27&18&9&108&15&6&-51&-88&-93&-710&20\\
20&0&81&0&0&0&0&-144&0&0&0&0&-256&0&21\\
21&-185&-12&31&44&27&20&157&12&-17&-76&-105&-148&-701&21\\
22&100&125&50&15&0&-15&-270&-45&-36&-27&-54&-297&-648&22\\
23&192&32&-32&0&-16&-8&24&8&-20&-6&-58&-68&423&22\\
24&-395&-153&-92&-26&24&40&304&48&64&64&0&-128&-512&20\\
25&-537&-205&-133&-123&-89&-41&45&41&71&123&187&205&-57&24\\
26&359&141&-1&-21&-33&-39&-207&-9&-9&-27&-81&-189&-81&24\\
27&295&-17&-55&-25&-25&-5&31&-5&-25&-25&-55&-17&295&26\\
\bottomrule
\end{tabular}
\end{center}
For example, the first row gives $35$ accepted intervals.
Summing the last column gives $675$. The number of primitive
parameter pairs has a separate check. For $1\le t\le31$ the
boundary of the square $\max(|u|,|v|)=t$ contains $8\varphi(t)$
primitive lattice points, counting the axes and corners at $t=1$
directly. Here $\varphi(t)$ counts the integers between $1$ and $t$
coprime to $t$. Thus the input size is $8\sum_{t=1}^{31}\varphi(t)=2464$
per form. Neither the bisections nor this count establishes the
completeness of the parametrization. That is the external theorem
of Edwards used above.

\section{Values, mixed representations and the signature boundary}
\label{app:values}
\subsection{Many presentations of a single value triple}
Let $a+b=c$ be a primitive triple of positive integers. A
\emph{presentation} of this value triple is a choice of positive
integers $A,B,C,x,y,z,p,q,r$ with
\[
 (a,b,c)=(Ax^p,By^q,Cz^r),\qquad 1/p+1/q+1/r<1 .
\]
The coefficient support is the set of primes dividing $ABC$.
For a fixed finite set $S$, Ratcliffe and Grechuk
\cite[Conjecture~1.10]{RG} consider finiteness with coefficient
support contained in $S$. Here the uniformity question concerns
bounds in terms of $|S|$ alone.

Indeed a primitive value triple is determined by the reduced
fraction $a/c$. A bound on the number of distinct such points,
for example one sought by the support selection method of
Goel~\cite[Lemma~2.4]{Goel}, does not control the number of
presentations of each point. The following construction proves this
distinction without a height hypothesis. It allows $S$ to vary,
so does not contradict finiteness for each fixed $S$.

\begin{theorem}[Simultaneous presentations]\label{d2:separation}
There exists an absolute integer $s_0$ with the following property.
Fix $J\ge1$ and a nonempty finite set $\mathcal T$ of triples
$(p,q,r)$ of positive integers satisfying $1/p+1/q+1/r<1$.
There exist a set $S$ of at most $s_0$ primes and one primitive
positive value triple $(a,b,c)$ satisfying both assertions below.
\begin{enumerate}
\item For each signature in $\mathcal T$ the triple admits
at least $J$ distinct presentations with that signature and
coefficient support contained in $S$.
\item There is a single choice of positive squarefree coefficients
$A,B,C$ supported on $S$ for which the triple admits a presentation
at every signature in $\mathcal T$, with all bases coprime to $ABC$.
\end{enumerate}
In both assertions all three bases exceed one. The set $S$ may
depend on $J$ and $\mathcal T$.
\end{theorem}

For instance, take $\mathcal T$ to consist of $(p,3,7)$ for any
$J$ different primes including $2$. The first assertion gives $J$
presentations at $(2,3,7)$ and the second gives $J$ distinct
prime exponents with fixed squarefree coefficients.

\begin{lemma}[Two squarefree linear forms]\label{lem:twosquarefree}
Let $M,R$ be positive integers and $D_0=10\cdot3^{R+1}$.
For $Q=2^N$ sufficiently large with $Q\ge\max(5^M,D_0^4)$
there exist squarefree positive integers $u,C$, both coprime to
$30$, with
\[
             Qu+5^M=3^R C,\qquad
             Q^2\le u\le2Q^2,\qquad
             \omega(uC)=O(1),
\]
where $\omega$ counts distinct prime factors. The threshold and
the implied constant are absolute.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:twosquarefree}]
Choose $u$ in a single residue class modulo $D_0$, imposing
\[
 u\equiv1\pmod {10},\qquad Qu+5^M\equiv3^R\pmod {3^{R+1}}.
\]
The second congruence is soluble since $3\nmid Q$, and it
forces $3\nmid u$. Then $C$ is integral, odd, prime to $5$ and
congruent to one modulo three. Writing $u=u_0+D_0 t$ leaves
an interval of
$Y=Q^2/D_0+O(1)\gg Q^{7/4}$ consecutive integers $t$.
The slopes of $u,C$ are $D_0,30Q$, respectively. Both are units
modulo every prime $\ell>5$. The roots are distinct there,
since a common root would force $\ell\mid5^M$.

There is an absolute $\alpha>0$ for which
$\gg Y/(\log Y)^2$ parameters avoid all bad residues for
$5<\ell\le Z=Y^\alpha$. For squarefree $d$ supported on those primes
the count with $d\mid uC$ equals
\[
              Y\,2^{\omega(d)}/d+O(2^{\omega(d)}).
\]
Group the primes in blocks
$Z^{2^{-i-1}}<\ell\le Z^{2^{-i}}$, $i\ge0$, omitting empty blocks.
There are $O(1+\log\log Z)$ blocks, and by Mertens' theorem the
sum of $2/\ell$ in each block is bounded by an absolute $B_0$.
In a model of independent bad events of probabilities $2/\ell$,
the probability $V_i$ of no bad event in a block is therefore bounded
below by a constant $v_0>0$.

Let $m_i$ be the number of bad events occurring in block $i$ and
take $k_i=K+2i$ with $K$ a large fixed even integer. Put
\[
 U_i=\sum_{j=0}^{k_i}(-1)^j\binom{m_i}{j},
 \qquad E_i=\binom{m_i}{k_i+1}.
\]
Bonferroni's inequalities give
$0\le U_i-\mathbf 1_{m_i=0}\le E_i$. Telescoping products shows that
\[
 \prod_i U_i-\sum_i E_i\prod_{j\ne i}U_j
       \ \le\ \prod_i\mathbf 1_{m_i=0}.
\]
In the independent model the left side has mean at least
$\tfrac12\prod_i V_i$, since $\mathbb E U_i\ge V_i$,
$\mathbb E E_i\le B_0^{k_i+1}/(k_i+1)!$, and we can choose $K$ so that
$\sum_i B_0^{k_i+1}/(k_i+1)!<v_0/2$.
Mertens' theorem gives $\prod_i V_i\gg(\log Z)^{-2}$.
After expansion every term uses a squarefree divisor
$d\le Z^{D_1}$ with $D_1=\sum_{i\ge0}(k_i+1)2^{-i}<\infty$.
Its coefficient in absolute value is at most one, since either
all blocks are below their upper truncation limits or exactly one
uses $k_i+1$ events. Consequently the summed error in passing from
the model times $Y$ to the actual count is $O(Z^{2D_1})$, using
$2^{\omega(d)}\le d$. Take $\alpha=1/(4D_1)$.

It remains to discard square factors of larger primes. Both forms
are $O(Q^3)$, so the number discarded is
\[
 \ll \sum_{Z<\ell\ll Q^{3/2}}\left(Y/\ell^2+1\right)
 \ll Y/Z+Q^{3/2}=o\big(Y/(\log Y)^2\big).
\]
Here each slope remains invertible modulo $\ell^2$, and
$Q^{3/2}/Y\ll Q^{-1/4}$ by the imposed lower bound on $Q$.
For a surviving pair $uC\ll Q^5$, all prime factors exceed $Z$
and $\log Z=\alpha\log Y\gg\log Q$. Hence
$\omega(uC)\le\log(uC)/\log Z=O(1)$ uniformly in $M,R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d2:separation}]
Choose $M$ divisible by every second entry of $\mathcal T$ and
$R$ divisible by every third entry. Choose $N$ divisible by all
first entries and so large that $N\ge Jp$ for every such entry
$p$ and Lemma~\ref{lem:twosquarefree} applies. Set
\[
 (a,b,c)=(2^N u,5^M,3^R C),\qquad
 S=\{\ell:\ell\text{ prime},\ \ell\mid 2uC\}.
\]
The lemma bounds $|S|$ absolutely. Since $5\nmid 2u$ and
$a+b=c$, the terms are pairwise coprime. For any
$(p,q,r)\in\mathcal T$ and $1\le j\le J$, take
\[
 (A,B,C)=(2^{N-pj}u,1,C),\qquad
 (x,y,z)=(2^j,5^{M/q},3^{R/r}).
\]
The exponent $N-pj$ is nonnegative, and the distinct first
bases give the first assertion. For the second assertion take
$j=N/p$ in the same formula, possibly outside the initial
interval. This gives the fixed coefficients $(u,1,C)$.
All bases exceed one and are coprime to $uC$ since
$\gcd(30,uC)=1$.
\end{proof}

\subsection{A count on the three-pointed line}\label{d7:counts}
We now allow signs. For $u\in\Q\setminus\{0,1\}$ write
$u=a/c$ in lowest terms with $c>0$, set $b=c-a$ and put
\[
 h(u)=\log\max(|a|,c),\quad
 P(u)=\{\ell:\ell\mid abc\},\quad
 w(E)=\sum_{\ell\in E}\log\ell .
\]
In particular $w(P(u))\le3h(u)+\log2$. A rational point
corresponds to just one primitive triple with $c>0$. Admitting
either sign of $c$ costs a factor of two.

\begin{hypothesis}[Joint radical inequality]\label{d7:V}
For $m\ge1$ and $\xi>0$ there exist a nonzero polynomial
$G\in\Q[U_1,\ldots,U_m]$ and a constant $C_{m,\xi}$ such that
\[
 (1-\xi)\sum_{j=1}^m h(u_j)
 \le w\left(\bigcup_{j=1}^m P(u_j)\right)+C_{m,\xi}
 \qquad\text{if }G(u_1,\ldots,u_m)\ne0 .
\]
\end{hypothesis}
The union counts a prime once on the product. The intended
input is the truncated inequality for the product of projective
lines marked at $0,1,\infty$ in each coordinate, as in the
preprint~\cite{OV7} and the application~\cite{JRG7}. The log
canonical divisor has degree one per coordinate. A proper closed
exceptional set on the affine chart is contained in a hypersurface.
We state the dependence on this product inequality explicitly.
Its one-coordinate case alone would charge common primes repeatedly.

\begin{lemma}[Exceptional primes and rank]\label{d2:comp}
Assume Hypothesis~\ref{d7:V}. Fix $0<\delta<1$ and $D,L\ge0$.
For each point of a set $\mathcal U$ choose a finite set
$E(u)$ of primes of weight at most $L(h(u)+1)$. Suppose
\[
 w(P(u)\setminus E(u))\le(1-\delta)h(u)+D.
\]
On every finite subset suppose the sets $E(u)$ are the
nonzero positions of the rows of a matrix of rank at most $R$
over a field, with columns indexed by the primes in their union.
Then $|\mathcal U|\ll_{\delta,D,L,\epsilon}e^{\epsilon R}$
for every $\epsilon>0$.
In particular if a common set $T$ has $w(T)\le L(h(u)+1)$ for
each $u$, and the radical bound holds outside $T\cup S$ with
$S$ fixed, the bound is $O_{\delta,D,L,\epsilon}(e^{\epsilon |S|})$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{d2:comp}]
We give the selection step of Goel~\cite[Lemma~2.4]{Goel} to
specify the rank being used. Consider a finite set of $N$ points
above a height cutoff to be chosen. Fix $0<\lambda<1/2$. Whenever
a column is nonzero on a positive proportion less than $\lambda$
of the remaining rows, discard its nonzero rows. Each step
restricts the row span to a proper subspace, so at least
$M\ge (1-\lambda)^R N$ rows remain when the process stops.
Sort them by increasing height. Keep the last
$\lceil\lambda M/2\rceil$ rows and let $h_0$ be their smallest
height. Every column occurring there is nonzero at least
$\lambda M/2$ times in the initial segment through the first
kept row. Counting with weights, the union of the exceptional
primes of the kept rows costs at most $2L(h_0+1)/\lambda$.

For the common-prime argument compare~\cite[Lemma~2.1]{vanR7}.
Take $\xi=\delta/2$ and choose $m$ with $m\delta/2>2L/\lambda$.
For an $m$-tuple of kept points avoiding $G=0$ the hypothesis gives
\[
 (m\delta/2-2L/\lambda)h_0
       \le 2L/\lambda+mD+C_{m,\xi}.
\]
Choose the cutoff above this fixed bound for $h_0$. The polynomial
then vanishes on the entire Cartesian power, including repeated
entries. A nonzero polynomial of individual degrees at most $d$
cannot vanish on the $m$-fold product of a set of more than $d$
elements. Indeed, regarding it as univariate in the last coordinate
forces every coefficient to vanish on the smaller product, and
induction gives a contradiction. Thus $(\lambda/2)(1-\lambda)^R N
\le d$. Take $-\log(1-\lambda)<\epsilon$ and restore the boundedly
many rationals below the cutoff. The resulting bound applies
to every finite subset. For the last assertion use
$E(u)=T\cup(S\cap P(u))$ of weight at most $(L+3)(h(u)+1)$.
The indicator matrix has rank at most $1+|S|$.
\end{proof}

\begin{theorem}[All hyperbolic signatures]\label{d2:values}
Assume Hypothesis~\ref{d7:V}. Consider primitive signed value
triples $(Ax^p,By^q,Cz^r)$ with nonzero integral coefficients
and bases and $p,q,r\ge2$ with $1/p+1/q+1/r<1$.
For fixed $A,B,C$ their number is absolutely bounded, even
over the union of these signatures. For coefficients supported
on $S$, the number is $O_\epsilon(e^{\epsilon |S|})$. This
second estimate holds whenever the three absolute terms are
respectively $p$-, $q$- and $r$-full outside $S$. The exponents
may depend on the triple. The dependence on $|S|$ cannot be
polynomial, even at one signature if unit bases are allowed.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{d2:values}]
Sort the exponents. With least exponent at least three the
reciprocal sum is at most $11/12$. With first exponent two and
second at least four it is at most $19/20$, and with first two
entries $2,3$ it is at most $41/42$. Consequently the radical
weight outside the exceptional primes is bounded by
\[
 \frac{\log|a|}{p}+\frac{\log|b|}{q}+\frac{\log c}{r}
 \le(41/42)h(u)+\log 2.
\]
For fixed coefficients take $T$ to be the support of $ABC$ and
$S=\varnothing$ in Lemma~\ref{d2:comp}. Every prime of $T$
occurs in $P(u)$, since the original triple is primitive. For varying coefficients take $T=\varnothing$.
The lower bound follows unconditionally from Lemma~\ref{mix:ks}
below with $x=y=z=1$.
\end{proof}
At a fixed signature with positive bases and fixed coefficients
a value triple determines its presentation. For positive
coefficients free of $p$-th, $q$-th and $r$-th powers,
respectively, the least nonnegative valuation residues determine
the coefficients as well. Theorem~\ref{d2:separation} explains
the importance of these restrictions. This distinguishes the
count of values from the fixed-support question in
\cite[Conjecture~1.10]{RG}.

\subsection{Mixed representations with local restrictions}\label{d7:mixed}
For positive integers $n$ write $R^+_{k,l}(n)$ and $R^-_{k,l}(n)$
for the numbers of ordered pairs of positive integers $a,b$,
respectively $k$-full and $l$-full, with $a+b=n$ and $|a-b|=n$.
There is no height cutoff. Write
\[
 M=\max(k,l),\qquad s_M(n)=\#\{p:v_p(n)\ge M\}.
\]
Theorem~A of~\cite{JRG7} gives a conditional $O_\epsilon(n^\epsilon)$
bound for two squarefull summands. The preprint~\cite[Theorem~1.1]{vanR7}
also treats both signs with entries bounded by $X$, at cost
$O_\epsilon(X^\epsilon)$. Our range excludes two squarefull
entries. We seek uniformity in $n$ after specifying which primes
can disappear upon cancellation. For the special pure powers
$y^2=x^3+n$, Goel~\cite[Corollary~5.5]{Goel} already singles out
positive orders divisible by six away from $2,3$, also over
number fields. The argument below works over $\Q$.

\begin{theorem}[Mixed full integers]\label{d2:mixed}
Assume Hypothesis~\ref{d7:V}. For all $k,l\ge2$ with
$1/k+1/l<1$ and every $\epsilon>0$,
\[
 R^+_{k,l}(n)+R^-_{k,l}(n)\ll_\epsilon e^{\epsilon s_M(n)} .
\]
The constant is independent of $k,l,n$. Coprime pairs contribute
$O(1)$ uniformly, as do all pairs for $M$-th-power-free $n$.
More generally, if fullness is only required outside a finite
set $S_0$, the exponent may be replaced by
$\epsilon|S_0\cup\{p:v_p(n)\ge M\}|$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{d2:mixed}]
Choose signs with $\sigma a+\tau b=n$ and let
$g=\gcd(a,b)$, $A=a/g$, $B=b/g$, $c=n/g$. Then $u=\sigma A/c$
is reduced, $1-u=\tau B/c$, and the original entries are
$n|u|,n|1-u|$. Let $S=S_0\cup\{p:v_p(n)\ge M\}$ and let
$T$ be the remaining primes of $n$. Every $p\in T$ occurs
in the primitive triple. Otherwise
$v_p(a)=v_p(b)=v_p(n)\in[1,M-1]$, impossible for the entry of
order at least $M$. Thus $w(T)\le3h(u)+\log2$. Outside $S\cup T$
the cancellation by $g\mid n$ affects no order and the weight is
at most
\[
      k^{-1}\log A+l^{-1}\log B\le(5/6)h(u)+\log2.
\]
Apply Lemma~\ref{d2:comp}. When $g=1$ all primes of $n$ can
be placed in $T$, yielding the absolute bound for $S_0=\varnothing$.
\end{proof}

\begin{corollary}[Uniform tails]\label{d7:tail}
Under the same hypothesis, put $R(n)=R^+_{k,l}(n)+R^-_{k,l}(n)$.
For every $C>0$, uniformly for $X\ge1$ and all the indicated
$k,l$, for sufficiently large $Y$ depending only on $C$,
\[
 X^{-1}\#\{1\le n\le X:R(n)\ge Y\}
          \le\exp(-C\log Y\log\log Y).
\]
In particular every fixed positive moment is bounded on average.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{d7:tail}]
Use $\epsilon=1/(4C)$ in Theorem~\ref{d2:mixed}. For large $Y$
at least $t=\lceil 2C\log Y\rceil$ distinct $M$-th prime powers
must divide $n$. Summing over unordered sets of $t$ primes gives
a proportion at most $(\sum_p p^{-M})^t/t!\le1/t!$.
Now $\log(t!)\ge t\log t-t$. The moment assertion follows by
summing over dyadic intervals in $R(n)$.
\end{proof}

\begin{theorem}[Allowed valuations]\label{d7:gaps}
Assume Hypothesis~\ref{d7:V}. For each prime $p$ fix two sets
$U_p,V_p\subseteq\Z$. Count rational $u\ne0,1$ with
$v_p(u)\in U_p$ and $v_p(1-u)\in V_p$ everywhere.
Put $T=\{p:0\notin U_p\cap V_p\}$. Fix a hyperbolic triple
$(k,l,r)$ of integers at least two, allowing infinity with
reciprocal zero. Outside $T$ mark the primes where at least one
of the following three conditions fails:
\[
 U_p\cap\Z_{>0}\subseteq[k,\infty),\quad
 V_p\cap\Z_{>0}\subseteq[l,\infty),\quad
 (-U_p)\cap(-V_p)\cap\Z_{>0}\subseteq[r,\infty).
\]
An infinite threshold requires an empty left side. If the set
$S$ of marked primes is finite, the count is
$O_\epsilon(e^{\epsilon|S|})$ uniformly in all these data.
One may also take a union of systems with varying $T,S,k,l,r$.
If for each retained point the rows supported on
$T\cup(S\cap P(u))$ admit the rank bound $R$ of
Lemma~\ref{d2:comp}, the union has size $O_\epsilon(e^{\epsilon R})$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{d7:gaps}]
At a prime of the reduced triple the valuation pair is exactly
$(j,0),(0,j)$ or $(-j,-j)$ with $j>0$, according as the prime
divides $a,b,c$. Otherwise it is $(0,0)$. Thus $T\subseteq P(u)$
whenever a point exists. Outside $T\cup S$ the three cases
cost at most $k^{-1}\log|a|+l^{-1}\log|b|+r^{-1}\log c$
in total. The reciprocal sum is at most $41/42$ as before,
including infinite entries by replacing them by sufficiently
large integers. Apply Lemma~\ref{d2:comp} with
$E(u)=T\cup(S\cap P(u))\subseteq P(u)$, choosing any one
admissible system per point in the union.
\end{proof}

For example in $A x+B y=n$ with fixed nonzero rational coefficients
and $n\ne0$, prescribe any local orders of $x,y$. Translate the
two sets by $v_p(A/n)$ and $v_p(B/n)$, respectively, and use
$u=Ax/n$. The correspondence is injective. For positive integral
$A,B,n$ and full integer variables, the only primes of $ABn$
that can cost a dimension are those where $v_p(n)$ belongs to
both sets of allowed orders of the terms $Ax,By$ before
division by $n$. Every other such prime is in $T$.
At primes outside $ABn$ the gap conditions hold with $r=\infty$
provided that $1/k+1/l<1$.

\subsection{Uniform rational bounds for varying pure powers}
For a finite list of nonzero rational numbers $z_1,\ldots,z_j$
let $L(z_1,\ldots,z_j)$ be the least common multiple of the
nonzero absolute orders $|v_p(z_i)|$, taking the empty least
common multiple to be one.

\begin{theorem}[Unions of rational power classes]\label{d7:pure}
Assume Hypothesis~\ref{d7:V}. Fix $\alpha,\beta\in\Q^\times$.
For any fixed $k,l\ge2$ such that
\[
           1/k+1/l+1/\operatorname{lcm}(k,l)<1
\]
the number of distinct pairs $(u,1-u)$ in
$\alpha(\Q^\times)^k\times\beta(\Q^\times)^l$ is absolutely
bounded, independently of the exponents and twists.
Over the union of \emph{all} such pairs of exponents the count is
\[
                O\big((1+\omega(L(\alpha,\beta)))^2\big).
\]
There is also a bound $O_\epsilon(e^{\epsilon t})$, where $t$ is
the number of distinct nonzero ordered pairs
$(v_p(\alpha),v_p(\beta))$. If $\alpha=\beta=1/n$ up to signs
with $n=D^j$ for squarefree $D$, the union has absolutely bounded
size independently of $D$ and $j\ge1$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{d7:pure}]
Take $U_p=v_p(\alpha)+k\Z$, $V_p=v_p(\beta)+l\Z$.
Where both contain zero they are $k\Z,l\Z$, so the positive
gaps are at least $k,l$ and the common negative gap is at least
$\operatorname{lcm}(k,l)$. There are no marked primes.
Theorem~\ref{d7:gaps} proves the fixed-pair assertion.
The incidence rows of $T$ are constant on each of the $t$
classes, proving the exponential estimate.

For the polynomial estimate first observe that replacing either
exponent by a divisor enlarges its rational power class.
If either exponent has a divisor among $8,9$ and the primes
$\ge5$, replace it by one such divisor and the other exponent
by any one of its prime divisors. The resulting pair is still
hyperbolic. For $8$ or $9$ against a prime, even the bound
$1/2+2/8<1$ suffices. For a prime $p\ge5$ against $q$,
the sum is $3/p$ when equal and at most $1/5+1/2+1/10$
otherwise. If neither exponent admits such a divisor, both divide
$12$ and the original pair can be kept.

Write $L=L(\alpha,\beta)$. The reduced pairs whose prime factors
all divide $6L$ have only $O((1+\omega(L))^2)$ possibilities.
For the others suppose first that a prime outside $6L$ divides
the first reduced exponent. Then every prime with
$v_p(\alpha)\ne0$ belongs to $T$ and contributes to $P(u)$.
The first exponent can therefore be ignored when constructing
$T$ on the remaining primes. The second exponent has either
$O(1+\omega(L))$ possibilities or also contains a prime outside
$6L$, in which case every nonzero order of $\beta$ forces a
contact. Interchanging the two sides covers the remaining cases.
For each common $T$ so obtained the reciprocal gap is uniform,
so Lemma~\ref{d2:comp} gives an absolute bound for the whole
class. Adding the classes proves the estimate. In the last
example $t\le1$.
\end{proof}
For fixed $k,l$, the smooth projective model of
$\alpha x^k+\beta y^l=1$ has genus
$1+kl(1-1/k-1/l-1/\operatorname{lcm}(k,l))/2$ by
Riemann--Hurwitz applied to the degree $kl$ map $u=\alpha x^k$
with branch indices $k,l,\operatorname{lcm}(k,l)$. Indeed the
two radicals ramify separately at zero and one, and the common
index at infinity is the least common multiple. Uniformity in
a fixed genus is the classical setting of~\cite{CHM7}. Here the
bound for a fixed pair is uniform also as its genus grows.
Each value pair determines at most four rational root pairs.
The assertion over varying exponents counts values only.

\subsection{Lower bounds with prescribed prime orders}

The following arguments are unconditional. We first record a
refinement of the construction of Konyagin and Soundararajan
\cite[\S2]{KS}. Two specified terms can be kept squarefree. This
lets us prescribe the same prime order at every divisor of the
integer being represented.

\begin{lemma}[Two squarefree terms]\label{mix:ks}
For $0<\beta<2-\sqrt2$ and every sufficiently large integer $s$
there is a set $S$ of exactly $s$ primes and at least $\exp(s^\beta)$
distinct primitive positive triples $a+b=c$ supported on $S$ with
$b,c$ squarefree.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{mix:ks}]
Choose $\beta<\theta<2-\sqrt2$ and $0<\gamma<1-\theta$
with $(2+\gamma)(1-\theta)>1$. Such a choice is possible since
$(3-\theta)(1-\theta)>1$. Set $y=s$, $t=\lfloor y^\theta\rfloor$,
$L=y^t$. Let $\mathcal L$ consist of products of $t$ distinct
primes in $[y/2,y]$ and $\mathcal M$ of products of
$\lfloor\gamma t\rfloor$ distinct primes in $[y/4,y/2)$.
By the prime number theorem and the binomial formula,
\[
 |\mathcal L|=L^{1-\theta+o(1)},\qquad
 |\mathcal M|=L^{\gamma(1-\theta)+o(1)},\qquad
 m=L^{\gamma+o(1)}\quad(m\in\mathcal M).
\]
Indeed, the logarithm of a binomial coefficient with top
$N\asymp y/\log y$ and bottom $j\asymp t$ is
$j\log(N/j)+O(j)$, and the logarithm of each selected prime
is $\log y+O(1)$.

For each $m\in\mathcal M$, Cauchy--Schwarz on residue classes
gives at least $|\mathcal L|^2/m$ ordered pairs from $\mathcal L$
congruent modulo $m$. The diagonal costs $|\mathcal L|$, which
is negligible since $\gamma<1-\theta$. Retain pairs $c_0>b_0$.
Summing over $m$ gives at least $L^{2(1-\theta)-\gamma\theta+o(1)}$
triples. Each positive quotient $(c_0-b_0)/m$ is at most
$L^{1-\gamma+o(1)}$. Hence some integer $v$ occurs at least
$L^{(2+\gamma)(1-\theta)-1+o(1)}$ times.

Put $g=\gcd(b_0,c_0)$. Since $g$ is coprime to $m$, it divides
$v$. The resulting triples
\[
           (a,b,c)=(mv/g,b_0/g,c_0/g)
\]
are primitive and $b,c$ are squarefree. Given a resulting triple
and $g$, the original $m,b_0,c_0$ are determined. The loss is at
most the divisor count of $v$, which is $L^{o(1)}$. For example,
for fixed $\eta>0$ use $j+1\le p^{\eta j}$ for all
$p\ge2^{1/\eta}$ and absorb the finitely many smaller primes
in a constant depending on $\eta$. The remaining positive power
of $L$ exceeds $\exp(s^\beta)$ for large $s$. All prime divisors
are at most $y$ or divide $v$. Their number is at most
$\pi(y)+\log v/\log 2=o(y)$. Enlarge the set to size $s$.
\end{proof}

\begin{theorem}[Equal orders in the integer being represented]\label{mix:level}
Let $k,l\ge2$ and $M=\max(k,l)$. Write $P=\prod_{p\in S}p$,
where $S$ is a set of $s$ primes.
\begin{enumerate}
\item Given $0<\beta<2-\sqrt2$ and any sufficiently large $s$,
one can choose $S$ so that, simultaneously for every $j\ge M+1$,
\[
       \min\{R^+_{k,l}(P^j),R^-_{k,l}(P^j)\}\ge\exp(s^\beta).
\]
Both entries of every constructed pair are $M$-full with support
exactly $S$.
\item For every sufficiently large $s$, some $S$ gives
$R^-_{k,l}(P^M)\gg\exp(s^{1/4}/\log s)$, even restricting
to pairs of greatest common divisor $P^M$.
\item For every sufficiently large $s$, some $S$ gives
$R^+_{k,l}(P^M)\gg_M s$.
\end{enumerate}
In the last two assertions $s_{M+1}(P^M)=0$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{mix:level}]
Use Lemma~\ref{mix:ks} for the first assertion. Put $n=P^j$.
For each triple take the ordered pairs
\[
      (na/c,nb/c)\qquad\text{and}\qquad(nc/b,na/b).
\]
The first has sum $n$ and the second has difference $n$.
Both $b$ and $c$ divide $P$, so every prime of $S$ occurs in
each entry to order at least $j-1\ge M$. There are no other
primes. The ratios of the entries recover $a/b$ and $c/a$,
respectively, and either determines the primitive triple.

For the second assertion, Ha and Soundararajan
\cite[Theorem~1]{HaS} give a set $S$ with
$\gg\exp(s^{1/4}/\log s)$ positive integers $d$ for which
$d(d+1)$ is supported on $S$. The distinct pairs
$(P^M(d+1),P^M d)$ have the required difference and common
divisor, and both entries are $M$-full.

For the third assertion put $Y=\lfloor s/(M+1)\rfloor$.
Take every prime up to $Y$ and every prime dividing $d^M-1$ for
some squarefree $2\le d\le Y$. Each such $d$ contributes at
most $M$ primes above $Y$ since $d^M-1<Y^M$. Thus the set
has size at most $(M+1)Y$ and may be enlarged to size $s$.
For each $d$ take
\[
                ((P/d)^M,(P/d)^M(d^M-1)).
\]
Every prime dividing $d^M-1$ divides $P/d$, so both entries
are $M$-full. The first entries distinguish these pairs.
There are $\gg Y$ choices of $d$ since the number of integers
up to $Y$ divisible by some square $m^2$ with $m\ge2$ is at most
$Y\sum_{m\ge2}m^{-2}<Y$.
\end{proof}

\begin{proposition}[Failure at two squarefull entries]\label{mix:squares}
Even for coprime entries and $s_2(n)=0$ there is no uniform bound
on $R^+_{2,2}(n)$. There are infinitely many coprime pairs
counted by $R^-_{2,2}(1)$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{mix:squares}]
The Pell obstruction for differences also occurs in~\cite{vanR7}.
Let $n$ be the product of $t\ge1$ distinct primes congruent to
$1$ modulo $4$. In the Gaussian integers each splits into two
nonassociate conjugate primes. Taking one from each pair and
multiplying by a unit yields exactly $4\cdot 2^t$ Gaussian
integers of norm $n$ by unique factorization. Neither coordinate
can vanish since $n$ is not a square. Squaring the two coordinates
loses exactly the four sign choices, leaving $2^t$ ordered pairs.
A common prime of the coordinates would have square dividing $n$.
For the second assertion define positive integers $x_i,y_i$ by
$x_i+y_i\sqrt8=(3+\sqrt8)^i$ for $i\ge1$. Their norm identity
$x_i^2-8y_i^2=1$ gives distinct coprime pairs $(x_i^2,8y_i^2)$,
both entries squarefull.
\end{proof}

\subsection{Prescribing many pure-power representations at one integer}

\begin{theorem}[Prescribed rational ratios]\label{mix:crt}
Let $u_1,\ldots,u_J$ be rational numbers different from $0,1$.
Let $A,B$ be positive integers and suppose that the $2J$ integers
$k_i,l_i\ge2$ are pairwise coprime. Let $S$ be any nonempty
finite set of primes containing the prime divisors of $AB$ and of
the numerators and denominators of every $u_i,1-u_i$.
There are infinitely many positive integers $n$ of support
exactly $S$ such that simultaneously
\[
          n|u_i|=A x_i^{k_i},\qquad n|1-u_i|=B y_i^{l_i}
               \qquad (1\le i\le J)
\]
for integers $x_i,y_i>1$. All prime orders of $n$ on $S$ may be
required to exceed any prescribed bound.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{mix:crt}]
At each $p\in S$ impose the congruences
\[
 \begin{aligned}
  e_p&\equiv v_p(A)-v_p(u_i)       &&\pmod{k_i},\\
  e_p&\equiv v_p(B)-v_p(1-u_i)     &&\pmod{l_i}.
 \end{aligned}
\]
The Chinese remainder theorem permits arbitrarily large positive
solutions. Take each $e_p$ sufficiently large that both orders
$e_p+v_p(u_i)-v_p(A)$ and $e_p+v_p(1-u_i)-v_p(B)$ are positive
for every $i$. With $n=\prod_{p\in S}p^{e_p}$, these orders
are divisible by $k_i$ and $l_i$, respectively, and all orders
outside $S$ vanish. Unique factorization gives the claimed bases.
Varying one $e_p$ in its progression proves infinitude.
\end{proof}

\begin{corollary}[Varying exponents]\label{mix:crtconseq}
For each $0<\beta<2-\sqrt2$ and each sufficiently large $s$
there are integers $n$ with exactly $s$ distinct prime factors
and at least $\exp(s^\beta)$ distinct ordered pairs of pure powers
with sum $n$, and as many with difference $n$. All exponents
across both lists may be prescribed as distinct primes exceeding
any specified bound. Moreover, if one exponent $l\ge2$ is fixed,
the number of distinct value pairs with sum $n$ is still unbounded
as $n$ ranges over $l$th powers and the other exponent ranges
over primes above $\max(l,5)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{mix:crtconseq}]
Choose the triples of Lemma~\ref{mix:ks} and prescribe $u=a/c$
for the sums and $u=c/b$ for the differences in
Theorem~\ref{mix:crt}, with $A=B=1$. The two ranges of $u$ are
disjoint. In each range the ratios are distinct by primitivity,
so their first terms $nu$ distinguish the value pairs.

For fixed $l$ take arbitrarily many distinct rational numbers
$0<t_i<1$ and put $u_i=1-t_i^l$. Choose distinct primes
$k_i>\max(l,5)$. For every prime in the combined support of
$t_i,u_i$ impose $e_p\equiv0\pmod l$ once, together with
$e_p\equiv-v_p(u_i)\pmod{k_i}$ for all $i$. As before one may
take all orders sufficiently large. Now $n$ is an $l$th power,
$nu_i$ is a $k_i$th power and $n(1-u_i)=(n^{1/l}t_i)^l$ is an
integral $l$th power. Distinct $t_i$ yield distinct value pairs.
\end{proof}

\subsection{Many representations at a power of a primorial}

For smooth solutions of the linear equation $a+b=d$ see
Harper~\cite{HarperFriable}. Here we need the nonlinear right
side $d^M$ and squarefreeness of all three variables.
The next construction at order exactly $M$ uses the friable Weyl sums
of Drappeau and Shao \cite{DS7}. It keeps every nonzero order in
each summand in the two-element set $\{M,M+1\}$.

\begin{theorem}[A power of a primorial]\label{mix:primorial}
Fix $M\ge2$. For some constant $\delta_M>0$ and all sufficiently
large $Y$, put $P=\prod_{p\le Y}p$. Each of the equations
$a+b=P^M$ and $a-b=P^M$ has at least
$\exp(Y^{\delta_M})$ ordered positive solutions in which $a,b$
have the same prime support, contained in the primes up to $Y$,
and every positive prime order in either entry is $M$ or $M+1$.
In particular, taking $M=\max(k,l)\ge3$, both $R^\pm_{k,l}(P^M)$
exceed every fixed power of $s_M(P^M)=\pi(Y)$ for large $Y$,
whereas $s_{M+1}(P^M)=0$.
\end{theorem}

We establish the required estimate for three friable variables.
Call a positive integer $Y$-friable if all its prime divisors are
at most $Y$. Let $\Psi(X,Y)$ count these integers up to $X$ and put
\[
 E_j(X,Y;\theta)=
    \sum_{\substack{1\le d\le X\\d\ \text{$Y$-friable}}}
          \exp(2\pi i\theta d^j).
\]
Take $H$ integral and tending to infinity, $N=H^M$, and
$Y=(\log H)^K$ for a sufficiently large fixed integer $K$.
All norms below are on $\mathbb R/\mathbb Z$ with probability
measure. In the estimates leading to the theorem, $o_*(1)$ denotes
a quantity whose absolute value has limit superior as $H\to\infty$
tending to zero as $K\to\infty$.

\begin{lemma}[Friable Fourier estimates]\label{mix:transfer}
For $X=H$ or $N$ define
\[
 F_X(\theta)=E_1(X,Y;\theta)/\Psi(X,Y),\qquad
 U_X(\theta)=X^{-1}\sum_{1\le t\le X}\exp(2\pi i t\theta).
\]
Choose a sufficiently large even $q>8M$ depending only on $M$,
and put $r=2q/(q-1)$. Then
\[
 \|F_X-U_X\|_\infty=o_*(1),\qquad
 X^{1/r}\|F_X-U_X\|_r=o_*(1).
\]
Uniformly for $1\le D\le Y^2$, with $\alpha_X$ the saddle point
of \cite[(2.1)]{DS7},
\[
 \frac{\Psi(X/D,Y)}{\Psi(X,Y)}\ll D^{-\alpha_X},
 \qquad
 \|E_j(X/D,Y;\cdot)\|_v
 \ll \Psi(X/D,Y)(X/D)^{-j/v}
\]
for $(j,v)=(1,r)$ or $(M,q)$. The constants are independent
of sufficiently large $K$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{mix:transfer}]
By \cite[(2.2)]{DS7}, $\alpha(X/D,Y)=1-1/K+o(1)$ uniformly in
the indicated range at fixed $K$. In particular these saddle
points exceed $1-1/(4q)$ once $K$ and then $H$ are large enough.
For the ratio bound, use the Hildebrand--Tenenbaum formula
\cite[(3.1)--(3.2)]{DS7}. The denominator factors involving the
saddle point and the square root of its variance at $X/D$ and $X$
are comparable, since $\log(X/D)\sim\log X$. In the numerator
$(X/D)^z\prod_{p\le Y}(1-p^{-z})^{-1}$ the positive real saddle
point minimizes the expression by logarithmic convexity.
Substituting $z=\alpha_X$ instead bounds the ratio as stated.
Equivalently one may use \cite[Lemma~3.2]{DS7}.
The moment bounds follow from \cite[Theorem~2.3]{DS7} by taking
$q$ above the threshold for degree $M$. The threshold at degree
one is $2$, so the same bound holds for any one fixed
$r_0\in(2,r)$ once $K$ is sufficiently large. Explicitly we impose
$1-\alpha\le c(j)\min(1,v-p_0(j))$ for each of the three
fixed moment choices, in the notation of that theorem.
This is possible uniformly over the shortened lengths since
$\log D=O_K(\log\log H)$.

For the uniform norm fix $T>2$. Dirichlet approximation gives
a reduced fraction $a/b$ with $1\le b\le\lfloor X/T\rfloor$ and
$|\theta-a/b|\le 1/(b\lfloor X/T\rfloor)$ modulo one.
If $b>T$, \cite[Theorem~2.2]{DS7} bounds $F_X$ by $O(T^{-c})$
for an absolute $c>0$. Also $\|\theta\|_{\mathbb R/\mathbb Z}
\ge1/(2b)$ for large $X$, so the geometric sum bounds $U_X$
by $O(1/T)$. If $b\le T$, put $\lambda=X(\theta-a/b)$ using
the nearest lift. Then $|\lambda|\le2T/b$. By
\cite[Theorem~2.1 and (2.3)--(2.4)]{DS7}, uniformly for fixed $T$,
\[
 F_X(\theta)=
 \left(\alpha_X\int_0^1e^{2\pi i\lambda t}t^{\alpha_X-1}\,dt\right)
        H_{a/b}(\alpha_X)+o(1),
\]
where $H_{a/b}$ denotes their degree-one local factor.
Here the parameter in their major arc bound is at most $3T$,
the exponent $A$ there may be taken as $1$, and both $Y$ and
$\log X/\log Y$ tend to infinity. For $Y\ge b$ the factor is
a finite sum continuous at $1$. At $1$ the coefficient of each
residue of gcd $d$ with $b$ is
\[
 \frac{1}{d\varphi(b/d)}\sum_{e\mid b/d}\frac{\mu(e)}e=\frac1b.
\]
Consequently $H_{a/b}(1)$ is $1$ if $b=1$ and zero otherwise.
The resulting limit at saddle point $1$ coincides with the
Riemann sum limit of $U_X$ in residue classes modulo $b$.
Taking first $H$, then $K$, then $T$ to infinity proves the
uniform estimate. Interpolation with the $r_0$ bound proves
the $r$ estimate, since $\|U_X\|_{r_0}\le X^{-1/r_0}$
by Parseval and $\|U_X\|_\infty\le1$.
\end{proof}

\begin{proposition}[Squarefree friable triples]\label{mix:friable}
For $\sigma=\pm1$ let $C_\sigma$ count triples $a,b,d$ of
pairwise coprime squarefree $Y$-friable positive integers such that
$a,b\le N$, $d\le H$ and $a+\sigma b=d^M$. Then
\[
 \frac{N C_\sigma}{\Psi(N,Y)^2\Psi(H,Y)}
 =\left(\int_0^1 L_\sigma(t)\,dt\right)
     \prod_p(1-4p^{-2}+3p^{-3})+o_*(1),
\]
where $L_+(t)=t^M$ and $L_-(t)=1-t^M$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{mix:friable}]
First impose the squarefreeness and coprimality restrictions
only at primes up to a fixed $Z$. Put $W=\prod_{p\le Z}p^2$
and fix an allowed residue triple $(a_0,b_0,d_0)$ modulo $W$
satisfying $a_0+\sigma b_0\equiv d_0^M\pmod W$.
Write $F_{N,a_0}$ for the sum defining $F_N$ restricted to that
residue class, with unchanged denominator, and likewise for $U$.
The restriction is a finite Fourier projection, an average of
translates multiplied by complex scalars of modulus one.
Thus Lemma~\ref{mix:transfer} gives the same $L^r$ estimates
for the projected sums and their differences.

Write $G_{d_0}$ for $E_M(H,Y;\cdot)/\Psi(H,Y)$ restricted
to $d\equiv d_0\pmod W$. Its $L^q$ norm is $O(N^{-1/q})$.
Indeed $q$ is even, so the moment is a normalized count of
equal sums of powers, bounded by the unrestricted moment.
By orthogonality the contribution of this residue triple to the
normalized count equals
\[
 N\int_0^1 F_{N,a_0}(\theta)F_{N,b_0}(\sigma\theta)
                      \overline{G_{d_0}(\theta)}\,d\theta.
\]
Replacing the two linear sums by their $U$ counterparts costs
$o_*(1)$ by H\"older's inequality, since $2/r+1/q=1$.
For each admissible $d$ there are
$N L_\sigma(d/H)/W+O(1)$ unrestricted integer solutions
in the specified classes. Indeed $a$ determines $b$, and the
interval of possible $a$ has $d^M-1$ or $N-d^M$ integers,
respectively. The resulting contribution is
\[
 \frac{1}{W\Psi(H,Y)}
 \sum_{\substack{d\le H,\ d\equiv d_0\pmod W\\d\ \text{$Y$-friable}}}
 L_\sigma(d/H)+o_*(1)
 =\frac{1}{W^2}\int_0^1 L_\sigma(t)\,dt+o_*(1).
\]
For the last equality use the uniform estimate of
Lemma~\ref{mix:transfer} at $X=H$ after projecting to the class
$d_0$. Evaluating at frequencies $\lambda/H$ shows convergence
against each $\exp(2\pi i\lambda t)$, $\lambda\in\mathbb R$.
Finite linear combinations approximate continuous functions on
$[0,1]$ uniformly, and the projected masses are at most one.

The local fraction of admissible pairs $(a_0,d_0)$ modulo $p^2$
is
\[
 (1-1/p)(1-2/p^2)+(1/p-1/p^2)(1-1/p)=1-4/p^2+3/p^3.
\]
Indeed for $p\nmid d_0$ one excludes two classes of $a_0$
modulo $p^2$. For $p\mid d_0$ but $p^2\nmid d_0$ one requires
$p\nmid a_0$, which also ensures $p\nmid b_0$. Summing over
residues and using the Chinese remainder theorem gives the
finite product.

It remains to bound the loss at $Z<p\le Y$. Put
$\alpha_*=\min(\alpha_N,\alpha_H)>1-1/(4q)$.
Restricting a linear variable to multiples of $p^j$, $j=1,2$,
replaces its normalized Fourier sum by
$E_1(N/p^j,Y;p^j\theta)/\Psi(N,Y)$.
By Lemma~\ref{mix:transfer} its $L^r$ norm is
$\ll N^{-1/r}p^{-j(\alpha_*-1/r)}$. The corresponding norm for
$d$ is $\ll N^{-1/q}p^{-j(\alpha_*-M/q)}$ in $L^q$, using
the dilation $p^{jM}$. Integer dilations preserve these norms.
If two variables are divisible by $p$ the equation forces all
three to be divisible by $p$. H\"older therefore bounds the
normalized loss at $p$ by a constant times
\[
 p^{-2\alpha_*+2/r}
  +p^{-2\alpha_*+2M/q}
  +p^{-3\alpha_*+2/r+M/q}.
\]
Each exponent is at most $-1-1/(2q)$ by the choices of
$\alpha_*$ and $q$. Thus the loss tends to zero as $Z$ tends
to infinity, uniformly for sufficiently large $K$ and then $H$.
The infinite product converges to a positive number.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mix:primorial}]
Choose $K$ sufficiently large that the main terms in
Proposition~\ref{mix:friable} dominate the errors for all
sufficiently large $H$. By \cite[(2.2) and the following estimate]{DS7},
\[
 \frac{\Psi(N,Y)^2\Psi(H,Y)}N
     = H^{M+1-(2M+1)/K+o(1)} .
\]
Each counted triple gives the pair
$((P/d)^M a,(P/d)^M b)$ because $d$ is squarefree and divides $P$.
Every prime of $ab$ divides $P/d$ since $\gcd(ab,d)=1$.
The pair has the required prime orders and the ratio of its first
entry to $P^M$ is $a/d^M$ in lowest terms. Thus the pair determines
$d,a,b$ uniquely. For an arbitrary real cutoff $Y$ take
$H=\lfloor\exp(Y^{1/K})\rfloor$ and apply the result with
$(\log H)^K\le Y$. The same construction works with the larger
primorial and gives the assertion, for instance with
$\delta_M=1/(2K)$. Since $\pi(Y)\le Y$, this is larger than
$\pi(Y)^A$ for any fixed $A$ once $Y$ is large.
\end{proof}

\subsection{A finite comparison for squarefull and cubefull integers}
Take $k=2$, $l=3$, $1\le n\le10^7$ and bound each entry by
$10^9$. The lists contain $67\,231$ squarefull and $3\,721$
cubefull entries, including one. The following are observed maxima
over targets in each class. The two columns on the right require
coprime entries.
\[
\begin{array}{c|r|rr|rr}
 s_3(n)&\text{targets}& a+b& |a-b| &a+b&|a-b|\\ \hline
0&8\,319\,081&15&31&7&21\\
1&1\,614\,886&16&36&7&8\\
2&65\,400&18&58&3&4\\
3&632&27&103&2&3\\
4&1&18&78&0&0
\end{array}
\]
The largest sum count is $27$ at $5\,184\,000$ and the largest
truncated difference count is $103$ at $3\,240\,000$. The first
is exhaustive within the target range since both terms of a positive
sum are smaller than its value. The difference bound on the entries
cannot be dropped from this experiment. The CPU run enumerates
prime orders and restricts the other variable by interval searches.
The CUDA run starts from a power decomposition and scans the
$250\,166\,551$ ordered pairs. Both runs agree on the two input
lists and the digest of the four histograms. These finite data give
no upper bound for larger targets or unbounded differences.

\subsection{The boundary of the fullness condition}\label{d7:euclidean}
The division into spherical, Euclidean and hyperbolic signatures
is classical for generalized Fermat equations
\cite[pp.~119--120]{BeukersEucl}. Browning and Verzobio
\cite{BVEucl} study upper bounds for full triples of bounded height.
In the cubic case Nitaj~\cite{NitajEucl} proved infinitude and
Cohn~\cite{CohnEucl} obtained triples without cubes.
Walsh~\cite[Theorem~1.1]{WalshEucl} used positive rank to construct
families with two cubes. OpenAI~\cite[Proposition~7.4]{Beal} preserved
five specified prime orders in one such family.
We keep the orders at an arbitrary finite set for a given starting
triple and count the resulting families in real intervals.

Write $\boldsymbol m=(p,q,r)$, with each exponent at least two.
A \emph{full triple} of this type is a primitive positive relation
$a+b=c$ with the three terms respectively $p$-, $q$- and $r$-full
at \emph{all} primes. Call $\boldsymbol m$ Euclidean if
$1/p+1/q+1/r=1$. For an interval $I\subset(0,1)$ put
\[
 \mathcal B_{p,q}(I)=\int_I t^{1/p-1}(1-t)^{1/q-1}\,dt.
\]
This finite measure will describe the distribution of $a/c$ in
each family.

\begin{theorem}[Preserving a full triple at finitely many primes]\label{d7:seed}
Let $\boldsymbol m$ be Euclidean, let $(a_0,b_0,c_0)$ be a full
triple of that type and let $F$ be any finite set of primes.
Exclude the starting relation $1+8=9$ of type $(6,3,2)$ and
its interchange. There is a family $\mathcal A$ of full triples
of the given type with
\[
 a=a_0 U_1^p,\qquad b=b_0 U_2^q,\qquad c=c_0 U_3^r,
 \qquad U_i\in\Z_{>0},
\]
where the $U_i$ are units at all primes of $F$ and all prime divisors
of $a_0b_0c_0$. There are $C_{\mathcal A}>0$ and an integer
$\rho\ge1$, both independent of $I$, such that for every
nonempty open interval $I\subset(0,1)$,
\begin{equation}\label{d7:beta}
 \#\{(a,b,c)\in\mathcal A:c\le B,\ a/c\in I\}
 \sim C_{\mathcal A}(\log B)^{\rho/2}\mathcal B_{p,q}(I).
\end{equation}
One may take any $\rho$ between one and the rational rank of
the curve defined below. The asymptotic counts this subfamily.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{d7:seed}]
Put $d=\max(p,q,r)$ and choose an index $k$ with $m_k=d$.
The two remaining exponents $(m_i,m_j)=(e,f)$ can be ordered
as $(3,3),(4,2)$ or $(3,2)$, respectively for $d=3,4,6$.
In particular $\operatorname{lcm}(e,f)=d$.
Write $(s_1,s_2,s_3)=(a_0,b_0,-c_0)$. Consider the smooth
projective model $E$ of
\begin{equation}\label{d7:seedcurve}
 s_i x^e+s_j y^f=-s_k,\qquad P_0=(1,1).
\end{equation}
This is a nonsingular plane cubic for $(e,f)=(3,3)$.
Otherwise it is a double cover of the line branched at the
simple roots of a cubic or quartic, and also at infinity in
the cubic case. Thus the genus is one, and $P_0$ gives an origin.

\smallskip\noindent\emph{Positive rank in the cubic case.}
We spell out Cohn's iteration~\cite{CohnEucl}. Starting from
$X=Y=Z=1$, write $u=a_0X^3$, $v=b_0Y^3$, $w=c_0Z^3$,
so $u+v=w$. Multiply $X,Y,Z$ by the respective integers
\[
             v+w,\qquad -(u+w),\qquad u-v,
\]
after dividing all three multipliers by their common gcd.
The identity $u(v+w)^3-v(u+w)^3=w(u-v)^3$ preserves the equation.
If the absolute values of $u,v,w$ are pairwise coprime, any
two multipliers have gcd dividing three, and a common divisor of
two divides all three since their sum is zero. A prime of one
old term divides neither multiplier of the other two, by reduction
of $u+v=w$. Thus primitivity persists. A zero multiplier would
give absolute values $1,1,2$ in some order, impossible for
$3$-full terms. The normalized multipliers have sum zero, so
their product has absolute value at least two. The resulting
primitive projective points are infinite in number since $|XYZ|$
strictly increases. Hence $E$ has positive rank.

\smallskip\noindent\emph{Positive rank in the two double covers.}
Write $y^2=h x^e+g$ with $h+g=1$, $hg\ne0$. For $e=4$ the map
$(x,y)\mapsto(hx^2,hxy)$ lands on $Y^2=X^3+hgX$.
For $e=3$ the map $(x,y)\mapsto(hx,hy)$ lands on
$Y^2=X^3+h^2g$. Both maps take $(1,1)$ to $P=(h,h)$.
A nonconstant morphism between genus-one curves, translated to
preserve the origins, is an isogeny. Thus it suffices to prove
that $P$ is nontorsion on the indicated Weierstrass model.

For the quartic model the torsion order of $P$ would divide four.
Indeed at good primes $\ell\equiv3\bmod4$ the two summands of the
quadratic character sum at $X$ and $-X$ cancel, so the group has
order $\ell+1$. For the cubic model the torsion order would divide
six, since at good primes $\ell\equiv2\bmod3$ cubing permutes the
field and again the group has order $\ell+1$. For a proposed order $m$ use the following congruences.
For each odd prime power dividing $m$ in the first case, impose
$\ell\equiv1$ modulo that power as well as $\ell\equiv3\bmod4$.
To exclude eight impose $\ell\equiv3\bmod8$.
In the second case exclude each prime $q>3$ by taking
$\ell\equiv1$ modulo $q$ and $\ell\equiv2\bmod3$.
Exclude four and nine using $\ell\equiv5\bmod12$ and
$\ell\equiv2\bmod9$, respectively. Dirichlet's theorem allows
$\ell\nmid m$ of good reduction, and reduction is injective
on the cyclic group generated by $P$.

Since $h\ne0$, $P$ has order neither one nor two.
On $Y^2=X^3+hgX$, suppose $P$ has order four and write
$2P=(u,0)$. If $u\ne0$, the other roots are $0,-u$ and
both differences from $u$ to the other roots must be rational
squares. Indeed the tangent line through $(u,0)$ gives this by
evaluating the cubic minus the square of the line at each other
root. For $u\ne0$ the differences $u,2u$ cannot both be squares.
Consequently $0=X(2P)=(h^2-hg)^2/(4h^2)$ and $h=g=1/2$,
giving the impossible full triple $1+1=2$.
On $Y^2=X^3+K$ with $K=h^2g$, a point of order three has
$X=0$ or $X^3=-4K$, by equating $X(2P)$ and $X(P)$ in the
doubling formula. For $P$ this would give $h=-4g$, hence
absolute terms $1,3,4$, also impossible. If $P$ has order six,
then $-K$ is a rational cube by the point $3P$ of order two.
Thus $X(2P)^3=-4K$ is impossible, leaving
$0=X(2P)=h(h-8g)/4$. This is exactly the excluded configuration.

\smallskip\noindent\emph{Local conditions and the real arc.}
Choose a free subgroup $\Gamma\subset E(\Q)$ of rank $\rho$
as in the statement. After multiplication by one positive integer,
it lies in $E(\R)^0$ and in prescribed open subgroups around $P_0$
in $E(\Q_\ell)$ for $\ell\in F$ or $\ell\mid a_0b_0c_0$.
Indeed these latter groups are compact with open subgroups of
finite index arbitrarily close to the identity, by the formal
group~\cite[Chs.~IV, VII]{Sil}. Choose the subgroups so that $x,y$
are local units. At every remaining prime both coefficients after
division by $s_k$ are units. If one valuation of $x,y$ is negative,
both are and $e v_\ell(x)=f v_\ell(y)$. Since
$\operatorname{lcm}(e,f)=d$, we can write
\[
 x=U_i/U_k^{d/e},\qquad y=U_j/U_k^{d/f}
\]
on the positive arc, with positive integers $U_i,U_j,U_k$
and $\gcd(U_iU_j,U_k)=1$. A prime dividing both numerators
would contradict \eqref{d7:seedcurve} at a prime of unit
coefficients. At the specified primes all $U_i$ are units.
Clearing denominators therefore gives exactly the required
primitive full triples.

Put $(L_1(t),L_2(t),L_3(t))=(t,1-t,1)$ and $t_0=a_0/c_0$.
On the arc $x,y>0$ of \eqref{d7:seedcurve} the ratio $t=a/c$
is a parameter taking every value in $(0,1)$ exactly once, since
\[
 x^e=\frac{L_i(t)L_k(t_0)}{L_k(t)L_i(t_0)},\qquad
 y^f=\frac{L_j(t)L_k(t_0)}{L_k(t)L_j(t_0)}.
\]
The arc contains $P_0$ and thus lies in the identity component.
The regular differential $dx/y^{f-1}$ has no zeros or poles.
At $y=0$ one uses the differentiated equation and at infinity
the pole orders of $x,y$ are $d/e,d/f$, giving differential
order $-d/e-1+(f-1)d/f=0$.
Consequently normalized Haar measure on the real identity circle
restricts to a constant times
\[
 \left|\frac{dx}{y^{f-1}}\right|
  =c_1\prod_{\nu=1}^3 L_\nu(t)^{1/m_\nu-1}\,dt
  =c_1 t^{1/p-1}(1-t)^{1/q-1}\,dt,\qquad c_1>0.
\]
Indeed $|(L_i/L_k)'|=L_k^{-2}$ and $1/e+1/f+1/d=1$.

\smallskip\noindent\emph{Counting in the subgroup.}
The rational function $t$ has degree $D_t=ef$, since generically
there are $e$ choices of $x$ and $f$ of $y$ over the algebraic closure.
For $P$ on the arc its logarithmic height satisfies
\[
 \log c=h(t(P))=D_t\widehat h(P)+O_E(1+\sqrt{\widehat h(P)}),
\]
where $\widehat h$ is the canonical height for the origin $P_0$.
Indeed the pole divisor is linearly equivalent to
$(D_t-1)[P_0]+[Q]$ for a fixed rational point $Q$.
Functoriality and additivity of heights give
$(D_t-1)\widehat h(P)+\widehat h(P-Q)+O(1)$, and the height
pairing gives the estimate~\cite[Ch.~VIII]{Sil}.

In a basis of $\Gamma$ let $G$ be the positive definite matrix of
$\widehat h$. For $R=\sqrt{\log B/D_t}$ the height cutoff is
sandwiched on the arc between the ellipsoids of radii $R-O(1)$
and $R+O(1)$ in this norm. A fundamental cube comparison gives
$v_\rho R^\rho/\sqrt{\det G}+O_\Gamma(R^{\rho-1})$ points
in the radius $R$ ellipsoid, where $v_\rho$ is the volume of the
unit Euclidean ball. They equidistribute on the real circle.
Indeed a nontrivial circle character is nontrivial at a basis
point since the latter has infinite order. Translating the
ellipsoid by that vector changes only $O_\Gamma(R^{\rho-1})$
summands and multiplies the character sum by a fixed scalar
different from one. The character criterion for equidistribution
applies, and the two endpoints have measure zero.
Taking $\mathcal A$ to be the triples from this arc, injectivity
of $t$ gives \eqref{d7:beta} with $C_{\mathcal A}$ equal to the
Haar density factor times $v_\rho D_t^{-\rho/2}/\sqrt{\det G}$.
\end{proof}

\begin{proposition}[The exceptional starting triple]\label{d7:unique}
If $U_1,U_2,U_3$ are positive integers such that
$U_1^6+8U_2^3=9U_3^2$ and the three terms are primitive, then
$U_1=U_2=U_3=1$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{d7:unique}]
The point $(X,Y)=(2U_2/U_1^2,3U_3/U_1^3)$ lies on
$Y^2=X^3+1$. For completeness, set $T=X+1$. The two models
in the standard $2$-isogeny descent~\cite[Ch.~III]{ST} have
right sides $T^3-3T^2+3T$ and $T^3+6T^2-3T$.
For $T^3+aT^2+bT$ the descent class is $T$ modulo squares,
with classes $1,b$ at infinity and $(0,0)$, respectively.
The classes are represented by signed squarefree divisors of $b$,
and the product of the two image sizes is $2^{2+\operatorname{rank}}$.
The first image is $\{1,3\}$ by positivity. The second contains
$1,-3$. The class $-1$ would give $T=-u^2/v^2$ in lowest terms and
$w^2=-u^4+6u^2v^2+3v^4$ for an integer $w$. Reduction modulo three
forces $3\mid u,w$, then reduction modulo nine forces $3\mid v$.
Thus the second image has size two as well. The rank is zero.
Reduction at five and eleven bounds the torsion order by six,
since the two group orders are six and twelve and reduction is
injective away from the residue characteristic. The points are
therefore precisely infinity, $(-1,0),(0,\pm1),(2,\pm3)$.
Positivity gives $(2,3)$, and primitivity forces $U_1=1$.
\end{proof}

\begin{theorem}[Sharpness of the signature condition]\label{d2:boundary}
Suppose $p,q,r\ge2$ and $1/p+1/q+1/r\ge1$. Fix any positive integer
$N$. There are infinitely many full triples of this ordered type with
$N\mid abc$ and $a/c$ in any prescribed nonempty open subinterval
of $(0,1)$. For the Euclidean types there exist subfamilies
satisfying \eqref{d7:beta} with
\[
 \begin{array}{c|ccc}
   \text{unordered type}&(3,3,3)&(2,4,4)&(2,3,6)\\ \hline
   \rho &11&14&18
 \end{array}
\]
in every ordering. For these Euclidean families $N$ may be required to divide
a single term of maximum exponent. These assertions are unconditional.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{d2:boundary}]
Let
\[
 \begin{split}
 k&=13293998056584952174157235,\\
 A&=9879877546618803601648920975,\\
 D&=297666135501311837594552914280195009.
 \end{split}
\]
We first use the rank lower bounds in Lemma~\ref{d7:witness}
below. The following table lists the models, in each case taking
$y>0$. Interchange of the two summands supplies the other
orderings. The last column gives the three terms before multiplication
by the common denominator.
\[
\begin{array}{ccll}
\text{type}&\text{model}&\text{range}&(a,b,c)\text{ up to scale}\\ \hline
(3,3,3)&x^3+y^3=k&0<x<k^{1/3}&(x^3,y^3,k)\\
(4,4,2)&y^2=x^4+A&x>0&(x^4,A,y^2)\\
(2,4,4)&y^2=x^4-4A&x>(4A)^{1/4}&(y^2,4A,x^4)\\
(3,6,2)&y^2=x^3+D&x>0&(x^3,D,y^2)\\
(3,2,6)&y^2=x^3+D&-D^{1/3}<x<0&(-x^3,y^2,D)\\
(2,6,3)&y^2=x^3-27D&x>(27D)^{1/3}&(y^2,27D,x^3)
\end{array}
\]
To verify the ranks, the cubic maps to
$Y^2=X^3-432k^2$ by $X=12k/(x+y)$, $Y=36k(x-y)/(x+y)$.
The quartic $y^2=x^4+b$ maps to $Y^2=X^3+bX$ via $(x^2,xy)$.
The two maps
\[
 \begin{array}{rl}
 Y^2=X^3+bX:&(X,Y)\longmapsto
 (X+b/X,\ Y(1-b/X^2)),\\
 Y^2=X^3+b:&(X,Y)\longmapsto
 ((X^3+4b)/X^2,\ Y(1-8b/X^3))
 \end{array}
\]
replace $b$ by $-4b$ and $-27b$ respectively, by substitution.
All these nonconstant morphisms preserve rank up to isogeny,
so the lemma applies, using $-432k^2=-27(16k^2)$.

On each curve take the origin at infinity, choosing $y/x^2\to1$
on a quartic. The displayed arc belongs to the identity component.
For the quartics it approaches the chosen origin as $x\to+\infty$.
The real cubic $x^3+y^3=k$ is connected, as are the models
$y^2=x^3+b$ with $b\ne0$. Let $b_0$ denote the positive constant
term in the last column. Take a nonzero multiple of a point of
infinite order sufficiently close to the origin at every prime
of $Nb_0$, in the real identity component. All its multiples
may be kept in these local neighborhoods by first taking open
subgroups. The real multiples are dense in that circle, so we may
choose a point on the displayed arc avoiding finitely many exceptions.

Write $x=U/V^{d/e}$, $y=W/V^{d/f}$ as above with $V>0$ and
$(e,f)$ the powers of $x,y$ in the equation. Indeed at every
prime where either coordinate has negative order their powered
orders are equal, since the constant is integral.
As $x$ has a pole at the origin, the neighborhoods can force
$N\rad(b_0)\mid V$. The integer terms are therefore
$|U|^e,|W|^f,b_0V^d$ in some order. The first two are prime
to $V$, and a common prime would divide $b_0$, hence $V$.
The third term is $d$-full even at the primes of $b_0$.
This gives a starting triple outside the finite exception.
Rescaling $x,y$ by their chosen nonzero rational values and
dividing the equation by its constant identifies the curve
with \eqref{d7:seedcurve}. Theorem~\ref{d7:seed} now applies.

For reciprocal sum above one, the ordered exponents up to
permutation are $(2,3,j)$ with $3\le j\le5$, or $(2,2,j)$
with $j\ge2$. The former follow from $(2,3,6)$ by lowering
the required fullness. For the latter, first put the $j$-th
power on the right. Write $U+\sqrt{-1}W=(u+\sqrt{-1}v)^j$
with coprime $u,v$ and $2N\mid v$. Then
$U^2+W^2=(u^2+v^2)^j$ and $N\mid W$. An odd prime dividing
$U,W$ would give a common Gaussian prime factor of $u+\sqrt{-1}v$
and its conjugate and hence of $2u,2v$, impossible. The norm is
odd. Ratios $v/u$ with these constraints are dense in the positive
reals, by taking $v$ through powers of $2N$ and $u\equiv1\bmod 2N$.
Thus $\cos^2(j\arctan(v/u))$ attains a dense set of values.
For a square on the right use coprime odd $u>v>0$ with
$u\equiv v\bmod 2N$. Then
\[
 \left(\frac{u^j-v^j}{2}\right)^2+(uv)^j
       =\left(\frac{u^j+v^j}{2}\right)^2 .
\]
The half-sum and half-difference are coprime as their sum and
difference are. Take $v$ through powers of $2N+1$ and
$u\equiv1\bmod 2N(2N+1)$ to make $v/u$ dense in $(0,1)$.
The ratio of the squares ranges densely over $(0,1)$ and
the half-difference is divisible by $N$. This proves all cases.
\end{proof}

\begin{lemma}[Lower ranks by quadratic characters]\label{d7:witness}
With $k,A,D$ as above, the respective rational ranks of
\[
 E_3:Y^2=X^3+16k^2,\qquad
 E_4:Y^2=X^3+AX,\qquad E_6:Y^2=X^3+D
\]
are at least $11,14,18$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{d7:witness}]
We use the point coordinates of Elkies and Rogers~\cite{ERcubic}
and the ICARM tables~\cite{ICARMeucl}. Here is a finite certificate
using only small residue fields for independence.
In each list below, substitution into the monic cubic $F(X)$
on the right gives a rational square. To check a fraction $m/n$
in lowest terms it suffices to test
$n(m^3+a m n^2+b n^3)$ for an integer square when
$F=X^3+aX+b$. For $E_3$ the listed numbers are $X/4$
because the source model is $y^2+y=x^3+(k^2-1)/4$.
For $E_4$ the last point is $(0,0)$.
\begingroup\small
\[\begin{aligned}
 E_3\quad&-30156002278649820,11364087102067560,-20835788771691894,\\
 &1134264920569989390,8907565209691176834,111849199886121334,\\
 &11724873521668020,-138658831412368575/4,165971060901522240,\\
 &994768217796990,532896351059436225/16
\end{aligned}\]
\[\begin{aligned}
 E_4\quad&12475160539521,576328285318080,102129077063920,9970246698598095,\\
 &2478827484627900,473221242009999,59746009918105,11500189293346684,\\
 &86844247109895,150195165143580,37229055887797305/121,86880389345295,\\
 &16390353695835655,1489996097556969/49,0
\end{aligned}\]
\[\begin{aligned}
 E_6\quad&-57578845100,-666416245285,500920758856,558993459728,567733597915,\\
 &579254963350,816455103688,-426920866970,-521338168897,2204767694368,\\
 &2455906809455,3761937370408,11795690321338,471965543140/9,\\
 &10030447709395/9,3149934823126/25,-6461456900360/81,142707740865025/64
\end{aligned}\]
\endgroup
For each pair $(\ell,u)$ below, $\ell$ is a good odd prime,
$F(u)=0\bmod\ell$, and all displayed $X$ are integral at $\ell$.
Form a binary row on the corresponding list. Write $0$ for a
square in $\F_\ell^\times$ and $1$ for a nonsquare, testing
$X-u$ if nonzero modulo $\ell$, and $F'(u)$ otherwise.
\begingroup\small
\[
\begin{aligned}
 E_3\quad &(11,2),(17,9),(29,22),(37,21),(37,25),(41,31),\\
          &(47,33),(53,25),(67,30),(71,52),(83,79).\\
 E_4\quad &(13,0),(29,0),(29,13),(31,0),(31,15),(37,0),(47,0),(53,0),\\
          &(53,19),(59,0),(61,14),(71,17),(73,0),(83,12),(139,30).\\
 E_6\quad &(11,2),(17,8),(19,1),(19,7),(23,5),(29,22),(41,22),(47,19),(53,37),\\
          &(59,22),(61,6),(61,17),(67,32),(67,45),(71,29),(73,25),(73,54),(103,2).
\end{aligned}
\]
\endgroup
These rows are characters of the reduced group, assigning zero
to the origin. Indeed, for three intersections with a nonvertical
line $Y=L(X)$, the product of the three $X-u$ is $L(u)^2$.
If the line passes through $(u,0)$ the two other factors have
product $F'(u)$ by differentiation, giving the same square-class
conclusion with the indicated convention. A vertical line pairs
opposite points. Thus each row factors through $E_i(\Q)/2E_i(\Q)$.

For clarity, the binary eliminations on the three square matrices
give the following pivot columns in row order, numbered from one
on the left. For each row add the stored row for its leftmost
one until that column is unused and then store the row there.
\[\begin{aligned}
 E_3\quad&2,3,1,4,5,7,8,10,6,9,11\\
 E_4\quad&4,1,3,6,9,7,2,5,13,14,11,10,8,15,12\\
 E_6\quad&1,2,3,4,5,7,6,8,10,12,9,13,14,16,11,15,17,18.
\end{aligned}\]
The row ranks are therefore $11,15,18$. For $E_3,E_6$ the
cubics have no roots modulo $97,13$, respectively, so neither
has rational $2$-torsion. For $E_4$ the only rational root
is zero. Subtracting the dimensions $0,1,0$ of rational
$2$-torsion from the lower bounds on
$\dim_{\F_2} E_i(\Q)/2E_i(\Q)$ proves the assertion by
Mordell--Weil. The script \path{VI/rank_witnesses.py} repeats
these exact arithmetic checks.
\end{proof}

\begin{corollary}[Boundary for rational powers]\label{d7:pureedge}
For $k,l\ge2$ put $r=\operatorname{lcm}(k,l)$. If
$1/k+1/l+1/r\ge1$, then for either sign there exist fixed positive
integers $A,B$ such that the number of positive integral solutions
of $A x^k\pm B y^l=n$ is unbounded as the positive integer $n$
varies. For these same coefficients some fixed positive right
side admits infinitely many positive rational solutions.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{d7:pureedge}]
For $k=l=2$ use the positive rational arcs on $x^2\pm y^2=1$,
parametrized by lines of rational slope through $(1,0)$.
Otherwise the reciprocal sum is exactly one. Indeed for $k\le l$
the only remaining possibilities are $(2,3),(2,4),(3,3)$,
by checking $k=2,3$ and using $r\ge l$.
Choose a starting triple of ordered type $(k,l,r)$ for the sum
or $(l,r,k)$ for the difference, avoiding the finite exception
in Theorem~\ref{d7:seed}. Such triples exist by
Theorem~\ref{d2:boundary}. Rearrange the resulting relations as
$A U^k\pm B V^l=C W^r$, where $A,B,C$ are the starting terms.
Divide by $W^r$. The bases $U/W^{r/k}, V/W^{r/l}$ are positive
rationals. Distinct primitive triples give distinct rational
pairs by normalization. For any finite list of these pairs take
$D$ a common denominator, multiplying the two bases respectively
by $D^{r/k}$ and $D^{r/l}$. All become integral with the same
right side $C D^r$. This last argument also applies to the conics.
\end{proof}

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.


\begin{thebibliography}{99}

\bibitem{FNS} N. Freitas, B. Naskr\k{e}cki and M. Stoll,
\emph{The generalized Fermat equation with exponents $2,3,n$},
Compos. Math. \textbf{156} (2020), 77--113.
\href{https://doi.org/10.1112/S0010437X19007693}{doi:10.1112/S0010437X19007693}.
See also \href{https://arxiv.org/abs/1703.05058v3}{arXiv:1703.05058v3}.

\bibitem{PM93} S. Pineda Montoya,
\emph{The generalized Fermat equation of signature $(2,3,93)$},
\href{https://hexagonmath.org/2612.02276v1}{Hexagon 2612.02276v1} (2026).

\bibitem{Jaswal} M. Jaswal, \emph{New exponents for the generalized Fermat equation
$x^2+y^3=z^n$}, preprint, 1 October 2026.
\href{https://doi.org/10.5281/zenodo.23088578}{doi:10.5281/zenodo.23088578}.

\bibitem{ZhouII} Z.-P. Zhou, \emph{Inter-universal Teichm\"uller theory and explicit Diophantine results over the rational numbers. II}, version of 9 December 2026, \href{https://arxiv.org/abs/2510.05448v2}{arXiv:2510.05448v2}.

\bibitem{Hotta26} K. Zen-U Hotta, \emph{Beal's conjecture, Pillai's equation and the strong Fermat--Catalan conjecture}, 15 December 2026, \href{https://hexagonmath.org/2612.02415v1}{Hexagon 2612.02415v1}.

\bibitem{HottaNov} K. Zen-U Hotta, \emph{The strong Fermat--Catalan conjecture and differences of perfect powers}, 26 November 2026, as cited in the December preprint, \href{https://doi.org/10.13140/RG.2.2.20328.51203}{ResearchGate}.

\bibitem{CorrFS} F. Alderliefste (depositor), \emph{Corrected Chabauty differentials recover Freitas--Stoll's genus-four point set}, 2026, AI-authored note, \href{https://hexagonmath.org/2612.01165v1}{Hexagon 2612.01165v1}.

\bibitem{FS25} N. Freitas and M. Stoll, \emph{The generalized Fermat equation
$x^2+y^3=z^{25}$}, \href{https://arxiv.org/abs/2506.10667}{arXiv:2506.10667}
(2025), Theorem 2.1 and Table 3.

\bibitem{PM31} S. Pineda Montoya, \emph{Congruences modulo 31 to elliptic curves with complex multiplication}, 2026, \href{https://hexagonmath.org/2612.02219v1}{Hexagon 2612.02219v1}.

\bibitem{Beal} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{\emph{Beal's conjecture and primes of order three}},
preprint, December 14, 2026.

\bibitem{Spectral} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{\emph{Absolute spectral height inequalities on the projective line}},
preprint, December 14, 2026.

\bibitem{Windows} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions-December-14-2026/paper.pdf}{\emph{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions}},
preprint, December 14, 2026.

\bibitem{Scope} OpenAI, \href{https://github.com/openai/math/blob/main/lean/docs/385.md}{\emph{Lean documentation for the Beal and Fermat theorems}}, Scope, December 2026.

\bibitem{Edwards} J. Edwards,
\href{https://doi.org/10.1515/crll.2004.043}{A complete solution to $X^2+Y^3+Z^5=0$},
\emph{J. Reine Angew. Math.} \textbf{571} (2004), 213--236.

\bibitem{ST} J. H. Silverman and J. Tate, \emph{Rational Points on Elliptic Curves},
second edition, Springer, 2015, Chapter III.

\bibitem{Sil} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves},
second edition, Springer, 2009, Chapters IV, V and VII.

\bibitem{Tate} J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics 151,
Springer, 1994, Chapter V.

\bibitem{PSS} B. Poonen, E. F. Schaefer and M. Stoll,
Twists of $X(7)$ and primitive solutions to $x^2+y^3=z^7$,
\emph{Duke Math. J.} \textbf{137} (2007), 103--158.

\bibitem{Bru99} N. Bruin,
The Diophantine equations $x^2\pm y^4=\pm z^6$ and $x^2+y^8=z^3$,
\emph{Compositio Math.} \textbf{118} (1999), 305--321.

\bibitem{Bru03} N. Bruin, Chabauty methods using elliptic curves,
\emph{J. Reine Angew. Math.} \textbf{562} (2003), 27--49.

\bibitem{Bru05} N. Bruin, The primitive solutions to $x^3+y^9=z^2$,
\emph{J. Number Theory} \textbf{111} (2005), 179--189.

\bibitem{Brown} D. Brown, Primitive integral solutions to $x^2+y^3=z^{10}$,
\emph{Int. Math. Res. Not.} \textbf{2012} (2012), no.~2, 423--436.

\bibitem{Sik13} S. Siksek, Explicit Chabauty over number fields,
\emph{Algebra Number Theory} \textbf{7} (2013), 765--793.

\bibitem{SS14} S. Siksek and M. Stoll, The generalised Fermat equation $x^2+y^3=z^{15}$,
\emph{Arch. Math. (Basel)} \textbf{102} (2014), 411--421.

\bibitem{StewartT} C. L. Stewart and R. Tijdeman,
\href{https://uwaterloo.ca/pure-mathematics/sites/default/files/uploads/documents/log_0023.pdf}{On the Oesterl\'e--Masser conjecture},
\emph{Monatsh. Math.} \textbf{102} (1986), 251--257.

\bibitem{PX} S. Pineda Montoya, \emph{Prime orders in progressions,
cyclotomic values and generalized Fermat equations},
\emph{Implications of Beal's conjecture}, X (2026),
\href{https://www.alphaxiv.org/abs/2612.prime-orders-cyclotomic-values-fermat}{alphaXiv}.

\bibitem{AAC} L. Alp\"oge, Anonymous and Claude, rational
$abc$ statement, Project 11, December 2026.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/project-11/logs/AbcInequalityRationals.lean}{\texttt{AbcInequalityRationals.lean}}.
See A. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/}{verification report}.

\bibitem{data} Santiago Pineda Montoya,
\emph{Implications of Beal's conjecture and related Diophantine problems.
Computational supplement}, version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.

\bibitem{RG} A. Ratcliffe and B. Grechuk,
\emph{Generalised Fermat equation: a survey of solved cases},
\href{https://arxiv.org/abs/2412.11933v2}{arXiv:2412.11933v2} (2025),
\href{https://doi.org/10.1016/j.exmath.2025.125688}{Expositiones Mathematicae}.

\bibitem{Goel} D. Goel,
\emph{$S$-unit counts are subexponential; minimal elliptic integral
points are uniformly bounded},
\href{https://hexagonmath.org/pdf/2612.01636v1}{Hexagon 2612.01636v1},
13 December 2026.

\bibitem{OV7} OpenAI,
\emph{Vojta's conjecture and strong Bombieri--Lang}, 11 December 2026.
\href{https://github.com/openai/math/tree/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026}{Preprint and project files}.

\bibitem{JRG7} JustARandomGuy (contributor),
\emph{Sums of two powerful numbers and canonical heights of rational maps},
\href{https://hexagonmath.org/pdf/2612.01710v1}{Hexagon 2612.01710v1} (2026).

\bibitem{vanR7} R. van Rijn (contributor),
\emph{Erd\H os Problem 943 and the asymptotics of square-full triples},
\href{https://hexagonmath.org/pdf/2612.02061}{Hexagon 2612.02061} (2026).

\bibitem{CHM7} L. Caporaso, J. Harris and B. Mazur,
\emph{Uniformity of rational points}, J. Amer. Math. Soc.
\textbf{10} (1997), 1--35.
\href{https://iris.uniroma3.it/handle/11590/132640}{Publication record}.

\bibitem{KS} S. Konyagin and K. Soundararajan,
\emph{Two $S$-unit equations with many solutions}, J. Number Theory
\textbf{124} (2007), 193--199.
\href{https://arxiv.org/abs/math/0604453}{arXiv:math/0604453}.

\bibitem{HaS} J. Ha and K. Soundararajan,
\emph{Many solutions to the $S$-unit equation $a+1=c$},
\href{https://arxiv.org/abs/1902.07397}{arXiv:1902.07397} (2019).

\bibitem{HarperFriable} A. J. Harper,
\emph{Minor arcs, mean values, and restriction theory for exponential
sums over smooth numbers},
\href{https://doi.org/10.1112/S0010437X15007782}{Compos. Math.
\textbf{152} (2016), 1121--1158}.

\bibitem{DS7} S. Drappeau and X. Shao,
\emph{Weyl sums, mean value estimates, and Waring's problem with friable
numbers}, \href{https://doi.org/10.4064/aa8448-7-2016}{Acta Arith.
\textbf{176} (2016), 249--299},
\href{https://www.impan.pl/shop/publication/transaction/download/product/91858}{full text}.

\bibitem{BeukersEucl} F. Beukers,
\href{https://smf.emath.fr/sites/default/files/2020-01/smf_pano_36_06__sample.pdf}{The generalized Fermat equation},
\emph{Panoramas et Synth\`eses} \textbf{36} (2012), 119--149.

\bibitem{BVEucl} T. Browning and M. Verzobio,
\emph{Sums of three powerful numbers},
\href{https://arxiv.org/abs/2608.24512}{arXiv:2608.24512} (2026).

\bibitem{NitajEucl} A. Nitaj,
\href{https://doi.org/10.1112/blms/27.4.317}{On a conjecture of Erd\H{o}s on $3$-powerful numbers},
\emph{Bull. London Math. Soc.} \textbf{27} (1995), 317--318.

\bibitem{CohnEucl} J. H. E. Cohn,
\href{https://doi.org/10.1090/S0025-5718-98-00881-3}{A conjecture of Erd\H{o}s on $3$-powerful numbers},
\emph{Math. Comp.} \textbf{67} (1998), 439--440.

\bibitem{WalshEucl} P. G. Walsh,
\href{https://doi.org/10.21857/y7v64t4jky}{A question of Erd\H{o}s on $3$-powerful numbers and an elliptic curve analogue of the Ankeny--Artin--Chowla conjecture},
\emph{Rad Hrvat. Akad. Znan. Umjet. Mat. Znan.} \textbf{29} (2025), 83--87.

\bibitem{ERcubic} N. D. Elkies and N. F. Rogers,
\emph{Elliptic curves $x^3+y^3=k$ of high rank},
\href{https://arxiv.org/pdf/math/0403116}{arXiv:math/0403116} (2004), p.~10.

\bibitem{ICARMeucl} NDElkies and wgxli,
\emph{Elliptic Curve Rank Leaderboard}, witness points for
\href{https://elliptic-rank.icarm.cloud/curve/7522}{curve 7522}
and \href{https://elliptic-rank.icarm.cloud/curve/8919}{curve 8919}, respectively,
accessed 15 December 2026. We acknowledge the NSF Institute for
Computer-Aided Reasoning in Mathematics (ICARM), NSF grant DMS~2425401.
\end{thebibliography}
\end{document}